\newif\ifllncs
\llncsfalse  

\ifllncs
    \documentclass[envcountsame,envcountsect,oribibl]{llncs}
\else
    \documentclass[letterpaper,11pt]{article}
\fi

\usepackage{amsmath,amssymb,mathtools}
\usepackage{enumitem,xspace,etoolbox}
\ifllncs
    
    \AtBeginEnvironment{thebibliography}{\raggedright}
    \AtEndEnvironment{proof}{\qed}
\else
    \usepackage[margin=1in]{geometry}
    \usepackage{amsthm}
    \AtBeginEnvironment{thebibliography}{\small\raggedright}
    \apptocmd{\thebibliography}{\setlength{\itemsep}{.4pt plus .3pt minus .3pt}}{}{}
\fi
\usepackage{footmisc}
\usepackage{graphicx,booktabs,array,tabularx,bm}
\usepackage{float} 
\usepackage{xcolor,tikz}
\usepackage{microtype}
\usepackage{hyperref}
\usepackage{bookmark}
\usepackage{placeins}
\usepackage[capitalise,nameinlink]{cleveref}

\numberwithin{equation}{section}
\definecolor{Maroon}{cmyk}{0,0.87,0.68,0.32}
\definecolor{ink}{HTML}{172F45}
\definecolor{accent}{HTML}{00675D}
\definecolor{sky}{HTML}{DFEAF3}
\definecolor{mint}{HTML}{DFF1EB}
\definecolor{slate}{HTML}{526471}
\definecolor{hair}{HTML}{91A7B0}
\newcommand{\papertitle}{Reusable Non-Interactive Classical Verification of Quantum Sampling}
\hypersetup{
    hypertexnames=false,
    colorlinks=true,
    linkcolor=ink,
    citecolor=Maroon,
    urlcolor=accent,
    pdftitle={\papertitle},
    pdfdisplaydoctitle=true,
    bookmarksnumbered=true,
    bookmarksopen=true,
    bookmarksopenlevel=1,
    bookmarksdepth=3
}
\ifllncs
    \spnewtheorem{exttheorem}[theorem]{External Theorem}{\bfseries}{\itshape}
    \spnewtheorem{assumption}[theorem]{Assumption}{\bfseries}{\itshape}
    \spnewtheorem{construction}[theorem]{Construction}{\bfseries}{\rmfamily}
\else
    \newtheorem{theorem}{Theorem}[section]
    \newtheorem{exttheorem}[theorem]{External Theorem}
    \newtheorem{lemma}[theorem]{Lemma}
    \newtheorem{proposition}[theorem]{Proposition}
    \newtheorem{corollary}[theorem]{Corollary}
    
    \newtheorem{assumption}[theorem]{Assumption}
    \theoremstyle{definition}
    \newtheorem{definition}[theorem]{Definition}
    \newtheorem{construction}[theorem]{Construction}
    \newtheorem{remark}[theorem]{Remark}
    \newtheorem{example}[theorem]{Example}
\fi
\renewcommand{\paragraph}[1]{\par\smallskip\noindent\textbf{#1}\enspace\ignorespaces}

\newcommand{\SampBQP}{\mathsf{SampBQP}}
\newcommand{\sigpar}{\mathsf{par}}
\newcommand{\svk}{\mathsf{svk}}
\newcommand{\QMA}{\mathsf{QMA}}
\newcommand{\BQP}{\mathsf{BQP}}

\newcommand{\LWE}{\mathsf{LWE}}

\setlist{leftmargin=*,topsep=4pt plus 1pt,itemsep=2pt plus 1pt,parsep=1pt,partopsep=0pt}
\allowdisplaybreaks[1]
\usetikzlibrary{arrows.meta,positioning,calc}

\ifllncs\else
\makeatletter
\patchcmd{\l@section}{1.0em \@plus\p@}{.44em \@plus .3pt}{}{}
\makeatother
\fi

\crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{claim}{Claim}{Claims}
\crefname{fact}{Fact}{Facts}
\crefname{exttheorem}{External Theorem}{External Theorems}
\crefname{definition}{Definition}{Definitions}
\crefname{construction}{Construction}{Constructions}
\crefname{assumption}{Assumption}{Assumptions}
\crefname{example}{Example}{Examples}
\crefname{remark}{Remark}{Remarks}
\crefname{equation}{}{}
\Crefname{equation}{Equation}{Equations}
\crefname{enumi}{item}{items}
\crefname{appendix}{Appendix}{Appendices}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\poly}{\operatorname{poly}}

\newcommand{\TV}{\operatorname{TV}}

\newcommand{\rnd}{\operatorname{rnd}}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\ind}{\mathbf{1}}

\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\opnorm}[1]{\lVert #1\rVert_{\mathrm{op}}}
\newcommand{\qabs}[1]{\lvert #1\rvert_q}
\newcommand{\eps}{\epsilon}

\newcommand{\E}{\mathop{\mathbb{E}}}

\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\braket}[2]{\langle #1\vert #2\rangle}

\newcommand{\proj}[1]{\lvert #1\rangle\!\langle #1\rvert}

\newcommand{\CNOT}{\mathrm{CNOT}}
\newcommand{\CCZ}{\mathrm{CCZ}}
\newcommand{\CZ}{\mathrm{CZ}}

\newcommand{\Had}{\mathrm{H}}
\newcommand{\Mg}{\mathsf{M}}          
\newcommand{\cczk}{\mathrm{ccz}}       

\newcommand{\alg}[1]{\mathsf{#1}}

\newcommand{\KeyGen}{\alg{KeyGen}}
\newcommand{\Prove}{\alg{Prove}}
\newcommand{\Read}{\alg{Read}}
\newcommand{\Gen}{\alg{Gen}}
\newcommand{\Prep}{\alg{Prep}}
\newcommand{\Dec}{\alg{Dec}}
\newcommand{\Cache}{\alg{Cache}}
\newcommand{\LocalKey}{\alg{LocalKey}}
\newcommand{\Mask}{\alg{Mask}}
\newcommand{\AuthGen}{\alg{AuthGen}}
\newcommand{\Issue}{\alg{Issue}}
\newcommand{\Respond}{\alg{Respond}}
\newcommand{\Chk}{\alg{Check}}
\newcommand{\Derive}{\alg{Derive}}
\newcommand{\Punct}{\alg{Puncture}}
\newcommand{\iO}{\mathsf{iO}}
\newcommand{\OSS}{\mathsf{OSS}}
\newcommand{\pk}{\mathsf{pk}}
\newcommand{\vk}{\mathsf{vk}}
\newcommand{\tk}{\mathsf{tk}}
\newcommand{\lab}{\mathrm{lab}}
\newcommand{\addr}{\mathrm{addr}}

\newcommand{\dec}{\mathsf{d}}

\newcommand{\Lam}{\Lambda}
\newcommand{\Net}{\mathcal{N}}
\newcommand{\Tsym}{\mathcal{T}}
\newcommand{\Lay}{\mathcal{L}}
\newcommand{\nrep}{n_{\mathrm{rep}}}

\newcommand{\epshide}{\epsilon_{\mathrm{hide}}}
\newcommand{\epstree}{\epsilon_{\mathrm{tree}}}
\newcommand{\epsio}{\epsilon_{\mathrm{io}}}
\newcommand{\epssel}{\epsilon_{\mathrm{sel}}}
\newcommand{\epsfresh}{\epsilon_{\mathrm{fresh}}}
\newcommand{\epsview}{\epsilon_{\mathrm{view}}}
\newcommand{\betaauth}{\beta_{\mathrm{auth}}}
\newcommand{\epsauth}{\epsilon_{\mathrm{auth}}}

\makeatletter
\newcommand*{\doi}{\begingroup\catcode`\_=12 \catcode`\#=12 \catcode`\%=12 \doi@}
\newcommand*{\doi@}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}\endgroup}
\makeatother
\ifllncs
    \let\paperdoi\doi
    \AtBeginDocument{\let\doi\paperdoi}
\fi

\makeatletter
\newcommand{\companion}[1]{\@ifundefined{comp@#1}{\PackageError{companion}{Missing reference #1}{Check companion.tex}}{\@nameuse{comp@#1}}}
\makeatother

\makeatletter
\@namedef{comp@con:posp}{7.11}
\@namedef{comp@con:prg}{5.1}
\@namedef{comp@con:spcpm}{8.2}
\@namedef{comp@con:tree}{5.2}
\@namedef{comp@cor:owf}{5.4}
\@namedef{comp@cor:precision}{3.3}
\@namedef{comp@def:comparison-family}{8.4}
\@namedef{comp@def:osp}{6.1}
\@namedef{comp@def:posp}{6.2}
\@namedef{comp@def:spcpm}{8.1}
\@namedef{comp@lem:closure}{3.12}
\@namedef{comp@lem:compact}{7.17}
\@namedef{comp@lem:injection}{9.2}
\@namedef{comp@lem:mask}{8.3}
\@namedef{comp@lem:numerics}{7.1}
\@namedef{comp@lem:rank}{3.9}
\@namedef{comp@lem:sampler}{3.8}
\@namedef{comp@lem:sectors}{10.2}
\@namedef{comp@lem:static-comparison}{8.5}
\@namedef{comp@lem:synthesis}{3.2}
\@namedef{comp@lem:tree}{5.3}
\@namedef{comp@lem:twirl}{9.1}
\@namedef{comp@sec:compact}{7.11}
\@namedef{comp@sec:osp}{6}
\@namedef{comp@sec:triple}{9}
\@namedef{comp@thm:posp}{6.3}
\@namedef{comp@thm:spcpm}{8.6}
\makeatother

\ifllncs
    \title{\papertitle}
\else
    \renewcommand{\papertitle}{Non-Interactive Classical Verification of Quantum Sampling}
    \title{\papertitle}
\fi
\ifllncs
    \author{Anonymous submission}
    \institute{}
    \hypersetup{pdfauthor={Anonymous}}
\else
    \author{%
        Omri Shmueli\thanks{Weizmann Institute of Science. \href{mailto:omri.shmueli1@gmail.com}{\texttt{omri.shmueli1@gmail.com}}}%
        \and
        Tomer Solomon\thanks{Tel Aviv University. \href{mailto:tomer.solomon1@gmail.com}{\texttt{tomer.solomon1@gmail.com}}}%
    }
    \date{December 2026}
    \hypersetup{pdftitle={\papertitle},pdfauthor={Omri Shmueli, Tomer Solomon}}
\fi

\begin{document}

\ifllncs
    \pagestyle{plain}
\else
    \pagenumbering{roman}
\fi
\ifllncs
    \maketitle
\else
    {\setfnsymbol{wiley}\maketitle} 
\fi
\begin{abstract}
We construct a reusable non-interactive classical argument for quantum sampling ($\SampBQP$) in the standard model. A classical verifier publishes a key once. Then, for each sampler circuit, the quantum prover sends a single classical message, and upon acceptance the verifier computes the sample itself using its secret key.

\vspace{1.5mm}
We establish a strong form of adaptive soundness. The prover may learn the verifier's decision bit on every proof, as well as every released sample, before choosing its next circuit and proof. Even after polynomially many such adaptive classical queries, the prover's view is computationally indistinguishable from its view in an ideal execution in which the verifier makes the same decisions but draws fresh samples from the requested distributions, returning the same sample on repeated releases of the same proof.

\vspace{1.5mm}
Our construction proceeds in two steps. We first construct a \emph{one-use} argument assuming only the sub-exponential quantum hardness of polynomial-modulus Learning with Errors ($\LWE$). In this setting, the prover may choose its circuit after seeing the public key, but submits a single proof and has no other access to the verifier.

\vspace{1.5mm}
To make the argument reusable, we give a generic compiler based on \emph{one-shot signatures}. The idea is to let the prover generate as many one-use public keys as it likes, while binding it to a single circuit and proof under each key. The compiler assumes polynomially secure one-shot signatures and sub-exponentially secure post-quantum indistinguishability obfuscation for classical circuits.
\end{abstract}

\ifllncs
    \thispagestyle{plain}
\else
    \thispagestyle{empty}
    \clearpage
    \thispagestyle{empty}
    \pdfbookmark[1]{Contents}{contents}
    {\fontsize{10}{11.0}\selectfont
     \setlength{\parskip}{0pt}
     \tableofcontents}
    \clearpage
    \pagenumbering{arabic}
    \pagestyle{plain}
\fi

\section{Introduction}\label{sec:intro}

Suppose a quantum computer runs a circuit and proves to a classical verifier that it obtained a particular outcome. What prevents it from running the circuit twice and proving whichever outcome it prefers?

Even one execution suffices. A prover tosses a fair coin and sends a perfectly valid proof if it gets heads. Otherwise it sends nothing. Every proof the verifier receives is correct, yet the verifier never sees tails.

In our protocol the prover sends a proof \emph{without specifying a sample}. If the proof is accepted, the classical verifier computes the sample itself. The prover can still abort. We want to limit its ability to bias the output by choosing when to do so.

\paragraph{What happens when the prover learns the sample?}
Suppose a client uses the sample it gets from a quantum server as the input to a second computation on the same server. The server now knows the first sample. Even a rejection may become apparent if the client repeats its request. Can the client safely reuse its key?

Mahadev~\cite{Mah18} showed how a classical verifier can check a quantum computation by interacting with a single quantum prover. In a companion paper, Datta, Shmueli and Solomon~\cite{DSS26} give a non-interactive classical argument for $\QMA$ in which the prover can query the verification decision even in superposition. Here the prover can also learn the \emph{samples} and use them to modify earlier proofs. We allow adaptive classical queries and quantum memory.

\subsection{Our Results}\label{sec:results}

Fix public circuit bounds. Let $D_x$ be the output distribution of the circuit and input specified by $x$. The verifier generates $(\pk,\vk)$ once, publishes $\pk$ and keeps $\vk$ secret. On input $x$ the prover sends one classical proof $\Pi$. The deterministic, stateless classical verifier computes
\[
   (\dec,Y)=\Read(\vk,x,\Pi),
\]
where $\dec$ is the decision bit and $Y$ is the sample on acceptance and $\bot$ on rejection. The prover may ask for $\dec$ alone or for $(\dec,Y)$. We call the latter a \emph{release}.

\paragraph{Which samples should be independent?}
A client may want independent samples from the same circuit. Yet a deterministic verifier must give the same answer twice on the same proof. Our proofs consist of a serial $s$, an inner proof $\pi$ and an authentication response $\sigma$. We call $(s,x,\pi)$ the \emph{label}. Changing only $\sigma$ cannot yield a new sample.

Our ideal verifier preserves every decision. On the first accepted release of a label it draws an independent sample from $D_x$ and saves it for all future releases of that label. A rejected release returns $\bot$. A decision query never causes a draw. Only the ideal verifier keeps a table.

\begin{theorem}[Informal, see \cref{thm:sampling}]\label[theorem]{thm:intro-sampling}
Assume the sub-exponential quantum hardness of polynomial-modulus decisional $\LWE$, sub-exponential post-quantum security of indistinguishability obfuscation ($\iO$) for classical circuits, and a polynomially secure one-shot signature scheme for two fixed messages~\cite{AGKZ20,SZ25}. There is a reusable non-interactive classical argument for $\SampBQP$ with the following guarantees.
\begin{itemize}
\item \textbf{Completeness.} On a legal input, the honest verifier's decision and output are negligibly close in total variation distance to $(1,Z)$ for $Z\sim D_x$, averaged over key generation and the honest execution.
\item \textbf{Adaptive soundness.} For any polynomial-size quantum prover choosing its inputs and proofs adaptively, the real and ideal views are computationally indistinguishable. The comparison includes the prover's retained quantum state.
\end{itemize}
The same key pair supports \emph{any polynomial number of classical decision and release queries}. The polynomial need not be specified at key generation.
\end{theorem}

The prover sees the public key and may see every previous answer before choosing its next query. The guarantee compares the entire interaction. A prover that has received ten samples can of course choose its favourite. It can do so in the ideal experiment as well.

\paragraph{Instantiating the signatures.}
For uniformly generated public headers and uniform quantum polynomial-time adversaries, we instantiate the signatures using Shmueli and Zhandry~\cite{SZ25} under their additional search-$\LWE$ assumption (\cref{cor:uniform-sampling}). This gives negligible error. With the stronger assumption of sub-exponentially secure one-shot signatures in the sense of \cref{def:oss}, both errors are at most $2^{-\lambda}$ against adversaries of size at most $2^\lambda$ making at most $2^\lambda+1$ calls, for all sufficiently large $\lambda$.

\paragraph{A statistical guarantee for one release.}
Suppose the prover can ask for as many decisions as it likes within its budget, but designates a single proof for release. We give a statistical guarantee for the joint distribution of the serial, the chosen input, the decision and the output, averaged over key generation. The guarantee for the full view, including the proof and the prover's quantum memory, is computational.

To see how we account for aborts, fix a single input and a constant serial for the moment. Let $P(y)$ be the probability of acceptance with output $y$ and let $a=\sum_y P(y)$. We bound
\[
 f_{D_x}(P)=\frac{1}{2}\sum_y\bigl|P(y)-aD_x(y)\bigr|.
\]
For $a>0$ this is precisely the distance of the conditional output distribution from $D_x$, multiplied by $a$. In the coin example, $P$ puts mass $1/2$ on heads and zero on tails, whereas $aD_x$ puts mass $1/4$ on each. Thus the error is $1/4$. When the prover chooses the serial and the input, we sum the errors of the corresponding subdistributions (\cref{def:one-release}). This formulation also covers provers that almost always abort.

\paragraph{One use from $\LWE$ alone.}
For one proof, when the prover sees the public key and has no access to the verifier before or after the release, we obtain the following result.

\begin{theorem}[Informal, see \cref{thm:oneuse,cor:oneuse-interface}]\label[theorem]{thm:intro-oneuse}
Under \cref{ass:lwe}, there is a one-use non-interactive classical argument for $\SampBQP$. For $o$ output bits, a size bound $T_0$, $\mu\ge6$ and sufficiently large public bounds, its errors satisfy
\[
  \epsilon_{\mathrm{honest}}\le 3\cdot 2^{-\mu},\qquad
  \epsilon_{\mathrm{stat}}\le 5\cdot 2^{-\mu},\qquad
  \epsview\le 5\cdot 2^{o-\mu}.
\]
The honest bound holds for every supported key pair. The other two bounds allow the prover to choose the input after seeing the public key. Honest costs are polynomial in the public bounds, $\mu$ and $\log(T_0+2)$.
\end{theorem}

In particular, choosing $\mu=a+o+6$ makes all three errors at most $2^{-a}$ for $a\ge1$. These bounds refer to the distribution of the specified circuit. For a sampling problem in the usual sense~\cite{Aar14}, generating a circuit of accuracy $\varepsilon$ may itself take time polynomial in $1/\varepsilon$. If each circuit approximates its target distribution to within $\varepsilon$, the error for $q_c$ calls increases by at most $q_c\varepsilon$ (\cref{sec:sampbqp}).

\subsection{Our Techniques}\label{sec:techniques}

\paragraph{Adaptive measurements in a single message.}
Suppose the verifier wants the prover to measure a second qubit in the $X$ or $Z$ basis depending on the outcome of a first measurement. How can the prover proceed if only the verifier knows how to interpret the first answer?

We use the distinction between the bits the prover \emph{records} and the outcomes the verifier \emph{decodes}. The prover can supply the former as input to a hidden program for the second measurement. The program can reconstruct the first outcome and choose the next basis. We implement this idea using programmable oblivious state preparation (OSP) from the companion paper~\cite{DSS26}. A property of that construction which the $\QMA$ protocol did not require, \emph{compact local decoding}, allows us to repeat this procedure for polynomially many measurements.

\begin{theorem}[Informal, see \cref{thm:apcpm}]\label[theorem]{thm:intro-apcpm}
Under \cref{ass:lwe}, a classical verifier can privately specify an adaptive sequence of commuting Pauli measurements on disjoint blocks and recover the entire path of outcomes from one classical message. For every efficient prover there is a single family of stabilizer-positive operators $(W_x)_x$ that simultaneously approximates, for every private tape and path, the joint probability that the prover selects $x$ with a well-formed record and the verifier decodes that path.
\end{theorem}

\paragraph{When can the prover still cause a rejection?}
The operators in this theorem may have negative eigenvalues. If such an operator has trace one, we call it a \emph{pseudo-state}~\cite{ZOR20}. A pseudo-state can assign weight $-1/16$ to the projector onto a perfect $\CCZ$ state (\cref{rem:why-EF}). Thus we cannot simply argue that with high probability the prover has supplied good quantum states.

Our proof expresses the accepted output subdistribution as a signed sum of ordinary quantum experiments. We set aside terms whose total contribution to the accepted distribution is small. Each remaining experiment either fails a resource check before sampling begins or produces exactly the output distribution of the converted circuit. In each case, acceptance is determined \emph{before the sample is generated}. This order of events rules out the strategy in the coin example. We explain the signed expansion in \cref{sec:overview}.

\paragraph{How can a one-shot signature help us reuse a key?}
We let the prover generate a fresh list of one-shot verification keys for each proof. The list serves as a tag from which anyone can derive the public key of a one-use argument. The prover authenticates the input and the inner proof under this very tag. Even a malicious prover who chooses the verification keys can authenticate at most one distinct payload per tag, except with small probability. This leaves the prover free to revisit a tag as often as it likes. A reduction with only one opportunity to use the inner verifier can answer all these queries.

\begin{theorem}[Informal, see \cref{thm:selective,thm:compiler,lem:auth}]\label[theorem]{thm:intro-compiler}
Given a single-use argument as in \cref{def:single-use}, the compiler constructs a reusable argument using $\iO$ for classical circuits, a puncturable function, a collision-resistant hash function and one-shot signatures for two messages. For $h$-bit tags, the computational error for adaptive releases is at most
\[
 \beta_H+\beta_{\mathrm{sig}}+2^h\epssel,\qquad
 \epssel\le\epsview+2\epsio+2\epstree ,
\]
at the respective reduction budgets. Here $\epsview$ is the single-use error with side information, and $\beta_H$ and $\beta_{\mathrm{sig}}$ bound the collision and forgery probabilities. A tagged scheme satisfying the fresh-tag guarantee of \cref{def:tagged} replaces $2^h\epssel$ by $q_c\epsfresh$ for $q_c$ calls.
\end{theorem}

Our construction incurs the $2^h$ loss. Crucially, it multiplies only the error of the tagged scheme. This is why polynomial security of the signatures suffices. The puncturable function and the hash function both follow from the same $\LWE$ assumption. Table~\ref{tab:map} lists the formal statements.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}ccc@{}}
\toprule
 & Definition & Construction & Guarantee\\
\midrule
Adaptive Pauli measurements & \ref{def:apcpm} & \ref{con:apcpm} & \ref{thm:apcpm}\\
One-use sampling & \ref{def:one-release} & \ref{con:oneuse} & \ref{thm:oneuse}, \ref{cor:oneuse-interface}\\
One-shot signatures for strings & \ref{def:oss} & \ref{con:bitwise} & \ref{lem:bitwise}\\
Fixed-length digest & \ref{def:crh} & \ref{con:digest} & \ref{lem:digest}\\
Payload authentication & \ref{def:auth} & \ref{con:auth} & \ref{lem:auth}\\
Tagged verification & \ref{def:tagged} & \ref{con:derive} & \ref{thm:selective}\\
Generic compiler & \ref{def:single-use}, \ref{def:multi-release} & \ref{con:serial-tag} & \ref{thm:compiler}, \ref{cor:stat-marginal}\\
Reusable sampling & \ref{def:one-release}, \ref{def:multi-release} & \ref{con:composite} & \ref{thm:sampling}, \ref{cor:uniform-sampling}\\
\bottomrule
\end{tabular*}
\caption{Constructions and guarantees. The last entry includes the uniform instantiation.}\label{tab:map}
\end{table}

\subsection{Related Work}\label{sec:comparison}

\paragraph{Verifying quantum sampling.}
For sufficiently flat distributions, certifying a sampling device from classical samples and a description of the target can require exponentially many samples~\cite{HKEG19}. The ability to send a proof changes the problem. Chung, Lee, Lin and Wu~\cite{CLLW22} gave a constant-round protocol for blind classical verification of quantum sampling with inverse-polynomial computational soundness error. They and Bartusek~\cite[Section~1.3]{Bar21} asked whether this error could be made negligible. Kalai, Khurana and Raizes~\cite{KKR26} answered this question affirmatively under $\LWE$ for the output distribution of a prescribed quantum circuit. In their interactive protocol, a classical client uses the server as a virtual quantum computer whose hidden memory persists across rounds. Kulpe, Malavolta, Schmidt and Walter~\cite{KMSW26} introduce nonlocal sampling games and use them to verify $\SampBQP$. Their single-prover protocols use OSP or trapdoor claw-free functions and certify one sample per interactive execution in total variation distance with abort.

We reuse a single key pair, with one classical message per proof. The prover may learn all decisions and released samples. The importance of verification feedback was already apparent for classical verifiable computation~\cite{GGP10}. We make no blindness or zero-knowledge claim.

\paragraph{Classical verification of quantum computation.}
Non-interactive classical verification is known in the quantum random oracle model~\cite{ACGH20,BKLMMVVY22,Man26}. Bartusek, Gupte, Mutreja and Shmueli~\cite{BGMS26} obtain blind and publicly verifiable delegation for $\BQP$ relative to a classical oracle. Gheorghiu, Gupte, Havl\'{\i}\v{c}ek and Liu~\cite{GGHL26} give two-message protocols for $\BQP$ from quantum indistinguishability obfuscation, additionally assuming quantum-secure one-way functions for public verification. Other approaches allow quantum preprocessing~\cite{CVZ20,MY22} or a quantum proof~\cite{Shm21}. Bartusek and Malavolta~\cite[Definition~4.3 and Theorem~4.5]{BM22} obtain a publicly verifiable non-interactive zero-knowledge argument for $\QMA$ with classical public data and a classical proof from witness encryption for $\QMA$. Their soundness guarantee fixes the target before the public data are generated.

Bartusek and Khurana~\cite{BK24} introduce OSP and use it to unify several protocols with a classical client. Bartusek, Liu and Malavolta~\cite{BLM26} obtain classically verifiable succinct arguments for $\QMA$ from OSP and collapsing hash functions. Our starting point is the programmable version of OSP and the private measurement protocol of~\cite{DSS26}. The measurement list there is fixed before any outcomes are known. Here later measurements can depend on earlier outcomes.

\paragraph{One-shot signatures.}
Amos, Georgiou, Kiayias and Zhandry~\cite{AGKZ20} introduced one-shot signatures. Shmueli and Zhandry~\cite{SZ25} gave the first construction in the standard model. Huang, Shmueli, Vaikuntanathan and Zhandry~\cite{HSVZ26} subsequently gave constructions with smaller quantum signing keys. In a closely related use of one-shot signatures, Liu, Raizes, Roberts and Shmueli~\cite{LRRS26} bind the user of a one-shot program to a single input per serial number.

We use public verification for two fixed messages. The use of a freshly generated signature verification key as a tag has a long history in cryptography~\cite{DDN91,CHK04}. Here the prover chooses the keys, possibly maliciously, and may supply several valid signatures of the same payload. The parallel use of one-bit tokens followed by signing a digest appears in the work of Ben-David and Sattath~\cite{BDS23}.

\subsection{Open Questions}\label{sec:open}

Can a weaker primitive with private verification replace one-shot signatures? Candidates include one-of-two puzzles~\cite{RS19,BK24}, two-tier one-shot signatures~\cite{MPY23}, one-shot MACs~\cite{CKNY25} and two-tier quantum lightning with classical verification~\cite{KNY21}. Such a primitive must tolerate many submissions with verification feedback. A construction from $\LWE$ would give reusable verification of sampling from $\LWE$ and $\iO$.

Can we obtain the fresh-tag guarantee directly from $\LWE$ and thus dispense with $\iO$? Which notions of verification for sampling admit reductions with polynomial loss? The conditional barrier of~\cite[Definition~12 and Theorem~7]{BMNY26} concerns adaptive soundness for $\QMA$.
\FloatBarrier

\section{Technical Overview}\label{sec:overview}

We first explain how to perform an adaptive sequence of hidden measurements with one classical message. We then show how to use these measurements to generate a sample, even when the prover's behaviour is described by a pseudo-state. Finally, we give a compiler that lets us reuse the verifier's public key. Figure~\ref{fig:roadmap} summarizes the dependencies.

\subsection{Adaptive measurements in one message}\label{sec:overview-measure}

A private commuting Pauli measurement (PCPM)~\cite{DSS26} lets a classical verifier hide a list of commuting Paulis in a public key. The honest prover, given an $m$-qubit state, returns a classical record. From this record and its secret key the verifier recovers one sign for each Pauli, jointly distributed as in the prescribed measurement, up to small error.

In the static protocol the list determines a collection of hidden basis bits. Each bit specifies the basis of a qubit prepared by an OSP instance, which we call a \emph{helper}. The prover uses these qubits in a fixed network of CNOT gates and measurements. A single sign can depend on many helpers, but the distribution of the basis bits used to read that sign depends only on the Pauli, even when it is measured as part of a larger list (\cref{lem:mask}). This permits a comparison of all lists with a single operator (\cref{lem:static-comparison}).

\paragraph{From a bit to a function.}
Partition the qubits into disjoint blocks. On block $i$ the verifier wants to measure a list determined by $x$, its private tape $\omega$ and the signs $v_{<i}$ on earlier blocks. We replace the basis bit of each helper by a hidden \emph{function} of the prover's record so far. The prover knows this record and can use it as a public address for programmable OSP. The function privately decodes the earlier signs and computes the required basis bit. The verifier reconstructs the same addresses from the one message it receives.

There are two difficulties. First, a helper can involve qubits from different blocks. Omitting these helpers would lose the comparison with arbitrary commuting lists, including those with entangled eigenstates. We keep them and choose their basis bits at the very beginning. The remaining bits can be chosen within each block once its list is known (\cref{sec:schedule}).

Second, if each hidden program evaluates its predecessors, the program sizes may grow exponentially with the number of blocks. Instead the prover evaluates the public part of each helper once and supplies the resulting cache to subsequent helpers. The private part of decoding has size independent of the address and program lengths. A later program can therefore reconstruct earlier outcomes by a polynomial-size classical circuit. The verifier recomputes all caches from the record. The proof contains no caches.

\paragraph{Fix the answers, then change the questions.}
Fix a hypothetical path $v$. Along this path all the questions are determined. We want to replace the hidden programs by constants for those questions. The programs and the constants may disagree on almost every other path. Worse, the verifier still needs to decode the replies in order to tell whether $v$ occurred.

The observation is that the verifier can stop checking for $v$ at the \emph{first disagreement}. Whenever it needs a decoder, the earlier outcomes still match $v$, so the real program and its replacement agree at the address being decoded. This is precisely where programmable OSP allows access to the decoder. We make the replacements \emph{backwards}, so that when a program is changed, every later program that would have needed its secret key is already constant.

The resulting family of constant-program experiments is common to all private tapes and paths. Applying the static comparison gives, for each prover, operators $W_x$ such that
\[
 \left|\Pr[\mathsf B_x,V=v\mid\omega]-\Tr(W_x\Pi_{x,\omega,v})\right|
 \le\epsilon_{\mathrm{path}},\qquad
 \sum_x\Tr W_x\le 1+\epsilon_{\mathrm{mass}}.
\]
Here $\mathsf B_x$ denotes submission of a well-formed record for $x$, and $\Pi_{x,\omega,v}$ is the projector for the path. Each $W_x$ has nonnegative weight on every stabilizer outcome. Its trace accounts for the prover's choice of $x$. The same $W_x$ works for \emph{all} $\omega,v$, which allows us to average over the verifier's private choices afterwards.

\subsection{Making rejection independent of the sample}\label{sec:overview-law}

A decision protocol bounds the probability of acceptance on a false statement. Here even a prover that is rejected half the time may be perfectly sound, provided the accepted half has the right distribution. How can we establish this when the operators $W_x$ may have negative eigenvalues?

We convert the circuit to real Clifford and $\CCZ$ gates with a small change in its output law. The honest prover supplies Bell pairs to move the computation between blocks by teleportation, and triples of qubits in the state $\CCZ\ket{+++}$ to implement the non-Clifford gates. The verifier checks these resources using only the adaptive measurements above. We describe the analysis for one normalized pseudo-state $W$.

\paragraph{Why four triples?}
For each physical injection the verifier reserves one of four triples uniformly at random, tests the other three and uses the reserved triple after a random Clifford operation. Write $\Mg$ for the projector onto $\CCZ\ket{+++}$. It is tempting to analyze this procedure by asking which triples were in the correct state. The example in \cref{rem:why-EF} shows why this fails. The putative probability of a correct triple can be negative.

Instead, consider the outcomes of the Pauli test with pass and fail effects $E=(I+\Mg)/2$ and $F=(I-\Mg)/2$. For the very same example these have probabilities $15/32$ and $17/32$. In the analysis we form a table of outcomes for \emph{all four} triples in every group, including the untested reserves, together with the Bell labels of all the links. This is a genuine probability distribution, even for correlated resources, since every entry is a nonnegative combination of stabilizer outcomes.

The Clifford average of~\cite{DSS26} gives an exact expansion for each row of this table (\cref{lem:four}). A group with no failures supplies a perfect triple. Two or more failures make no contribution. A single failure can contribute only through the choice of that position as the reserve. Its contribution is
\[
  -\frac{1}{4}\Mg+\frac{1}{14}\sum_{e\ne0}\Mg_e ,
\]
where the seven $\Mg_e$ are the nontrivial phase shifts of $\Mg$. The absolute coefficients sum to $3/4$. Consequently the total absolute weight of terms with at least $r$ such groups is at most $(3/4)^r$. We sum over a probability distribution on whole patterns, so there is no combinatorial factor for the choice of the $r$ groups.

\paragraph{From a signed sum to a distribution.}
On a link with a nonzero Bell label, random linear checks catch the error except with probability at most $2^{-k}$~\cite{BCGST02}. It suffices to consider the first such link. On the remaining terms with fewer than $r$ potentially faulty groups, a concatenated $15$-qubit Reed--Muller code detects every nontrivial phase fault of sufficiently low weight. The transversal action of $\CCZ$ is closely related to magic-state distillation~\cite{BK05,BH12,PR13}. We check the code before using the logical triples in the sampler.

Each of these terms therefore either contributes zero or contributes a scalar multiple of the same distribution $\tilde D_x$ of the converted circuit. For the accepted output vector $Q_W$ and some $c\in\mathbb R$, we obtain
\[
 Q_W=c\tilde D_x+R,\qquad \norm R_1\le 2^{-k}+(3/4)^r .
\]
Summing the coordinates shows that $c$ differs from the actual acceptance probability $a_W$ by at most $\norm R_1$. Hence $\frac{1}{2}\norm{Q_W-a_W\tilde D_x}_1\le 2^{-k}+(3/4)^r$. At no point did we divide by $a_W$.

\paragraph{The prover's remaining quantum state.}
The statistical guarantee appears to say nothing about a test that knows the proof and retains a quantum register. Fix a possible output $y$. A modified prover saves its classical submission and runs the test on its actual remaining register, pretending the verifier accepted and returned $y$. It submits the saved proof only if the test accepts. Applying the statistical guarantee to this prover bounds the contribution of $y$ to the distinguishing advantage. Summing over the $2^o$ possible outputs gives the full computational guarantee in \cref{thm:oneuse}. Each modified prover runs the test only once.

\subsection{One inner verification per tag}\label{sec:overview-compiler}

The compiler takes an argument for a single release whose computational guarantee includes the prover's remaining quantum state. The input may be chosen after the public key is known. Write $(p_R,k_R)=G(R)$ for its key generator on tape $R$. We require a fixed tape length, correctness for each supported key pair and an efficient public quantum sampler for $D_x$ (\cref{def:single-use}).

\begin{figure}[tbp]
\centering
\resizebox{.985\linewidth}{!}{%
\begin{tikzpicture}[
  unit/.style={rounded corners=2pt,draw=hair,fill=sky!60,inner sep=4pt,align=center,text=ink,minimum height=32pt,minimum width=131pt,font=\small},
  result/.style={unit,fill=mint},
  edge/.style={-Latex,draw=slate,semithick},
  tagtext/.style={font=\footnotesize,fill=white,text=slate,inner sep=2pt}]
\node[unit] (osp) at (0,0) {\textbf{Programmable OSP}\\Theorem~\ref{thm:posp}};
\node[unit] (compare) at (5.65,0) {\textbf{Static comparison}\\Lemma~\ref{lem:static-comparison}};
\node[unit] (oss) at (11.3,0) {\textbf{One-shot signatures}\\Definition~\ref{def:oss}};
\node[result] (adaptive) at (2.825,-1.91) {\textbf{Adaptive measurements}\\Theorem~\ref{thm:apcpm}};
\node[result] (sign) at (11.3,-1.91) {\textbf{Signing a string}\\Lemma~\ref{lem:bitwise}};
\node[unit] (ccz) at (0,-3.82) {\textbf{Three-qubit identities}\\Section~\ref{sec:triple}};
\node[result] (law) at (5.65,-3.82) {\textbf{Sampling on pseudo-states}\\Theorem~\ref{thm:pseudo-sampling}};
\node[result] (auth) at (11.3,-3.82) {\textbf{Authentication}\\Lemma~\ref{lem:auth}};
\node[unit] (prf) at (0,-5.73) {\textbf{Puncturable function}\\Lemma~\ref{lem:tree}};
\node[result] (one) at (5.65,-5.73) {\textbf{One-use sampling}\\Theorem~\ref{thm:oneuse}};
\node[result] (tag) at (5.65,-7.65) {\textbf{Tagged verification}\\Theorem~\ref{thm:selective}};
\node[result,draw=accent,line width=.9pt] (reuse) at (11.3,-7.65) {\textbf{Reusable sampling}\\Theorems~\ref{thm:compiler} and~\ref{thm:sampling}};
\draw[edge] (osp) -- (adaptive);
\draw[edge] (compare) -- (adaptive);
\draw[edge] (adaptive) -- (law);
\draw[edge] (ccz) -- (law);
\draw[edge] (law) -- (one);
\draw[edge] (oss) -- (sign);
\draw[edge] (sign) -- node[tagtext]{+ LWE digest} (auth);
\draw[edge] (prf.south) |- (tag.west);
\draw[edge] (one) -- node[tagtext]{+ classical $\iO$} (tag);
\draw[edge] (auth) -- (reuse);
\draw[edge] (tag) -- (reuse);
\end{tikzpicture}}
\caption{The one-use argument uses only $\LWE$. The compiler derives an inner key for each tag and uses one-shot signatures to bind each tag to one payload. The uniform instantiation of the signatures is given in \cref{sec:oss}.}\label{fig:roadmap}
\end{figure}

\paragraph{Deriving a key.}
Let $F_{\tk}$ be a puncturable pseudorandom function~\cite{GGM86,SW14}. The verifier publishes an obfuscation of the classical circuit
\[
                  s\longmapsto G_{\mathrm{pub}}(F_{\tk}(s))=p_{F_{\tk}(s)}.
\]
Anyone can derive a one-use public key for any tag. The verifier retains $\tk$ and can recover the corresponding private key. At a fixed tag $s^*$ we puncture the function, hardwire the public output there and then replace the key pair there by a fresh one. At every other tag the reduction can still answer arbitrary queries. But the one-use challenger will answer just \emph{one} query at $s^*$.

\paragraph{What if the first query asks only for the decision?}
The prover generates a list of one-shot verification keys as its tag $s$ and signs a digest of $x\Vert\pi$. The verifier checks the authentication publicly before reading the inner proof. Consider the first query at $s^*$ that passes this public check, even if the inner proof is rejected. The reduction obtains the entire answer from its challenger and keeps it private. If asked only for the decision, it returns only the bit. If asked for the sample later, it already has it. In the ideal experiment, drawing an independent sample early and keeping it hidden gives the same view as drawing it on the first accepted release.

This works as long as a tag authenticates only one payload. Different signatures of that payload cause no difficulty. Two distinct payloads give either a digest collision or two signatures on distinct messages under one of the one-shot verification keys. The forger may choose the key in the one-shot security game, just as the prover may choose the tag here.

\paragraph{Which error pays for guessing the tag?}
There are $2^h$ possible tags. A direct argument that paid for a signature forgery at each transition would require correspondingly strong signatures. Instead, we give the final test score zero on any transcript in which one tag authenticates two payloads. We apply this change in the real and ideal experiments and keep the rule in all intermediate experiments. The change in the distinguishing gap is bounded by the larger of the two endpoint conflict probabilities. Only the comparison of the tagged schemes is summed over $2^h$ tags (\cref{thm:compiler}).

Two details matter for this argument. First, the honest prover chooses its tag \emph{before} computing the proof it must sign. Fixed-message correctness for one-shot signatures suffices by signing each digest bit separately and accounting for both possible bits at every position (\cref{lem:bitwise}). Second, the digest width is fixed independently of the proof length. We can thus choose the tag length before setting the precision of the inner scheme to absorb the factor $2^h$ (\cref{thm:sampling}).
\FloatBarrier

\section{Preliminaries}\label{sec:prelims}

We fix notation and state our assumptions. We restate the results we use from the companion paper~\cite{DSS26} in our notation. The citations give the numbering in that paper, where the proofs appear.
\subsection{Notation and conventions}\label{sec:notation}

The security parameter is $\lambda$. Logarithms are to base two unless written $\ln$. A function is \emph{negligible} if it is eventually below every inverse polynomial. For an integer $k\ge 1$ we write $[k]=\{1,\dots,k\}$, and for a positive integer $S$ we write $[S]_0=\{0,\dots,S-1\}$. For a bit string $v$, $\abs{v}$ denotes its Hamming weight as an integer, and $u\cdot v$ denotes the inner product over $\F_2$; $u\odot v$ is the entrywise product. Membership is always written with the set on the right.

\paragraph{Residues.} For an integer modulus $q$ we identify $\Z_q$ with $\{0,\dots,q-1\}$ and write $\qabs{t}=\min_{j\in\Z}\abs{t-jq}$ for the circular magnitude of $t\in\Z_q$; for vectors and matrices $\norm{\cdot}_\infty$ is the maximum circular magnitude of an entry. For even $q$, $\rnd\colon\Z_q\to\{0,1\}$ returns the bit $\beta$ whose centre $\beta q/2$ is nearer in circular distance, with ties resolved towards $0$.

\paragraph{Distributions.} For finitely supported nonnegative measures (subdistributions) $P,Q$ on the same set, $\norm{P-Q}_1=\sum_y\abs{P(y)-Q(y)}$, and $\TV(P,Q)=\frac12\norm{P-Q}_1$ when both are probability distributions. The trace distance between density operators is $\frac12\norm{\rho-\sigma}_1$. For unit vectors $\psi,\phi$,
\begin{equation}\label{eq:pure-td}
\tfrac12\bigl\|\proj{\psi}-\proj{\phi}\bigr\|_1=\sqrt{1-\abs{\braket{\psi}{\phi}}^2}\le\norm{\psi-\phi},
\end{equation}
as one sees by diagonalising the difference in the span of the two vectors (its eigenvalues are $\pm\sqrt{1-\abs{\braket{\psi}{\phi}}^2}$) and using $1-\abs{\braket{\psi}{\phi}}^2\le 2(1-\abs{\braket{\psi}{\phi}})\le 2-2\,\mathrm{Re}\braket{\psi}{\phi}=\norm{\psi-\phi}^2$.

\paragraph{Public headers.} Every scheme is parametrised by a public header $\mathbf{B}$ that fixes the language or universal verifier, circuit descriptions, the padded input length $n$, the output length $o$ where applicable, and all resource bounds. These quantities are polynomially bounded in $\lambda$. Encodings are unambiguous and padded; an exterior string with invalid syntax is rejected. Where a theorem is stated for sufficiently large parameters, the threshold depends only on the constants of the assumptions in use ($\delta$ and $d_{\mathrm{LWE}}$ of \cref{ass:lwe}, and $\alpha,k_0$ of \cref{ass:io} or the exponent of a signature scheme where these are used) and on the fixed polynomials of the construction and of the header family; it never depends on the adversary. A \emph{circuit size} is an upper bound in the indicated gate model, so a reduction of smaller size may always be padded.

\begin{definition}[Algorithms, games and adversary classes]\label[definition]{def:adversaries}
PPT and QPT denote uniform classical randomised and uniform quantum polynomial-time algorithms; the public size parameters are supplied to all algorithms. A \emph{game at budgets $(T,Q)$} quantifies over nonuniform quantum circuits with at most $T$ gates and hardwired bits in total, where the count includes the number of qubits of an auxiliary quantum advice state that is independent of the fresh coins of the game, and with at most $Q$ calls to the indicated oracles. Local computation may be adaptive, and the cost of implementing an oracle is charged to the reduction that implements it.
\begin{itemize}
\item A \emph{qualitative} claim at these budgets asserts that for every pair of polynomials $(T,Q)$ the supremum advantage is negligible.
\item A \emph{uniform-only} claim instead quantifies separately over each uniform algorithm family, with no advice; this applies both to senders and to final tests.
\item A \emph{coherent call} to a deterministic function $f$ with one-bit output applies $\ket{z,b}\mapsto\ket{z,b\oplus f(z)}$, extended by linearity, possibly with an enable wire (a controlled call). A \emph{classical call} measures the whole input register in the computational basis, applies $f$ and returns the output in a classical register. Neither kind gives access to the implementation of $f$ or to its key.
\item A reduction may receive independently supplied tensor copies of the initial advice of an adversary, provided their total size is charged; it never copies a live unknown state.
\end{itemize}
\end{definition}

\subsection{Quantum computation}\label{sec:quantum}

\paragraph{Gate set.} We work with classical Boolean computation and the native quantum gate set
\[
\Had,\qquad T=\diag(1,e^{i\pi/4}),\qquad X,\qquad \CNOT,\qquad \text{Toffoli},
\]
together with ancillas initialised to $\ket 0$ and measurement in the computational basis. Inverses are available since $T^{-1}=T^7$; moreover $S=T^2$, $Z=T^4$, $\CZ=(I\otimes \Had)\CNOT(I\otimes\Had)$ and $\CCZ=(I\otimes I\otimes \Had)\,\mathrm{Toffoli}\,(I\otimes I\otimes\Had)$. (The letter $T$ also denotes size budgets; the meaning is always clear from context.) Clean reversible evaluation of a Boolean circuit with $s$ gates on $u$ inputs uses $O(s+u)$ reversible gates and wires: compute every AND into a fresh zero wire with a Toffoli, implement XOR and negation by CNOT and $X$, copy the result, and reverse the computation. A register of measured bits may control later gates, and a bounded-arity classically controlled gate can be applied coherently by including its control in the unitary.

\paragraph{Paulis and Cliffords.} A Hermitian Pauli operator on $m$ qubits is $P=\zeta X^{s_X}Z^{s_Z}$ with $s=(s_X,s_Z)\in\F_2^{2m}$ and $\zeta\in\{\pm1,\pm i\}$ such that $P$ is Hermitian, i.e.\ $\zeta^2=(-1)^{s_X\cdot s_Z}$. We call $s$ the \emph{label} of $P$. Two Paulis with labels $s,s'$ commute iff $s_X\cdot s'_Z+s'_X\cdot s_Z=0$; this symplectic form is nondegenerate. A list of Paulis is \emph{independent} if its labels are linearly independent. A Clifford unitary conjugates Paulis to Paulis.

\paragraph{Uniform gate synthesis.} Nonnative bounded-arity gates are approximated with explicit precision; \cite{DSS26} proves the following by the linear-combination-of-unitaries method with oblivious amplitude amplification in the form of \cite[Eq.~(13)]{BCCKS15}.

\begin{lemma}[Uniform approximation on clean inputs {\cite[Lemma~\companion{lem:synthesis}]{DSS26}}]\label[lemma]{lem:synthesis}
Fix a constant $a$. Let $U$ be a unitary on at most $a$ qubits whose entries can be computed to additive error $2^{-b}$ in time polynomial in $b$ and its description length. For every $0<\eps<1$ a deterministic classical algorithm constructs a native unitary $V$ acting on the $a$ target qubits and on extra wires such that, for the isometry $\iota\ket\psi=\ket{0\cdots0}\ket\psi$ adjoining the extra wires in state zero,
\[
\opnorm{V\iota-\iota U}\le\eps.
\]
The algorithm runs in time polynomial in the description length and $\lceil\log(1/\eps)\rceil$, and the numbers of gates and extra wires are $O_a(1+\log(1/\eps))$. The approximation includes the global phase and holds on arbitrary entangled inputs.
\end{lemma}

\begin{corollary}[Composing the precision budget {\cite[Corollary~\companion{cor:precision}]{DSS26}}]\label[corollary]{cor:precision}
Consider a quantum algorithm in which at most $G_*$ gate locations on any branch are replaced by the circuits of \cref{lem:synthesis}, each with accuracy $\eps/\max(1,G_*)$ and fresh scratch wires. Then the law of every classical output changes by at most $\eps$ in total variation.
\end{corollary}

\subsection{Learning with errors and a finite error sampler}\label{sec:lwe}

For a real $s>0$ let $D_s$ denote the discrete Gaussian on $\Z$ with mass proportional to $\exp(-\pi j^2/s^2)$ at $j$.

\begin{assumption}[Quantitative decision LWE]\label[assumption]{ass:lwe}
There are constants $0<\delta<1$ and $d_{\mathrm{LWE}}$ such that for every power of two $d\ge d_{\mathrm{LWE}}$, with
\[
q=d^{32},\qquad \ell=\log q=32\log d,\qquad M=d\ell+4d+1,
\]
the following holds. For independent uniform $A\in\Z_q^{M\times d}$, $s\in\Z_q^d$, $u\in\Z_q^M$ and $e\in\Z^M$ with independent coordinates distributed according to $D_d$, every quantum circuit of size at most $2^{d^\delta}$ (in the sense of \cref{def:adversaries}) distinguishes $(A,As+e\bmod q)$ from $(A,u)$ with advantage at most $2^{-d^\delta}$.
\end{assumption}

Thus an LWE instance has dimension $d$, $M$ samples, modulus $q=d^{32}$ and discrete Gaussian errors of width parameter $d$, so the ratio of the width parameter to the modulus is $d^{-31}$ (the standard deviation is asymptotic to $d/\sqrt{2\pi}$). Since $q$ is a power of two, residues have canonical $\ell$-bit representations. Worst-case to average-case reductions relate LWE with polynomial modulus and inverse-polynomial noise rate to standard lattice problems, by a quantum reduction \cite{Reg05} and by a classical one \cite{BLPRS13}; we use none of them and assume the subexponential quantitative statement directly. Throughout we put
\[
d_0=\max\{d_{\mathrm{LWE}},2^{17}\};
\]
every LWE dimension below is a power of two $d\ge d_0$, so that \cref{ass:lwe} applies, the numerical conditions of the constructions of \cite{DSS26} hold \cite[Lemma~\companion{lem:numerics}]{DSS26}, and so does the following condition, which the digest of \cref{sec:auth} needs. Different uses may take different dimensions, always with independent coins.

\begin{lemma}[Digest margin]\label[lemma]{lem:digest-margin}
For every power of two $d\ge2^{17}$, with $q,M$ as in \cref{ass:lwe},
\[
\frac{2Me^{-\pi d^2}}{1-e^{-2\pi}}+\frac{2Md^2+1}{q}\le\frac14 .
\]
\end{lemma}

\begin{proof}
Write $x=\log d\ge17$. Since $4+1/d\le x$, we have $M=d(32x+4)+1\le33dx$. The first term is at most $67dx\,e^{-\pi d^2}\le2^{-d}$, and the second is at most $(66d^3x+1)d^{-32}\le67xd^{-29}<2^{-400}$.
\end{proof}

\begin{remark}[Parameter scaling]\label[remark]{rem:scaling}
Suppose a reduction must reach advantage $2^{-D_*}$ against size $T_*$, and let $\mathsf{b}$ bound $D_*+\log(T_*+2)+\lambda$ plus all public lengths fixed before the keys in question are generated. Fix an integer $a>1/\delta$ and let $d$ be the least power of two with $d\ge\max\{d_0,(\mathsf b+10)^a\}$. Then $d\le2\max\{d_0,(\mathsf b+10)^a\}$ and $d^\delta\ge(\mathsf b+10)^{a\delta}$ with $a\delta>1$, so for any fixed constant $c'$, $d^\delta\ge c'(\mathsf b+\log d)$ as soon as $\mathsf b$ exceeds a threshold depending only on $c'$, $\delta$, $a$ and $d_0$. This absorbs any fixed polynomial simulation overhead in $(\mathsf b,d)$ and any polynomial number of hybrid steps. Hardwired addresses, masks, controllers and tests count towards size, and multipliers that arise from summing over events are included in $D_*$.
\end{remark}

\paragraph{A finite error sampler.} Honest algorithms sample errors from a bounded dyadic approximation of $D_d$. Let $F_j$ be the cumulative distribution function of $D_d$ conditioned on $[-d^2,d^2]\cap\Z$. Compute each $F_j$ to error $2^{-3d-2}$, round down to the grid $2^{-(3d+2)}\Z$, clip to $[0,1]$, take running maxima from $j=-d^2$ upwards and set the last threshold to one. The sampler $e\colon\{0,1\}^{3d+2}\to[-d^2,d^2]\cap\Z$ reads its input as a multiple $\kappa$ of $2^{-(3d+2)}$ in $[0,1)$ and returns the least $j$ whose threshold exceeds $\kappa$.

\begin{lemma}[Finite sampler {\cite[Lemma~\companion{lem:sampler}]{DSS26}}]\label[lemma]{lem:sampler}
The sampler $e$ is computable in time polynomial in $d$. For a uniform input, $e$ is within total variation $\nu_1=(2d^2+1)2^{1-3d}+2e^{-\pi d^2}/(1-e^{-2\pi})$ of $D_d$, and a column of $M$ independent samples is within
\begin{equation}\label{eq:nu}
\nu=M\Bigl((2d^2+1)2^{1-3d}+\frac{2e^{-\pi d^2}}{1-e^{-2\pi}}\Bigr)=2^{-\Omega(d)}
\end{equation}
of $D_d^M$.
\end{lemma}

We also use the tail bound with which the proof of \cref{lem:sampler} begins:
\begin{equation}\label{eq:tail}
\Pr_{e\sim D_d}\bigl[\abs e>d^2\bigr]\le\frac{2e^{-\pi d^2}}{1-e^{-2\pi}} .
\end{equation}
Indeed, the normaliser of $D_d$ is at least one, and for $j=d^2+t$ with $t\ge1$ we have $\pi j^2/d^2\ge\pi d^2+2\pi t$, so the two tails have mass at most $2e^{-\pi d^2}\sum_{t\ge1}e^{-2\pi t}$.

\subsection{Stabilizer-positive functionals}\label{sec:pseudostates}

For a commuting list $C=(C_1,\dots,C_k)$ of Hermitian Paulis on $m$ qubits and signs $v\in\{\pm1\}^k$, the \emph{joint outcome projector} is
\[
\Pi_{C,v}=\prod_{i=1}^k\frac{I+v_iC_i}{2}.
\]
It is an orthogonal projector, possibly zero; the empty list gives $I$.

\begin{lemma}[Rank of joint outcomes {\cite[Lemma~\companion{lem:rank}]{DSS26}}]\label[lemma]{lem:rank}
If $C$ is independent, then $\rank\Pi_{C,v}=2^{m-k}$ for every $v$. In general a nonzero $\Pi_{C,v}$ equals $\Pi_{C',v'}$ for any maximal independent sublist $C'$ with the corresponding signs $v'$, and it is a sum of rank-one projectors onto pure stabilizer states.
\end{lemma}

\begin{definition}[Pseudo-states]\label[definition]{def:pseudostate}
Let $\Lam_m$ be the set of Hermitian operators $W$ on $m$ qubits with $\Tr W=1$ and $\Tr(W\Pi_{C,v})\ge0$ for every commuting list $C$ and every $v$. Elements of $\Lam_m$ are called \emph{pseudo-states}, and $\Lam_m^+=\{cW:c\ge0,\ W\in\Lam_m\}$.
\end{definition}

By \cref{lem:rank}, $W\in\Lam_m$ iff $W$ has unit trace and is nonnegative on every pure stabilizer state; thus $\Lam_m$ is exactly the polytope of stabilizer-positive functionals of Zurel, Okay and Raussendorf \cite[Eq.~(1)]{ZOR20}. A pseudo-state can have negative eigenvalues: $W=(I+X+Z)/2$ has eigenvalues $(1\pm\sqrt2)/2$, yet its values on the six single-qubit stabilizer states are $1,0,1,0,\frac12,\frac12$.

The closure of $\Lam$ under stabilizer operations underlies the hidden-variable model of \cite{ZOR20} (closure under Pauli measurements is \cite[Lemma~1]{ZOR20}); we use it in the following form.

\begin{lemma}[Closure under stabilizer experiments {\cite[Lemma~\companion{lem:closure}]{DSS26}}]\label[lemma]{lem:closure}
Let $W\in\Lam_m$ be the input to an adaptive experiment that uses Clifford gates, ancillas in pure stabilizer states, Pauli measurements, discarding of registers, independent classical randomness and classical control. Then:
\begin{enumerate}
\item every unnormalised residual operator (the image of $W$ along a branch) belongs to the corresponding $\Lam^+$;
\item the branch probabilities are nonnegative and sum to one;
\item conditioning on an outcome of positive probability leaves a normalised element of $\Lam$ on the remaining registers;
\item every score with values in $[-1,1]$ has expectation in $[-1,1]$.
\end{enumerate}
\end{lemma}

\subsection{Cryptographic primitives}\label{sec:primitives}

\begin{definition}[Generators, one-way functions and puncturable functions]\label[definition]{def:prg-owf-pprf}
\leavevmode
\begin{enumerate}
\item A deterministic classical polynomial-time map $G\colon\{0,1\}^u\to\{0,1\}^{u+g}$ with $g>0$ is a \emph{generator with error $\gamma$ at size $T$} if every size-$T$ test distinguishes $G(U_u)$ from $U_{u+g}$ with advantage at most $\gamma$, where $U_j$ is uniform on $\{0,1\}^j$.
\item A deterministic classical polynomial-time family $(f_u)_u$ is \emph{one-way with inversion bound $\beta(T)$} if $\Pr_{z\leftarrow U_u}[f_u(\mathcal I(1^u,f_u(z)))=f_u(z)]\le\beta(T)$ for every size-$T$ inverter $\mathcal I$. It is \emph{subexponentially secure} if for a constant $\rho>0$ this holds at $T=2^{u^\rho}$ with $\beta(T)\le2^{-u^\rho}$ for all large $u$.
\item A keyed function $F_{\tk}\colon\{0,1\}^a\to\{0,1\}^b$ with classical polynomial-time key generation is \emph{puncturable with error $\epstree$ at size $T$} \cite{SW14} if a classical polynomial-time algorithm $\Punct(\tk,z)$ returns a string $\tk\{z\}$ from which a deterministic evaluator computes $F_{\tk}(x)$ exactly for every $x\ne z$ and every key, and for every fixed $z$ the distributions $(\tk\{z\},F_{\tk}(z))$ and $(\tk\{z\},U_b)$ are $\epstree$-indistinguishable at size $T$. This is a fixed-address game: there is no adaptive target and no evaluation oracle.
\end{enumerate}
\end{definition}

\begin{definition}[Indistinguishability obfuscation \cite{BGIRSVY01,GGHRSW13}]\label[definition]{def:io}
A classical PPT compiler $\iO(1^k,C)$ for deterministic classical circuits returns a classical circuit of polynomial size that computes $C$ on every input, for every choice of coins. For two circuits $C_0,C_1$ with the same input and output widths, padded to the same size and computing the same function, and for every quantum test $\mathcal D$ of the specified size,
\[
\bigl|\Pr[\mathcal D(\iO(1^k,C_0),\mathsf{aux})=1]-\Pr[\mathcal D(\iO(1^k,C_1),\mathsf{aux})=1]\bigr|\le\epsio,
\]
where $\mathsf{aux}$ is auxiliary information independent of the fresh obfuscation coins. Jointly sampled equivalent pairs with common auxiliary information are covered by fixing the classical pair first and averaging.
\end{definition}

\begin{assumption}[Post-quantum subexponential iO]\label[assumption]{ass:io}
There are an obfuscator as in \cref{def:io} and constants $\alpha>0$ and $k_0$ such that for every $k\ge k_0$ and every pair of functionally equivalent circuits of size at most $k$, padded to a common size at most $k$, $\epsio\le2^{-k^\alpha}$ against quantum tests of size $2^{k^\alpha}$. (Circuits of size $C$ are obfuscated with parameter $k\ge C$; this is the usual requirement for circuits of polynomial size, specialised to the polynomial $k\mapsto k$.)
\end{assumption}

\begin{definition}[Fixed-output collision resistance]\label[definition]{def:crh}
A classical PPT generator publishes a key $A$ of a deterministic polynomial-time map $H_A\colon\{0,1\}^p\to\{0,1\}^L$, where the key distribution and $L$ are fixed independently of the eventual input length $p\ge1$. For each such length fixed independently of the key,
\[
\beta_H(T)=\sup_{\abs{\mathcal F}\le T}\Pr\bigl[a\ne a',\ H_A(a)=H_A(a')\bigr],\qquad (a,a')\leftarrow\mathcal F(A),
\]
where $\mathcal F$ is quantum and both outputs must be $p$-bit strings.
\end{definition}

\subsection{Quantum sampling}\label{sec:sampbqp}

In the standard formulation of Aaronson \cite[Definition~11]{Aar14}, a sampling problem is a family of laws $(\mathcal D_x)_x$, and it belongs to SampBQP if a quantum algorithm, given $x$ and a precision $\varepsilon$ in unary, samples within total variation $\varepsilon$ of $\mathcal D_x$ in time polynomial in $\abs x$ and $1/\varepsilon$. We use a native-circuit version of SampBQP. A legal $n$-bit input $x$ specifies a padded quantum circuit over a fixed gate set together with its classical input, within the bounds of the header; syntax and wire bounds are checked deterministically. Reading the $o$ designated output wires in the computational basis at the end, all other wires being discarded, induces a law $D_x$ on $\{0,1\}^o$. Uniform sampling problems with a precision input are covered by first generating the circuit and including its size in the bounds; generating it may take time polynomial in $1/\varepsilon$, a cost that a logarithmic dependence on the inverse verification error does not remove. If that circuit approximates a desired law to variation $\delta_x$, the comparisons below change by at most $\delta_x$ for an honest release and by at most the accepted mass times $\delta_x$ for the soundness comparison of one release (\cref{lem:elementary}); under adaptive reuse one couples the fresh draws label by label until the first disagreement, which costs at most $q_c\sup_x\delta_x$ over $q_c$ calls.

\subsection{Results from the companion paper}\label{sec:companion}

The following constructions and results are taken from \cite{DSS26}, which proves them under \cref{ass:lwe}.

\subsubsection{A puncturable function}\label{sec:tree}

We build a length-extending generator with a fixed-length random tape from \cref{ass:lwe} and use it in the tree construction of Goldreich, Goldwasser and Micali \cite{GGM86}, which is puncturable in the sense of \cref{def:prg-owf-pprf} \cite{SW14,BW13,KPTZ13,BGI14}. The loss is explicit, with a fixed polynomial overhead and an exponentially small error.

\begin{construction}[Seed expansion {\cite[Construction~\companion{con:prg}]{DSS26}}]\label[construction]{con:prg}
Fix a dimension $d$ with the parameters $q,\ell,M$ of \cref{ass:lwe}. Let $e\colon\{0,1\}^{r}\to[-d^2,d^2]^M$ apply the finite sampler of \cref{lem:sampler} to $M$ consecutive blocks of $3d+2$ bits, so $r=M(3d+2)$. Put
\[
b_0=\lceil\log(2d^2+1)\rceil,\qquad t=r-Mb_0-4d .
\]
A seed consists of a uniform $A\in\Z_q^{M\times d}$, a uniform $s\in\Z_q^d$, a uniform tape $U\in\{0,1\}^r$ and a uniform binary affine map $L\colon\{0,1\}^r\to\{0,1\}^t$ (a $t\times r$ matrix and a translation vector). Define
\[
G(A,s,U,L)=\bigl(A,\ L,\ As+e(U),\ L(U)\bigr),
\]
with the canonical binary encodings. The seed has $u_0=Md\ell+d\ell+r+t(r+1)$ bits, and the output exceeds it by the \emph{gain} $g=(M-d)\ell-Mb_0-4d$, which is positive (as is $t$) for $d\ge d_0$ \cite[Lemma~\companion{lem:numerics}]{DSS26}, since $\ell=32\log d$ while $b_0\le2\log d+2$.
\end{construction}

\begin{construction}[Expansion and the tree {\cite[Construction~\companion{con:tree}]{DSS26}}]\label[construction]{con:tree}
To \emph{expand} a seed to $L'$ bits, iterate $G$: use the first $u_0$ output bits as the next seed and append the remaining $g$ bits to the output, until $L'$ bits are available, then truncate. For an address length $a$ and output length $b$ let
\[
I=1+\bigl\lceil(2u_0+b)/g\bigr\rceil ,
\]
which bounds the number of calls to $G$ needed to expand a seed to either $2u_0$ or $b$ bits. The key $\tk$ is a uniform root seed. Every node of the complete binary tree of depth $a$ carries a seed; the two children of a node with seed $\sigma$ carry the two halves of the expansion of $\sigma$ to $2u_0$ bits. For $x\in\{0,1\}^a$, $F_{\tk}(x)$ is the expansion to $b$ bits of the seed of the leaf reached by following the bits of $x$. To \emph{puncture} at $z$, store $z$ together with the $a$ seeds of the siblings of the nodes on the path to $z$; to evaluate at $x\ne z$, start from the stored sibling at the first position where $x$ and $z$ differ and follow the remaining bits of $x$.
\end{construction}

\begin{lemma}[Puncturable expansion {\cite[Lemma~\companion{lem:tree}]{DSS26}}]\label[lemma]{lem:tree}
Assume that every test below, including the reduction, fits the size bound of \cref{ass:lwe}.
\begin{enumerate}
\item One call of $G$ on a uniform seed is $\gamma$-indistinguishable from uniform, where $\gamma=2^{-2d-1}+\nu+2^{-d^\delta}$ and $\nu$ is from \eqref{eq:nu}.
\item Expanding a uniform seed to at most $\max(2u_0,b)$ bits is $I\gamma$-indistinguishable from uniform.
\item $F$ is puncturable with error $\epstree=(2a+1)I\gamma$: for every fixed $z$, $(\tk\{z\},F_{\tk}(z))$ and $(\tk\{z\},U_b)$ are $\epstree$-indistinguishable, and $\tk\{z\}$ evaluates $F_{\tk}$ exactly at every $x\ne z$.
\item Puncturing and evaluation use at most $(a+1)I$ calls of $G$.
\end{enumerate}
\end{lemma}

\begin{corollary}[One-way functions from LWE {\cite[Corollary~\companion{cor:owf}]{DSS26}}]\label[corollary]{cor:owf}
Let $f_{u_0}(z)$ be the expansion of $z\in\{0,1\}^{u_0}$ to $2u_0$ bits. Every inverter whose size, together with the expansion test and the reductions above, fits $2^{d^\delta}$ inverts with probability at most $I\gamma+2^{-u_0}$. Consequently \cref{ass:lwe} yields a subexponentially secure one-way function on all sufficiently large input lengths, for instance with exponent $\rho=\delta/8$.
\end{corollary}

\subsubsection{Programmable oblivious state preparation}\label{sec:osp}

Oblivious state preparation (OSP) lets a classical sender cause a quantum receiver to hold an eigenstate of a hidden single-qubit basis, while the sender can predict the eigenvalue from a classical reply. We use the chosen-input OSP of Bartusek and Khurana \cite[Definition~4.1]{BK24}, in the two-message form defined right after that definition, with the two bases $X$ and $Y$ (a fixed Clifford maps the conventional pair $Z,X$ to $X,Y$), and a programmable form in which the hidden basis is computed from a public address by a hidden program.

\begin{definition}[Two-message chosen-input OSP {\cite[Definition~\companion{def:osp}]{DSS26}}]\label[definition]{def:osp}
At a public security parameter, on input $b\in\{0,1\}$ the classical PPT sender samples a public message $p$ and a private state $k$. The QPT receiver, on input $p$, sends a classical reply $r$ and keeps one qubit. The deterministic classical polynomial-time sender output $l=\Dec(k,r)$ predicts the eigenvalue $(-1)^l$ obtained by measuring the qubit with $O_0=X$ or $O_1=Y=iXZ$ according to $b$, with error at most $\eta$; and for every size-$T$ test the laws of $p$ for $b=0$ and $b=1$ are $\xi$-indistinguishable. All fields have fixed polynomially bounded lengths. The error is over both parties' coins for each fixed bit unless it is specified per key.
\end{definition}

\begin{definition}[Programmable OSP with restricted decoding {\cite[Definition~\companion{def:posp}]{DSS26}}]\label[definition]{def:posp}
A padded public \emph{layout} $\Lay$ is a Boolean circuit that computes an output bit $f_z(a)$ from $p$ private description bits $z$ and a public address $a$. The scheme consists of:
\begin{itemize}
\item classical PPT key generation $(\pk,k)\leftarrow\Gen(\Lay,z)$ by the sender, who publishes $\pk$ and keeps $k$, which contains $z$ and $\pk$;
\item public QPT preparation $\Prep(\pk,a)$, which uses fresh workspace and returns a classical reply $r$ and a qubit;
\item deterministic total classical polynomial-time decoding $\Dec(k,a,r)\in\{0,1\}$.
\end{itemize}
\emph{Correctness.} For every supported key pair and every address $a$, measuring the qubit with $O_{f_z(a)}$ yields $(-1)^{\Dec(k,a,r)}$ except with probability at most $\eta$.

\emph{Hiding with restricted decoding.} Let $z_0,z_1$ be two descriptions for the same layout, let $S$ be a set of addresses with an efficient membership circuit such that $f_{z_0}(a)=f_{z_1}(a)$ for every $a\in S$, and let an efficient circuit compute this common bit on $S$. A test receives $\pk$ generated from $z_\beta$ and controlled coherent access to the oracle
\[
\mathcal O_S\colon\ \ket{a,r,c}\longmapsto\ket{a,r,c\oplus\ind_{a\in S}\Dec(k,a,r)} ,
\]
which it may apply to arbitrary addresses and fabricated replies in superposition. The absolute difference between its acceptance probabilities for $\beta=0$ and for $\beta=1$ is at most $\xi$. The descriptions, the set, the common-mode circuit and auxiliary information may be correlated with each other but are independent of the fresh coins of $\Gen$; fixing them and averaging suffices. The membership and common-mode circuits, the test and all simulated oracle calls (including controls and uncomputation) are charged to the reduction budget, and the bound holds for every number of calls that fits this budget. The empty set gives ordinary hiding.

\emph{Compact local decoding.} There are a public map $\Cache(\pk,a)$, a secret $\LocalKey(k)$ and a deterministic total local decoder $\alg{LocDec}$ such that $\alg{LocDec}(\LocalKey(k),\Cache(\pk,a),f_z(a),r)=\Dec(k,a,r)$ for all $a,r$. The lengths of the cache and the local key and the running time of $\alg{LocDec}$ are bounded by a polynomial in the local security and repetition parameters, independently of the length and depth of the program and of the address length. Computing the cache and the mode is charged separately.
\end{definition}

\begin{theorem}[Programmable OSP from LWE {\cite[Theorem~\companion{thm:posp}]{DSS26}}]\label[theorem]{thm:posp}
Let $D=M\ell$, let $h$ be the number of encrypted transitions of the compiled layout (including a forced final copy), and let $\nrep$ be odd. Under \cref{ass:lwe}, for every power of two $d\ge d_0$ the scheme of \cite[Construction~\companion{con:posp}]{DSS26} realises \cref{def:posp} with
\[
\eta=e^{-\nrep/8},\enspace \xi=4\bigl(4\Gamma(2M)+2h\Gamma(M)+\Gamma(p)\bigr),\enspace \Gamma(c)=2^{-2d}+2cD\bigl(2^{-d^\delta}+\nu\bigr),
\]
where $\nu$ is from \eqref{eq:nu}. The prediction bound refers to ideal rotations, and every final circuit in the reduction must fit size $2^{d^\delta}$.
\end{theorem}

The local decoder is compact in the following sense; we use it when hidden programs that are generated later decode earlier helpers.

\begin{lemma}[Compact local interface {\cite[Lemma~\companion{lem:compact}]{DSS26}}]\label[lemma]{lem:compact}
For every supported key and address, the local computation of the scheme of \cref{thm:posp}, given the canonical cache and the correct mode, returns exactly the full decoder's bit on every reply. Its running time and the lengths of the local key, the cache and the reply are polynomial in $d$ and $\nrep$, independently of the program depth, the description length and the address length.
\end{lemma}

If $U(d,\nrep)$ bounds the combined length of a compact secret, a cache and a reply together with the cost of the local decoder, then $U$ is a fixed polynomial in $d$ and $\nrep$ \cite[Section~\companion{sec:compact}]{DSS26}.

\paragraph{Sizes and precision.} The following counts are from \cite[Section~\companion{sec:osp}]{DSS26}. In the scheme of \cref{thm:posp} every chain has $h+1$ matrices. With two shared terminal matrices and the hash, the public and additional private bit counts per helper, excluding the layout, are
\begin{align*}
P_{\mathrm{row}}&=\ell\bigl[(4h+3)Md+(4p+4hM+2M)MD\bigr],\\
K_{\mathrm{row}}&=p+(4h+2)M+4(p+hM)dD\ell ,
\end{align*}
the latter storing the description, the $4h+2$ distinct projections of the chains and the openings of the chain ciphertexts. The cache has $4M\ell$ bits. A trial reply consists of $2M$ image residues, $2MD$ residues of hash inputs, $D$ responses each with one bit and $2d+4D+2M$ residues, and $2d+4D$ frequency residues, so
\[
R_1=D+\ell\bigl[2M+2MD+D(2d+4D+2M)+2d+4D\bigr],\quad R_{\mathrm{row}}=\nrep R_1+\nrep-1 .
\]
Generation uses $(4h+3)(M-1)(d\ell+1)+(4p+4hM+2M)D(d\ell+M(3d+2))$ random bits. With $u=M+D+d+\ell+2$ and $C$ the number of padded wires and gates of the layout including inputs, a coarse bound per helper for generation, preparation or decoding is $O((C+1)(\nrep+1)u^{16})$ bit operations or exact rotation gates; this includes the $D$ hash evaluations, reversible cleanup and the sampler tables. Approximating each of $G_*$ rotations to clean-input isometry error $\eps/G_*$ costs a factor $\poly\log(G_*/\eps)$ and changes every outcome law by at most $\eps$ (\cref{lem:synthesis,cor:precision}). Only honest quantum circuits require such rotations.

\subsubsection{A binary mask, a sign rule and one comparison}\label{sec:mask}

A private commuting Pauli measurement obtains all the signs of a commuting list of Paulis from a single classical record; \cite{DSS26} realises it by the following mask and sign rule, and proves a comparison with one stabilizer-positive functional.

For a label $s=(s_X,s_Z)\in\F_2^{2m}$ put $Js=(s_Z,0)$. On $m$ data qubits followed by $m$ additional qubits prepared in $\ket+$, the \emph{enlarged operator} $\zeta X^sZ^{Js}$ acts as $P=\zeta X^{s_X}Z^{s_Z}$ on the data and as $X^{s_Z}$ on the additional qubits, hence as $P$ on the data whenever the additional qubits are in $\ket{+}^{\otimes m}$. If $L$ is the span of the labels of a commuting list, then $s\cdot Js'=s_X\cdot s'_Z=s'_X\cdot s_Z=s'\cdot Js$ for all $s,s'\in L$.

Let $\Net\in\F_2^{N\times2m}$ have as rows $a_1^\top,\dots,a_N^\top$ the $N=\sum_{j=1}^3\binom{2m}{j}$ distinct nonzero binary vectors of weight at most three, in lexicographic order. For $b\in\F_2^N$ put
\[
\Tsym_b=\Net^\top\diag(b)\Net=\sum_{j}b_ja_ja_j^\top .
\]

\paragraph{Symmetric extension.} Given a commuting list with label span $L$, compute a symmetric $\Tsym$ with $\Tsym s=Js$ for all $s\in L$ as follows. Scan the labels of the list and then the standard basis, retaining a vector exactly when it increases the span; this gives a basis $u_1,\dots,u_{2m}$ whose first $\dim L$ elements span $L$. Prescribe $u_r^\top\Tsym u_v=u_r^\top Ju_v$ for all $r$ and all $v\le\dim L$, prescribe the transposed entries by symmetry (these agree on $L\times L$ by the identity above), and set the remaining entries to zero. Then $\Tsym u_v=Ju_v$ for $v\le\dim L$, as required. This \emph{fixed extension rule} is deterministic.

\paragraph{The mask.} For $\gamma\in\{0,1\}^{\binom{2m}{3}}$ define $\Mask(\Tsym,\gamma)$ as the solution $b$ of
\begin{equation}\label{eq:mask}
\Tsym_b=\Tsym
\end{equation}
whose weight-three coordinates are given by $\gamma$ in order. Every off-diagonal entry of \eqref{eq:mask} then determines the unique remaining weight-two coordinate, and every diagonal entry determines the weight-one coordinate. This is a bijection between free strings and solutions, so a uniform $\gamma$ gives a uniform solution.

\begin{construction}[Static PCPM from two-message OSP {\cite[Construction~\companion{con:spcpm}]{DSS26}}]\label[construction]{con:spcpm}
Use $N$ copies of the OSP of \cref{def:osp} with modes $O_0=X$ and $O_1=Y$, with public and reply fields padded to fixed common lengths and total deterministic local decoding.
\begin{enumerate}
\item $\Gen(\Lay,C)$: compute $L$ and $\Tsym$, sample a uniform $\gamma$ and set $b=\Mask(\Tsym,\gamma)$. For each row $j$ run the OSP sender on $b_j$ with independent coins, obtaining $(p_j,k_j)$. Publish $\pk=(\Lay,(p_j)_j)$ and keep $\vk=(\pk,C,b,(k_j)_j)$.
\item $\Prove(\pk,\rho)$: append $m$ qubits in $\ket+$ to $\rho$. Run the OSP receiver independently on each $p_j$, obtaining a reply $t_j$ and a target qubit. With the $2m$ enlarged data wires as controls, apply a CNOT for every nonzero entry of $\Net$, implementing $\ket y\ket w\mapsto\ket y\ket{w+\Net y}$. Measure the controls in the $X$ basis and the targets in the $Z$ basis, with outcome bits $p\in\F_2^{2m}$ and $z\in\F_2^N$ (bit zero meaning sign $+1$). Send $\pi=((t_j)_j,p,z)$.
\item $\Read(\vk,\pi)$: apply the exterior convention, decode $l_j=\Dec(k_j,t_j)$ for each $j$, and for each $P=\zeta X^{s_X}Z^{s_Z}$ in $C$ with label $s$ return
\begin{equation}\label{eq:sign}
u=\Net s,\qquad v_P=b\odot u,\qquad R(P)=\zeta\, i^{\abs{v_P}}(-1)^{s\cdot p+v_P\cdot z+u\cdot l}.
\end{equation}
The same formula defines $R(P)$ for every Hermitian Pauli whose label lies in $L$.
\end{enumerate}
Row $j$ is \emph{active} for $s$ if $u_j=a_j\cdot s=1$; only the decoded bits of active rows enter $R(P)$. The decoders are total, so every reply is decoded; the reader performs no global validity test of inactive replies.
\end{construction}

Here the \emph{exterior convention} of \cite[Definition~\companion{def:spcpm}]{DSS26} replaces a malformed exterior encoding of $\pi$ by the all-zero record of the prescribed length; an application may instead reject it, as \cref{con:apcpm} does.

\begin{lemma}[Three properties of the mask {\cite[Lemma~\companion{lem:mask}]{DSS26}}]\label[lemma]{lem:mask}
Let $b=\Mask(\Tsym,\gamma)$ for a commuting list with label span $L$.
\begin{enumerate}
\item (Consistency) On every record, \eqref{eq:sign} is a multiplicative sign assignment on the group generated by the list and $-I$, with $R(\pm I)=\pm1$, and $\Pi_{C,R(C)}\ne0$.
\item (Born law) If every helper qubit is in the eigenstate of $O_{b_j}$ with eigenvalue $(-1)^{l_j}$, the signs returned for the list have exactly the joint law $(\Tr(\rho\Pi_{C,v}))_v$.
\item (Locality) For every fixed $s\in L$, the active coordinates of $b$ are uniform among the solutions of $\sum_{j:a_j\cdot s=1}b_ja_j=Js$. In particular this marginal depends only on $s$, not on the rest of the list or on the extension.
\end{enumerate}
\end{lemma}

\Cref{con:spcpm} realises the static PCPM of \cite[Theorem~\companion{thm:spcpm}]{DSS26}. The following lemma is stated abstractly in \cite{DSS26}, where it is applied to the static scheme and to a QMA verifier; we apply it to the adaptive scheme of \cref{sec:adaptive}.

\begin{definition}[Comparison family {\cite[Definition~\companion{def:comparison-family}]{DSS26}}]\label[definition]{def:comparison-family}
A \emph{comparison family} consists of an experiment $\mathsf{Exp}(b)$ for every mode vector $b\in\F_2^N$ and an event $\mathsf B$. Each experiment runs a fixed prover and produces a record that contains control bits $p\in\F_2^{2m}$, target bits $z\in\F_2^N$ and, for every row $j$, a decoded bit $l_j$; the event $\mathsf B$ and the bits $p,z$ are functions of the public part of the record (no secret validity checks). For a Pauli $P$, $R(P)$ is computed from $(b,p,z,l)$ by \eqref{eq:sign}. The family satisfies the \emph{comparison hypothesis with gap $\xi$} if for every $j$, all $b,b'$ that differ only in coordinate $j$, and every test of the polynomial size used below that reads the public part of the record and the bits $(l_{j'})_{j'\ne j}$ and may have $b,b'$ hardwired, the acceptance probabilities in $\mathsf{Exp}(b)$ and $\mathsf{Exp}(b')$ differ by at most $\xi$.
\end{definition}

For a commuting list $C$ let $\mathsf{Exp}_C$ denote $\mathsf{Exp}(\Mask(\Tsym,\gamma))$ for a uniform $\gamma$ sampled after an arbitrary symmetric extension $\Tsym$ of $C$ has been fixed (the extension may vary between questions); probabilities in $\mathsf{Exp}_C$ include $\gamma$.

\begin{lemma}[Weighted static comparison {\cite[Lemma~\companion{lem:static-comparison}]{DSS26}}]\label[lemma]{lem:static-comparison}
Let $(\mathsf{Exp}(b))_b$ and $\mathsf B$ form a comparison family with gap $\xi$, put $\tau=2N\xi$ and $p_{\mathsf B}=\Pr_{\mathsf{Exp}(0)}[\mathsf B]$. There is a single $W\in\Lam_m^+$ with $\Tr W=p_{\mathsf B}+2^m\tau$ such that for every commuting list $C$ and every $v$,
\[
0\le\Tr(W\Pi_{C,v})-\Pr_{\mathsf{Exp}_C}\bigl[\mathsf B,\ R(C)=v\bigr]\le(1+\rank\Pi_{C,v})\tau ,
\]
and both sides vanish when $\Pi_{C,v}=0$. The operator $W$ is defined from the singleton experiments $\mathsf{Exp}_{(P)}$ and $\mathsf{Exp}(0)$ alone.
\end{lemma}

\subsubsection{A three-qubit test and a Clifford average}\label{sec:triple}

The sampling verifier asks for the $\CCZ$ magic state; one triple out of a group of four implements a gate. We use the following identities from \cite[Section~\companion{sec:triple}]{DSS26}, which are versions of magic-state injection by gate teleportation \cite{GC99,BK05} and of the twirl of \cite{BK05}, written so that they remain valid on stabilizer-positive functionals.

Write $p(z)=z_1z_2z_3$ over $\F_2$, let $U=\CCZ$ act by the phase $(-1)^{p(z)}$, and put
\[
\ket{\cczk}=U\ket{+++},\qquad\ket{\cczk_e}=Z^e\ket{\cczk},\qquad\Mg_e=\proj{\cczk_e},\qquad\Mg=\Mg_0 ,
\]
for $e\in\F_2^3$, where a bit vector exponent selects the sites of a tensor Pauli. For $u\in\F_2^3$ let $K_u=UX^uU$.

\paragraph{The triple test.} Choose a direction $u\in\F_2^3$ uniformly. If $u=0$, measure all three wires in $Z$ and pass. If $u\ne0$, measure the commuting Paulis $X^u,Z^{r_1},Z^{r_2}$ for a fixed basis $r_1,r_2$ of $u^\perp$. The two $Z$ signs determine the pair $\{z,z+u\}$; multiply the $X^u$ sign by $(-1)^{p(z)+p(z+u)}$, which is constant on the pair, and pass exactly when the result is positive. On the pair, $K_u\ket z=(-1)^{p(z)+p(z+u)}\ket{z+u}$, so the reported result is a measurement of $K_u$. A Clifford implementation maps $\ket z\mapsto\ket{w\cdot z,r_1\cdot z,r_2\cdot z}$ for a fixed $w$ with $w\cdot u=1$, applies $\Had$ to the first wire and reads all wires in $Z$; the change of coordinates is invertible and maps $X^u$ to $X$ on the first wire. Every direction accepts $\ket{\cczk}$ with certainty, since $K_u\ket{\cczk}=UX^u\ket{+++}=\ket{\cczk}$. Since $\sum_uX^u=8\proj{+++}$, the average pass and fail effects are
\begin{equation}\label{eq:EF}
E=\tfrac18\sum_u\tfrac{I+K_u}2=\tfrac12(I+\Mg),\qquad F=\tfrac12(I-\Mg).
\end{equation}

\begin{lemma}[Clifford average on a triple {\cite[Lemma~\companion{lem:twirl}]{DSS26}}]\label[lemma]{lem:twirl}
Let $L_G\ket z=\ket{Gz}$. The channel $\mathcal T$ that conjugates first by $K_u$ and then by $UL_GU$, for independent uniform $u\in\F_2^3$ and $G\in\GL(3,2)$, is a mixture of Clifford conjugations. The operators $\sigma_-=(I-\Mg)/7$ and $\sigma_+=\mathcal T(\proj{0{+}{+}})$ are mixtures of stabilizer states, $\sigma_+=(\Mg+\sigma_-)/2$, and for every operator $B$ on a triple
\begin{align}
\mathcal T(B)&=\Mg\Tr(\Mg B)+\sigma_-\Tr((I-\Mg)B)=\Mg\Tr(EB)+(2\sigma_--\Mg)\Tr(FB),\label{eq:twirl}\\
\Mg\Tr(EB)&=\mathcal T(B)+(2\sigma_+-3\sigma_-)\Tr(FB).\label{eq:inverse-twirl}
\end{align}
All three identities hold with the identity channel on an arbitrary reference adjoined.
\end{lemma}

\begin{lemma}[Injection {\cite[Lemma~\companion{lem:injection}]{DSS26}}]\label[lemma]{lem:injection}
Apply three CNOTs from three data wires to the corresponding wires of a triple in state $\ket{\cczk_e}$, measure the triple in $Z$ with result $y$, and apply the Clifford phase $(-1)^{p(y+z)+p(z)}$ to every data basis vector $\ket z$. The branch operator on the data is $2^{-3/2}(-1)^{e\cdot y}Z^eU$. In particular, for $e=0$ the eight corrected branches implement $\CCZ$ exactly, and conjugating the target by Hadamards implements a Toffoli gate.
\end{lemma}

\subsubsection{Phase sectors}\label{sec:sectors}

A $T$ gate is replaced by a signed cycle on an auxiliary pair whose eigenspaces implement the powers $T^r$. Call a gate a \emph{mixed-basis sign gate} if it is a Hermitian involution on at most three wires that is diagonal, with eigenvalues $\pm1$, in a tensor product of $X$ and $Z$ bases.

\begin{lemma}[Phase sectors {\cite[Lemma~\companion{lem:sectors}]{DSS26}}]\label[lemma]{lem:sectors}
On two auxiliary wires let $S\ket j=\ket{j+1}$ for $0\le j<3$ and $S\ket3=-\ket0$, and put $\zeta=e^{i\pi/4}$. The vectors $\ket{\psi_r}=\frac12\sum_{j=0}^3\zeta^{-rj}\ket j$ for $r\in\{1,3,5,7\}$ form an orthonormal eigenbasis of $S$ with eigenvalues $\zeta^r$. Replacing every $T$ gate by $S$ controlled on the original wire implements $T^r$ in sector $r$. A Hadamard test of $S$ (a fresh control in $\ket0$, $\Had$, controlled $S$, $\Had$) returns zero with probability $(1+\cos(r\pi/4))/2$, and a strict majority of $b$ such tests distinguishes the sectors $\{1,7\}$ from $\{3,5\}$ with error at most $e^{-b/4}$ in each sector. Controlled $S$ is the product of a $\CCZ$ on the control and the pair, a Toffoli flipping the high bit controlled by the control and the low bit, and a $\CNOT$ flipping the low bit controlled by the control; all three are mixed-basis sign gates.
\end{lemma}

\section{Private Non-Interactive Verification of Sampling}\label{sec:model}

The classical verifier generates its own keys once, before seeing any statements. As in the companion paper~\cite{DSS26}, the prover sends one classical message. Here the verifier can also release a sample. We work in the standard model and impose no zero-knowledge or blindness requirement.

\begin{definition}[Syntax]\label[definition]{def:syntax}
Fix a public header $\mathbf B$. A private non-interactive verification scheme for sampling consists of three algorithms
\[
(\pk,\vk)\leftarrow\KeyGen(1^\lambda,\mathbf B),\qquad \pi\leftarrow\Prove(\pk,x),\qquad a=\Read(\vk,x,\pi).
\]
The verifier runs the classical PPT algorithm $\KeyGen$ independently of the statement. It publishes the public key $\pk$, which includes the header, and keeps the secret verification key $\vk$, which may include a copy of $\pk$. The QPT prover uses fresh workspace and no oracle, and receives no witness. The only message is the classical proof $\pi$. $\Read$ is deterministic classical polynomial time and has neither mutable state nor online coins. It returns $a=(\dec,Y)$ with $Y\in\{0,1\}^o\cup\{\bot\}$ and $\dec=\ind_{Y\ne\bot}$. All lengths and honest costs are polynomial in $\lambda$ and the public bounds. A scheme also specifies a deterministic \emph{label map} $\lab(x,\pi)$ that determines the statement $x$ and such that on accepted inputs the output $Y$ depends only on the label; by default $\lab(x,\pi)=(x,\pi)$. Since the label determines $x$, it also determines the target law $D_x$ used for that label in \cref{def:multi-release}. Adversarial submissions may be computed jointly with a retained quantum register, to which the verifier has no access.
\end{definition}

\subsection{Distributional soundness with abort}\label{sec:distributional}

Let $D_x$ be the output law of \cref{sec:sampbqp}, with a fixed dummy law on invalid inputs. For a subdistribution $P$ on $\{0,1\}^o$ and a distribution $D$ put
\[
f_D(P)=\tfrac12\bigl\|P-\norm{P}_1D\bigr\|_1 .
\]
A \emph{decision query} releases only $\dec$. All sampling queries are classical: the submitted registers are measured, and the residual memory is retained subject to that measurement. A \emph{release} returns $(\dec,Y)$.

Our treatment of aborts follows \cite[Definition~3.3]{CLLW22} and \cite[Definition~25]{KKR26}. The ideal experiment preserves the verifier's decision and replaces an accepted output by an independent sample from the target distribution. We additionally consider adaptive access to the verifier and the quantum state retained by the prover.

\begin{definition}[One designated release]\label[definition]{def:one-release}
For $Z_x\sim D_x$, the \emph{honest error} is $\TV\bigl((\dec,Y),(1,Z_x)\bigr)$, averaged over key generation and the honest execution unless stated per key. If $x$ is selected using $\pk$ before fresh proving, compare the joint laws with that selected input, using its own $D_x$.

An efficient adversary receives $\pk$, makes adaptive decision queries, and designates a pair $(X,\Pi)$ for release while keeping a register $\mathsf R$. It may decline, which sets $\dec=0$, $Y=\bot$ and $X,\Pi$ to the all-zero strings of their prescribed lengths. Parse a serial $S$ from $\Pi$, or use a constant for an untagged scheme. The \emph{ideal release} preserves the key pair, the decision and the residual register, and replaces $Y$ by $Y'=\bot$ if $\dec=0$ and by a fresh independent $Y'\sim D_X$ if $\dec=1$. We distinguish two guarantees.
\begin{enumerate}
\item The \emph{statistical error} of an efficient sender is
\[
\TV\bigl((S,X,\dec,Y),(S,X,\dec,Y')\bigr)=\sum_{s,x}f_{D_x}(P_{s,x}),
\]
where $P_{s,x}(y)=\Pr[S=s,X=x,\dec=1,Y=y]$. The equality holds because the two laws coincide on rejection. This test sees only this marginal, averaged over keys.
\item The \emph{computational error} is the maximum gap of a final quantum test given $(\pk,X,\Pi,\mathsf R,\dec,Y)$ versus $(\pk,X,\Pi,\mathsf R,\dec,Y')$. The test may continue to make decision queries, including on the same proof. The total budgets of sender and test are $T,Q$, excluding the designation. A \emph{one-use} scheme has $Q=0$.
\end{enumerate}
\end{definition}

Both bounds weight a distortion by the accepted mass. For example, a sender who runs a fair coin honestly but submits only when the outcome is heads produces accepted mass $1/2$ on heads, whereas an ideal release with the same acceptance probability has mass $1/4$ on each outcome, so $f_D(P)=1/4$. Conditioning on an event of acceptance probability $a>0$ would cost a factor $1/a$. The computational bound includes the public transcript and the quantum side information; we make no statistical assertion conditional on that full view.

\begin{definition}[Multiple releases]\label[definition]{def:multi-release}
The adversary receives $\pk$ and makes at most $q_c$ adaptive decision or release calls on arbitrary inputs and proofs, followed by a final quantum test, all within size $T$. All decisions are computed exactly in both experiments. In the ideal experiment, on the first accepted release of a label $\lab(x,\pi)$, a fresh sample of $D_x$ is drawn and saved for that label; later accepted releases of the same label return the saved sample. Rejections return $\bot$, and decision queries never cause a release. The error is the maximum distinguishing gap of the final test. A single designation with $Q$ decision queries corresponds to $q_c=Q+1$.
\end{definition}

Only the ideal experiment keeps a table. A real stateless reader repeats its output on an identical proof, while two independent ideal replies to the same proof of a fair coin would differ half the time. The experiment compares the interactive views before any terminal selection by the test; it does not prevent a recipient who sees many samples from choosing a favourite.

\begin{definition}[Security]\label[definition]{def:security}
A sampling scheme requires the honest bound and the statistical and computational bounds of \cref{def:one-release} for all allowed senders and tests; a reusable sampling scheme additionally requires \cref{def:multi-release}. In all games the probabilities include fresh key generation and all honest and adversarial randomness unless conditioned on a supported key. A per-key statement ranges over the support of $\KeyGen$ for every legal header. No honest probability is conditioned on a favourable decision.
\end{definition}

\begin{lemma}[Elementary comparisons]\label[lemma]{lem:elementary}
For subdistributions $P,Q$ and distributions $D,D'$ on $\{0,1\}^o$:
\begin{enumerate}
\item $f_D$ is positively homogeneous and $\abs{f_D(P)-f_D(Q)}\le\norm{P-Q}_1$;
\item $\abs{f_D(P)-f_{D'}(P)}\le\norm{P}_1\TV(D,D')$;
\item if $\norm{P}_1=\norm{Q}_1$, then $\abs{P(y)-Q(y)}\le\frac12\norm{P-Q}_1$ for every $y$; in particular $\abs{P(y)-\norm{P}_1D(y)}\le f_D(P)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Homogeneity is clear. By the triangle inequality, $f_D(P)-f_D(Q)\le\frac12\norm{(P-Q)-(\norm{P}_1-\norm{Q}_1)D}_1\le\frac12(\norm{P-Q}_1+\abs{\norm P_1-\norm Q_1})\le\norm{P-Q}_1$, and symmetrically. (2) $f_D(P)-f_{D'}(P)\le\frac12\norm{P}_1\norm{D-D'}_1$, and symmetrically. (3) The positive and negative parts of $P-Q$ have equal weight $\frac12\norm{P-Q}_1$, and $P(y)-Q(y)$ is bounded in absolute value by either.
\end{proof}

\section{Adaptive Private Commuting Pauli Measurements}\label{sec:adaptive}

In the sampling application the next measured list depends on earlier hidden signs. The prover can still send a single record: it addresses each helper with the physical measurement history so far, and the helper's hidden program recovers the logical signs from that history. We keep all $N$ rows of the global mask, including rows that meet different blocks; they allow the proof to compare the adaptive experiment with hypothetical entangling lists and to obtain positivity on the whole space.

\subsection{The adaptive interface}

\begin{definition}[Adaptive PCPM on disjoint blocks]\label[definition]{def:apcpm}
A public layout fixes $n$, $m$, the security parameters, the tape and message lengths and a polynomial-time classical \emph{controller}, and partitions the $m$ qubits into ordered disjoint blocks of widths $m_1,\dots,m_B$. Given $x\in\{0,1\}^n$, a private tape $\omega$ and the earlier sign blocks $v_{<i}$, the controller specifies a Clifford $U_i$ on block $i$ followed by a $Z$ measurement of every wire of that block; equivalently, its list $C_i$ consists of the conjugates $U_i^\dagger Z_jU_i$. The schedule is padded so that it continues on every path, even after a check has failed. For $v=(v_1,\dots,v_B)$ with $v_i\in\{\pm1\}^{m_i}$ put
\[
C(x,\omega,v)=\bigl(C_i(x,\omega,v_{<i})\bigr)_{i},\qquad\Pi_{x,\omega,v}=\Pi_{C(x,\omega,v),v},
\]
where lists are concatenated and operators are extended by the identity on other blocks. Since the blocks are disjoint, $\Tr(\rho\Pi_{x,\omega,v})$ is the ideal sequential probability of the path $v$. A deterministic rule $g(x,\omega,v)$ returns an output or rejects. Invalid $n$-bit inputs are handled by a fixed dummy list of $Z$ measurements in each block and final rejection.

The polynomial-time algorithms are $(\pk,\vk)\leftarrow\Gen(\Lay,\omega)$ (classical, without a statement), $\pi\leftarrow\Prove(\pk,x,\rho)$ (one prescribed $m$-qubit input, classical record) and $V=\Read(\vk,x,\pi)$ (deterministic, returns the path; externally malformed submissions are rejected without a path). At size $T$, without private queries, we require:
\begin{enumerate}
\item \emph{Hiding.} For any two tapes $\omega_0,\omega_1$ and every size-$T$ test, the laws of $\pk$ are $\epshide$-indistinguishable.
\item \emph{Completeness.} For each tape, supported key pair, $x$ and $\rho$ independent of the fresh honest execution,
\[
\TV\bigl(\mathrm{Law}(\Read(\vk,x,\Prove(\pk,x,\rho))),(\Tr(\rho\Pi_{x,\omega,v}))_v\bigr)\le\epsilon_c .
\]
\item \emph{Path comparison.} For every size-$T$ prover $\mathcal A$ that receives $\pk$ and returns a classical pair $(X,\pi)$ or declines, there is a family $(W_x)_x$ in $\Lam_m^+$ such that simultaneously for all $x,\omega,v$,
\[
\sum_{x'}\Tr W_{x'}\le1+\epsilon_{\mathrm{mass}},\qquad\Bigl|\Pr[\mathsf B_x,\ V=v\mid\omega]-\Tr(W_x\Pi_{x,\omega,v})\Bigr|\le\epsilon_{\mathrm{path}},
\]
where $\mathsf B_x$ is the event that $X=x$ with correct exterior syntax, and on $\mathsf B_x$, $V=\Read(\vk,x,\pi)$. The tape is fixed before the keys are generated and the probability is over all remaining coins and measurements. The matrices may depend on the prover and the layout but not on tapes or paths. Declining contributes zero.
\end{enumerate}
\end{definition}

\subsection{Scheduling the mask}\label{sec:schedule}

Place each data coordinate and its additional partner in the same block of controls; thus the labels of Paulis on block $i$ are supported on the controls of block $i$, and $J$ preserves this support. On a fixed path take the symmetric extension $\Tsym=\bigoplus_i\Tsym_i$, where $\Tsym_i$ is given by the fixed extension rule for the list $C_i$; it satisfies $\Tsym s=Js$ on the whole label span. The triangular solution of \eqref{eq:mask} allows the following order.
\begin{enumerate}
\item At stage zero sample the string $\gamma$ of all $\binom{2m}3$ weight-three coordinates and solve the weight-two coordinates of rows that meet two different blocks, using the zero off-block entries of $\Tsym$. All these rows use constant helpers; the prover applies their CNOTs and reads their targets in $Z$ immediately.
\item At stage $i\ge1$ the private computation uses the earlier decoded signs to compute $C_i$ and $\Tsym_i$ and then the coordinates of the weight-two rows inside block $i$ and of the weight-one rows of block $i$. The prover obtains these helpers at an address formed from the public prefix, applies their CNOTs, reads their targets in $Z$ and then reads the controls of block $i$ in $X$; it keeps the later controls.
\end{enumerate}
No later row touches an earlier control. A label supported on block $i$ has active rows only at stage zero and at stage $i$, so \eqref{eq:sign} determines all of $v_i$ at stage $i$. Since all CNOTs of the network commute, the order of application does not affect the joint statistics.

\subsection{Addresses, private programs and algorithms}\label{sec:addresses}

Let $I_0$ consist of the rows of weight three and the rows of weight two that meet two different blocks, and for $i\ge1$ let $I_i$ consist of the rows of weight one or two whose support lies in block $i$ (\cref{sec:schedule}); every row lies in exactly one $I_i$. Let $r_i$ be the raw record of stage $i$ (helper replies, target readouts and control readouts; there are no control bits at stage zero). The canonical address $a^{\addr}_i$ and the public caches $h_i$ are defined by the recurrence
\begin{equation}\label{eq:recurrence}
a^{\addr}_i=(x,r_0,\dots,r_{i-1},h_0,\dots,h_{i-1}),\qquad h_i=\bigl(\Cache(\pk_j,a^{\addr}_i)\bigr)_{j\in I_i},
\end{equation}
so $a^{\addr}_0=x$. The caches are those of the compact local decoding of \cref{def:posp} (\cref{lem:compact}); prover and verifier both recompute them, and the recurrence is public and deterministic even on arbitrary internal records.

For a row $j\in I_i$ put $I_{<i}=\bigcup_{b<i}I_b$. Its layout $\Lay_j$ (\cref{def:posp}) reads a private description $z=(\sigma,c,\omega,\gamma,(\kappa_{j'})_{j'\in I_{<i}})$, consisting of a selector bit $\sigma$, a constant field $c\in\{0,1\}$, a controller tape $\omega$, a free string $\gamma\in\{0,1\}^{\binom{2m}3}$ and strings $\kappa_{j'}$ of the length of the local keys of \cref{lem:compact}, together with an address $a$. It returns $c$ if $\sigma=1$ (\emph{constant mode}), and, if $\sigma=0$ and $i\ge1$ (\emph{ordinary mode}), the hidden function below for row $j$ at stage $i$. Descriptions are padded with zeros to a common length and the circuits to a common size. All unused private fields are zero; in particular a description in constant mode is $(1,c,0,\dots,0)$. Stage-zero rows always use constant mode. Within a stage rows are ordered by their index in $\Net$.

\paragraph{The hidden function at stage $i\ge1$.} The input is an address of the form $a=(x,r_0,\dots,r_{i-1},h_0,\dots,h_{i-1})$ as in \eqref{eq:recurrence}. Reconstruct the stage-zero modes from $\gamma$ and decode the stage-zero replies with these modes, the supplied cache columns and the corresponding compact secrets. Then for $b=1,\dots,i$:
\begin{enumerate}
\item compute the list of block $b$ from $x$, $\omega$ and the recovered signs, form $\Tsym_b$ by the fixed extension rule, and solve for the weight-two and weight-one coordinates inside block $b$;
\item if $b=i$, return the coordinate of the requested row; otherwise decode the supplied replies of block $b$ with the computed modes and the supplied caches, evaluate \eqref{eq:sign} for this list (including the stage-zero rows) and store the signs.
\end{enumerate}
On arbitrary cache fields the circuit runs the total local decoder $\alg{LocDec}$ of \cref{def:posp} literally, and on an invalid input it uses the dummy controller. All steps form a single Boolean circuit that shares earlier results; no encrypted evaluation is inserted recursively into another hidden program. A separate public forward pass computes the canonical caches, and only this pass evaluates the earlier encrypted programs. All fields fixed during key generation of a later program, including earlier public fields embedded in its compact data, are encrypted description bits; the constant-output option is included in the same padded layout, with every unused description field set to zero in the constant case. The public evaluations are defined even at fabricated addresses, while verification and the comparison of \cref{thm:apcpm} use the canonical recurrence, whose caches can also be computed on intermediate keys by literal evaluation. All secret dependencies run from earlier to later stages, so there is no circular security assumption.

\begin{construction}[Adaptive PCPM from compact programmable OSP]\label[construction]{con:apcpm}
Use the rows $I_0,\dots,I_B$ of \cref{sec:schedule} and the total local decoding convention of \cref{con:spcpm}.
\begin{enumerate}
\item $\Gen(\Lay,\omega)$: sample $\gamma$ and compute all stage-zero modes. In increasing order of stages, for every $j\in I_i$ generate an independent programmable helper $(\pk_j,k_j)$ (\cref{def:posp}) for its description: the constant mode at stage zero, and for $i\ge1$ the ordinary function with private fields $\omega$, $\gamma$ and $(\LocalKey(k_{j'}))_{j'\in I_b,\,b<i}$. Publish $\pk=(\Lay,(\pk_j)_j)$ and keep $\vk=(\pk,\omega,\gamma,(\LocalKey(k_j))_j)$; full secret keys are not needed after the descriptions have been generated.
\item $\Prove(\pk,x,\rho)$: append $m$ qubits in $\ket+$. For $i=0,\dots,B$ compute the current address and caches by \eqref{eq:recurrence}, invoke each helper in $I_i$ once at this address with fresh workspace, apply its row's CNOTs and read its target in $Z$; for $i\ge1$ read the $2m_i$ controls of block $i$ in $X$. Send $\pi=(r_0,\dots,r_B)$.
\item $\Read(\vk,x,\pi)$: reject incorrect exterior syntax. Recompute all addresses and caches by \eqref{eq:recurrence}. Decode the stage-zero replies with their known modes. For $i=1,\dots,B$ compute $C_i$ and $\Tsym_i$ from the prefix of signs, solve the internal modes, decode the current replies locally with these modes and the canonical caches, and evaluate \eqref{eq:sign} for the elements of $C_i$, including all active stage-zero rows. Return the concatenation $V$ of the sign blocks.
\end{enumerate}
\end{construction}

On canonical addresses the hidden program of a row at stage $i$ computes exactly the mode used by the reader. For stage zero this holds by generation; inductively, all earlier caches are canonical, and the local and full decoders agree on every reply for the correct mode, so the two computations recover the same signs, the same next list and the same internal modes, even on fabricated replies. The output rule receives only $(x,\omega,V)$; it has no access to $\gamma$, helper coins or physical records. The same recurrence \eqref{eq:recurrence} defines the schedule in the hypothetical static experiments used below, in which every mode is constant and the full list's signs are computed after all records have been received.

\subsection{One comparison for all controller tapes}

\begin{theorem}[Adaptive measurement from compact programmable OSP]\label[theorem]{thm:apcpm}
Assume \cref{def:posp} with compact local decoding, per-key and per-address prediction error $\eta$ and gap $\xi$ for the circuits used below. Assume also that the reply length is bounded by a fixed polynomial in the local security and repetition parameters, independently of the program and address lengths, as in \cref{lem:compact}. Put $\tau=2N\xi$. Then \cref{con:apcpm} satisfies \cref{def:apcpm} with
\[
\epshide\le2N\xi,\qquad\epsilon_c\le N\sqrt\eta,\qquad\epsilon_{\mathrm{path}}\le N\xi+2\tau=5N\xi,\qquad\epsilon_{\mathrm{mass}}\le2^{n+m}\tau .
\]
The honest estimate uses ideal gates. For each prover, the matrices may be taken to be those of \cref{lem:static-comparison} for the constant-program experiments with the public schedule \eqref{eq:recurrence}.
\end{theorem}

\begin{proof}
\emph{Public hiding.} Replace every program by the constant zero in reverse stage order. When the row $j$ at stage $i$ is replaced, all later programs are constant and the programs at stages $\le i$ contain no stage-$i$ secrets, so a reduction can generate all other keys itself; \cref{def:posp} with $S=\emptyset$ bounds each step by $\xi$. Both tapes lead to the same all-zero law, so $\epshide\le2N\xi$.

\emph{Path comparison: the event test.} Fix $\omega,x,v$ and temporarily also $\gamma$, and let $b^v$ be the modes obtained by solving \eqref{eq:mask} along the proposed path $v$ with its prescribed block lists. The \emph{event test} runs the prover on the current public keys, outputs zero if $\mathsf B_x$ fails, and otherwise scans the blocks from the beginning, decoding each helper at its canonical address and computing the block signs with the prescribed lists $C_i(x,\omega,v_{<i})$; it stops at the first mismatch with $v$ and accepts only on a full match. In the real experiment this test computes $\ind[\mathsf B_x,V=v]$: while the prefix matches, the real controller chooses the prescribed next list and the real programs at canonical addresses compute the modes $b^v$, by induction, and at the first mismatch both the test and the event fail.

\emph{Replacing programs.} Order the rows by stage, breaking ties in a fixed way, and replace them in reverse order by constant programs with constant field $b^v_j$; unreplaced programs keep their original descriptions. Stage-zero rows already have these constants. Consider the replacement of a row $j$ at stage $i\ge1$. Let $S$ consist of the addresses with input $x$, canonical caches for the supplied raw prefix, and earlier decoded signs equal to $v_{<i}$ (decoded with the current earlier helpers). Membership is computable from the earlier keys and the fixed data, and on $S$ the original program returns $b^v_j$, because every earlier mode and sign computed inside it is the one on the matching prefix. The other programs at stage $i$ contain no stage-$i$ secrets, and the later programs are already constant, so a reduction can generate every other key without the challenged one; later public addresses may depend on the challenged public key and are recomputed from it by the public recurrence. The prover may run public evaluations on arbitrary addresses, including superpositions of fabricated ones; only the event test needs the challenged decoder, and only when it reaches stage $i$ on a matching prefix, where the address lies in $S$ (later blocks never read row $j$, which is active only for block $i$). Hence \cref{def:posp} bounds the change of the event probability by $\xi$ (fix the earlier keys first, whose coins are independent of the challenged coins, and average). Over all rows the cost is at most $N\xi$.

At the fully replaced endpoint every program is the constant $b^v_j$, and the event test is exactly $\ind[\mathsf B_x,\ R(C(x,\omega,v))=v]$ computed from all records with the mask $b^v$: every prescribed block sign uses only rows that have been reached. Neither endpoint requires a future secret to detect a mismatch.

\emph{A common family of matrices.} Now average over $\gamma$ with $\omega,x,v$ fixed. The map $\gamma\mapsto b^v$ is the uniform solution map of \eqref{eq:mask} for $\Tsym=\bigoplus_i\Tsym_i$. Let $\mathsf{Exp}(b)$ be the experiment in which every row is a constant program with constant field $b_j$, the prover runs, and all rows are decoded at their canonical addresses. Together with $\mathsf B_x$ this is a comparison family with gap $\xi$: a reduction generates all other constant helpers, embeds the challenged public key, recomputes the public addresses and decodes the other rows (\cref{def:posp} with $S=\emptyset$). The constant descriptions contain no tape information, so these experiments, and in particular the singleton experiments that define the operator of \cref{lem:static-comparison}, are the same for every tape and path; call that operator $W_x$. Each block is a complete basis measurement, so $\Pi_{x,\omega,v}$ has rank one, and \cref{lem:static-comparison} together with the replacement bound gives
\begin{equation}\label{eq:path-bound}
\Bigl|\Pr_{\gamma,\text{keys},\mathcal A}[\mathsf B_x,V=v\mid\omega]-\Tr(W_x\Pi_{x,\omega,v})\Bigr|\le N\xi+2\tau .
\end{equation}
The events $\mathsf B_x$ are disjoint in the same all-zero experiment, so $\sum_xp_{\mathsf B_x}\le1$ and $\sum_x\Tr W_x\le1+2^{n+m}\tau$.

\emph{Completeness: replacing fresh qubits.} Fix any supported key pair, including $\omega,\gamma$ and all helper keys. At a reached address let $p_t$ be the reply probabilities and $\rho_t$ the conditional qubit of one fresh helper, and let $\psi_t$ be the projector onto the predicted eigenstate. Per-address prediction gives $\sum_tp_t(1-\Tr(\rho_t\psi_t))\le\eta$, hence by \eqref{eq:pure-td}, concavity and Jensen's inequality
\[
\sum_tp_t\tfrac12\norm{\rho_t-\psi_t}_1\le\sum_tp_t\sqrt{1-\Tr(\rho_t\psi_t)}\le\sqrt\eta .
\]
At the reached address the fresh preparation is independent of the remaining data, so replacing its qubit by $\psi_t$ (keeping the reply law) changes the global state by at most $\sqrt\eta$ in trace distance, averaged over histories, and later operations are contractive. Replacing all helpers in sequence costs at most $N\sqrt\eta$. (This does not condition a correctness estimate on an individual rare reply.)

\emph{Completeness: removing the predicted signs.} In the idealised process the qubit of row $j$ is $Z^{l_j}(\ket0+i^{b_j}\ket1)/\sqrt2$. Moving $Z^{l_j}$ through its CNOTs leaves $Z^{l_j}$ on the target, which does not affect its $Z$ readout, and a $Z^{l_j}$ on every control of the row, which commutes with later CNOTs on those controls and flips their $X$ readouts. For the corrected control record $p'=p+\Net^\top l$, \eqref{eq:sign} becomes $R(P)=\zeta i^{\abs{v_P}}(-1)^{s\cdot p'+v_P\cdot z}$. When the controls of a block are read, their shifts depend only on replies already produced; later addresses still use the physical record.

Fix a path $v$. Let $q_v(p',z)$ be the readout law with all modes fixed to $b^v$, positive helper eigenvalues and no replies; deferring measurements past gates on untouched wires shows that this is the law of the static network. Let $F_v(p',z)$ be the signs of the prescribed list computed by the corrected formula. For a fixed corrected record and replies $t=(t_j)_j$, recover the physical bits in stage order: the address $a_j(p',z,t_{<j})$ of each row is known before its reply is used, and after the replies of a stage its physical controls are recovered by subtracting the known shifts, always computed with the prescribed modes. Let $K_j(t_j\mid a)$ be the reply kernel of helper $j$ at address $a$. If $F_v(p',z)=v$, every tuple of replies of positive probability leads to the prescribed path, by induction on matching prefixes, and every physical history on this path arises in this way exactly once; along it the quantum operations use the prescribed modes. Therefore
\[
\Pr[V=v]=\sum_{p',z:\,F_v(p',z)=v}q_v(p',z)\underbrace{\sum_t\prod_jK_j\bigl(t_j\bigm|a_j(p',z,t_{<j})\bigr)}_{=1},
\]
where the inner sum equals one by summing over replies in reverse order. The remaining sum is the static Born probability of \cref{lem:mask}(2), and since the blocks are disjoint it equals $\Tr(\rho\Pi_{x,\omega,v})$.
\end{proof}

\subsection{Tape-dependent outputs and total error}

For fixed $x,\omega$, distinct paths are orthogonal at their first differing block (the lists coincide there and the signs differ); summing over the last block first and continuing backwards shows that the path projectors sum to $I$, so their weights under $W_x$ are nonnegative and sum to $\Tr W_x$. Let the verifier sample $\omega$ from any fixed distribution, independently of the mask and key coins. For every ordinary output $y$ put
\[
P_x(y)=\Pr[\mathsf B_x,\ g(x,\omega,V)=y],\qquad Q_x(y)=\E_\omega\sum_{v:\,g(x,\omega,v)=y}\Tr(W_x\Pi_{x,\omega,v}).
\]
Since the rule may depend on $\omega$, we take absolute values inside the tape average before summing \eqref{eq:path-bound}:
\begin{equation}\label{eq:crypt}
\begin{aligned}
\sum_x\norm{P_x-Q_x}_1
  &\le\E_\omega\sum_{x,v}\Bigl|\Pr[\mathsf B_x,V=v\mid\omega]-\Tr(W_x\Pi_{x,\omega,v})\Bigr|\\
  &\le\epsilon_{\mathrm{crypt}}:=2^{n+m}(N\xi+2\tau),\\
\sum_x\Tr W_x&\le1+2^{n+m}\tau .
\end{aligned}
\end{equation}
The loss counts statements and paths; it involves no union bound over tapes, replies, addresses or keys. A matrix of trace zero contributes zero on every path and can be omitted when normalising.

\paragraph{Costs and scope.} The construction uses the specific static mask together with compact programmable OSP. The proof has $NR_{\mathrm{row}}+2m+N$ bits with a common padded reply length $R_{\mathrm{row}}$. The public key $\pk$ contains the layouts and at most $NP_{\mathrm{row}}$ helper bits (\cref{sec:osp}). The verifier keeps $\pk$, $\omega$, the $\binom{2m}3$ free bits and $N$ compact secrets; caches occupy no proof bits. There are $N$ key generations and $N$ public preparations, and each party computes all caches in one forward pass with at most $N$ public evaluations; the network adds at most $3N$ CNOTs and $2m+N$ readouts. If $U$ bounds the combined length of a compact secret, a reply and a cache and the cost of local decoding, the address length is at most $n+2m+N(1+U)$. If $B_{\mathrm{ctrl}}$ bounds the controller's path computation, the linear systems and the sign arithmetic, a hidden program uses $O(B_{\mathrm{ctrl}}+NU+n+m)$ elementary operations up to polynomial compilation overhead, and so does the verifier's local computation in addition to the public pass. By \cref{lem:compact}, $U$ is polynomial in the local security and repetition parameters, independently of the sizes of earlier programs. A replacement reduction at size $T$ uses one copy of the prover or public test, hardwired $x,\omega,v,\gamma$, at most $N-1$ other helper generations, one public reconstruction and decoding pass, and at most one classical call to the challenged restricted decoder; thus $\xi$ is required at size $T$ plus a polynomial overhead in the displayed layout and algorithm sizes, with no enumeration of $x,\omega,v$.

\section{Sampling on Pseudo-States}\label{sec:sampling}

A test that keeps half the branches of a fair coin can make the accepted coin constant. The controller therefore checks the resources used for non-Clifford gates \emph{before} sampling. Transport checks continue during sampling, but on every term that yields the ideal output these checks pass with certainty. The key calculation is a signed expansion in which even a correlated pseudo-state has little absolute weight on terms with many faults.

The controller of \cref{sec:adaptive} acts on disjoint blocks: in each block it applies a Clifford chosen from the statement, private coins and earlier signs, and then measures every wire in the computational basis; conjugating the final single-qubit $Z$ observables back through the Clifford gives a commuting list. We describe the computation in this language. Its resource register consists of Bell links and groups of triples; the honest input is their specified tensor product, and the soundness proof allows any single $W\in\Lam_m$ on all $m$ resource qubits that is independent of the private controller tape.

\subsection{Preparing the gate set}\label{sec:gate-set}

Fix an integer $\mu\ge6$ and put $\eps_0=2^{-\mu}$. For each legal $n$-bit input $x$ the header specifies how to obtain a target circuit, possibly by a fixed uniform classical generator, together with bounds on its size, width, generation cost and output length $o$. The circuit starts on a specified computational basis input, may retain workspace and has $o$ designated final readouts with joint law $D_x$. The native case uses the gates of \cref{sec:quantum}; the following conversion also quantifies the change for other fixed gate sets. Reductions that require a fresh exact draw from $D_x$ apply directly to native targets.

\begin{lemma}[Circuit conversion]\label[lemma]{lem:conversion}
For a fixed finite gate set of bounded arity with efficiently computable entries, a polynomial-time classical compiler produces a circuit of real Clifford gates and $\CCZ$ gates whose output law $\tilde D_x$ satisfies
\[
\epsilon_{\mathrm{circ}}=\sup_x\TV(\tilde D_x,D_x)\le\eps_0 .
\]
Its width and number of gates are polynomial in the public circuit bounds and $\mu$.
\end{lemma}

\begin{proof}
Copy each intermediate computational readout into a fresh record by a CNOT and compute subsequent classical controls reversibly; the records are orthogonal and retained, so tracing them out gives the original branch mixture. Compute the control bit of a controlled gate first and then synthesise the whole controlled unitary. If $G$ is the number of bounded-arity gates after this conversion, apply \cref{lem:synthesis} with isometry error $\eps_0/(2(G+1))$ per nonnative gate, retaining the fresh scratch until the end; this costs $O(G(\mu+\log(G+1)))$ extra gates and wires, and by \cref{cor:precision} the variation after readout is at most $\eps_0/2$. Expand $T^{-1}=T^7$.

Replace every $T$ by the signed cycle $S$ of \cref{lem:sectors} on a common auxiliary pair, controlled by the original wire. In sector $j\in\{1,3,5,7\}$ each replacement acts as $T^j$; sectors $1$ and $7$ give identical output laws, since the two circuits are complex conjugates of each other on a real input with real readouts. The eigenvector $\ket{\psi_j}$ has squared overlap $1/4$ with $\ket{00}$. To obtain a good pair from clean wires put $b=16\mu+1$; for each of $b$ independent pairs initialised to $\ket{00}$ perform $b$ coherent Hadamard tests as in \cref{lem:sectors}. A strict majority misclassifies membership in $\{1,7\}$ with probability at most $e^{-b/4}$ in each sector. Reversibly select the first pair with a positive majority (falling back to the first pair), route it to the common slot by controlled swaps, and keep all records and pairs.

Expand $\ket{00}^{\otimes b}$ in the sector eigenbases. For each value of the records the routing permutes the orthogonal sector tuples, and all later controlled uses of $S$ preserve them; distinct initial tuples therefore occupy orthogonal final pair states on each record branch, and distinct records are orthogonal. All cross terms vanish under the partial trace, so the output law equals the one obtained by sampling each initial sector uniformly and independently. A bad output requires either all $b$ pairs in $\{3,5\}$ or a misclassification, which has probability at most $2^{-b}+be^{-b/4}\le\eps_0/2$: each summand is at most $2^{-\mu-2}$ at $\mu=6$ and decreases at least by a factor two per increment of $\mu$. The $b^2$ tests and the selection circuit have polynomial size and use real Cliffords and $\CCZ$, since a Toffoli is $\CCZ$ conjugated by $\Had$ on the target. The two approximations add up to $\eps_0$.
\end{proof}

\subsection{Moving data between blocks}\label{sec:links}

From the public bounds and \cref{lem:conversion}, fix $w\ge1$ and $t\ge1$ bounding the width and the number of $\CCZ$ gates of the converted circuit for every legal $x$, filling unused positions with idle zeros. Collect the Clifford gates between successive $\CCZ$ gates into layers and write the circuit in time order as
\[
C_0,\ U_1,\ C_1,\ \dots,\ U_t,\ C_t,
\]
where the $C_j$ are real Clifford layers and each $U_j$ is either $\CCZ$ on three distinct sampler wires or a dummy identity slot (dummy slots and empty layers are placed at the end).

A \emph{link} for $h$ live wires consists of $H=h+2k$ Bell pairs whose two halves lie in consecutive blocks, where $k$ is the number of checks in each of two bases. For every link the controller makes the following independent choices before any measurement.
\begin{enumerate}
\item Apply the same Pauli $X^{\mathbf x}Z^{\mathbf z}$ at both ends, with $\mathbf x,\mathbf z\in\F_2^H$ independent and uniform. Then apply at both ends $L_A\ket z=\ket{Az}$ for the same uniform $A\in\GL(H,2)$.
\item Measure $k$ designated pairs at both ends in $Z$ and a disjoint set of $k$ pairs at both ends in $X$; any disagreement causes rejection. Coordinates $1,\dots,k$ are used for $Z$, $k+1,\dots,2k$ for $X$, and the last $h$ pairs carry data in wire order.
\item On the initial link the source reads its $h$ data halves in $Z$, and the receiver applies $X$ corrections according to those bits to obtain clean zeros. On every later link, each outgoing data wire is Bell-measured with its sending half; in the next block the bilateral operations are applied to the receiving halves before the teleportation Pauli is undone, using only the designated Bell outcomes.
\end{enumerate}
The controller records failures for the final decision and runs the whole schedule even after a failure; it makes no further use of the randomisation coins. Each bilateral operation acts on fresh wires with a choice independent of the path, so in the analysis it may be moved to the beginning.

These checks are a stabilizer purity test of the shared pairs followed by teleportation through the checked pairs, as in the purity-testing protocol of Barnum, Cr\'epeau, Gottesman, Smith and Tapp \cite[Section~4, Proposition~1 and Protocol~5.1]{BCGST02}. We state the random invertible map, the bound for a nonzero Bell label and the averaging step separately, because the analysis must continue with correlated resources on pseudo-states.

\begin{lemma}[Bell labels and checks]\label[lemma]{lem:bell}
Averaging the bilateral Paulis dephases a link in its Bell basis. A fixed nonzero Bell label passes the link's checks with probability less than $2^{-k}$ over the uniform linear permutation. The zero label passes with certainty and implements the ideal initialisation or transport.
\end{lemma}

\begin{proof}
Write $\ket\Phi=2^{-H/2}\sum_z\ket{z,z}$ and $\ket{\Phi_{a,b}}=(I\otimes X^aZ^b)\ket\Phi$. Using $(M\otimes I)\ket\Phi=(I\otimes M^\top)\ket\Phi$, the bilateral $X^{\mathbf x}Z^{\mathbf z}$ multiplies $\ket{\Phi_{a,b}}$ by $(-1)^{\mathbf x\cdot b+\mathbf z\cdot a}$. Distinct labels give distinct characters, so off-diagonal terms vanish on averaging, also with a reference. The bilateral linear permutation fixes $\ket\Phi$ and maps the label $(a,b)$ to $(Aa,A^{-\top}b)$, since $L_AX^aL_A^{-1}=X^{Aa}$ and $L_AZ^bL_A^{-1}=Z^{A^{-\top}b}$. The $Z$ comparisons test the designated bits of the first component and the $X$ comparisons those of the second. If $a\ne0$, then $Aa$ is uniform among nonzero vectors and its $k$ designated bits vanish with probability $(2^{H-k}-1)/(2^H-1)<2^{-k}$; if $a=0\ne b$, apply the same argument to $A^{-\top}b$. The zero label is preserved, its two computational outcomes are equal, so reading $z$ at the source leaves $\ket z$ at the receiver and $X^z$ prepares $\ket{0^h}$. For the $h$ data pairs of a transport link, with the same notation in dimension $2^h$,
\[
\bigl(\bra{\Phi_{a,b}}_{DS}\otimes I_R\bigr)\bigl(\ket\psi_D\otimes\ket\Phi_{SR}\bigr)=2^{-h}X^aZ^b\ket\psi_R ,
\]
since the bra pairs $z$ on $D$ with $z+a$ on $S$ with sign $(-1)^{b\cdot z}$; the receiver applies $Z^bX^a$. The identity extends by linearity to data entangled with any reference.
\end{proof}

\subsection{A signed expansion for correlated resources}\label{sec:signed-sampling}

We use the triple test and the Clifford average of \cref{sec:triple}, with $E=(I+\Mg)/2$, $F=(I-\Mg)/2$ and $\sigma_-=(I-\Mg)/7$; both $E$ and $F$ are nonnegative combinations of commuting Pauli outcomes. Each physical injection uses a fresh group of four supplied triples, all in the first computation block.

\begin{lemma}[Four triples per injection]\label[lemma]{lem:four}
Reserve one uniformly chosen triple of a group of four, test the other three independently and require three passes, apply the independent Clifford average $\mathcal T$ to the reserve and route it to a fixed injection slot. With $F_iE_{\ne i}$ denoting $F$ in position $i$ and $E$ in the other positions, the map that keeps only the passing branches is
\begin{equation}\label{eq:four}
\mathcal R(B)=\Mg\Tr(E^{\otimes4}B)+\frac{2\sigma_--\Mg}4\sum_{i=1}^4\Tr\bigl((F_iE_{\ne i})B\bigr),
\end{equation}
also with the identity map on a reference adjoined.
\end{lemma}

\begin{proof}
By \eqref{eq:twirl}, the output of the twirl is $\Mg\Tr(EB)+(2\sigma_--\Mg)\Tr(FB)$ on one triple. Tensor this map with the pass functionals of the other three positions and average over the reserve; this is an identity of linear maps, which proves the version with a reference too.
\end{proof}

The reserve is never tested in the protocol; routing to a fixed slot makes the subsequent circuit independent of the reserve index, and only the conjunction of the three test results is used, solely for rejection.

\begin{proposition}[Tail of the signed expansion]\label[proposition]{prop:tail}
For ideal uniform coins and $W\in\Lam_m$ fixed independently of them, the accepted output vector of the controller on $W$ is a signed sum of accepted output vectors of physical experiments. Each term uses Bell states on the links, a perfect $\Mg$ on every unmarked group and some $\Mg_e$ on every marked group. The total absolute coefficient is at most one, the absolute weight of terms with at least $r$ marked groups is at most $(3/4)^r$, and terms with a nonzero link label contribute at most $2^{-k}$ in $\ell_1$ to the accepted vector.
\end{proposition}

\begin{proof}
Let $\beta$ be the tuple of all Bell labels, with product projector $\Phi_\beta$, and for a tuple of failure subsets $S=(S_g)_g$ with $S_g\subseteq\{1,2,3,4\}$ define
\[
p(\beta,S)=\Tr\Bigl[W\Bigl(\Phi_\beta\otimes\bigotimes_g\bigotimes_{i=1}^4H_{g,i}\Bigr)\Bigr],\qquad H_{g,i}=\begin{cases}F&i\in S_g,\\E&i\notin S_g.\end{cases}
\]
A Bell projector is a joint outcome of $XX$ and $ZZ$ across the two halves, so every operator tested against $W$ is a nonnegative combination of stabilizer projectors, even for links that cross blocks; hence every entry is nonnegative. Since $E+F=I$ and the Bell projectors resolve the identity, the entries sum to one.

On accepting branches we may apply the bilateral Pauli averages and the four-triple maps first: they act on untouched registers, and their detailed outcomes and private choices have no later use. This rearrangement holds for ordinary inputs because operations on distinct registers commute, and for arbitrary Hermitian inputs by linearity. The link dephasing gives $\sum_\beta\Phi_\beta\otimes W_\beta$ with $W_\beta=\Tr_{\mathrm{links}}[(\Phi_\beta\otimes I)W]$. Apply \eqref{eq:four} to each $W_\beta$ without normalising it; all registers left in $W_\beta$ are four-triple groups, so the scalar of each pattern is exactly $p(\beta,S)$.

If some $\abs{S_g}\ge2$ the contribution vanishes. An empty set supplies $\Mg$. A singleton marks its group and supplies
\[
\frac{2\sigma_--\Mg}4=-\frac14\Mg+\frac1{14}\sum_{e\ne0}\Mg_e ,
\]
whose absolute coefficients sum to $\frac14+\frac7{14}=\frac34$. A pattern with $j$ marked groups therefore has total absolute coefficient at most $p(\beta,S)(3/4)^j$, and summing the table gives both weight bounds. No independence among the supplied groups is needed. After the expansion every input of the remaining computation is physical, so each accepted vector has mass at most one.

For a fixed nonzero $\beta$, take the first link with a nonzero label. Its linear mixing coins are independent of the table, because the dephasing produces the table before any linear mixing and the test outcomes are used only in the final conjunction. In the term the link is in the pure Bell state $\ket{\Phi_{\beta}}$, so by \cref{lem:bell} its checks pass with probability at most $2^{-k}$, regardless of any later corruption of the data, and the accepted mass of the term is bounded by that probability. Summing with absolute coefficients proves the last claim without a factor for the number of links.
\end{proof}

\begin{remark}[Why the table uses $E$ and $F$]\label[remark]{rem:why-EF}
A direct measurement of $\Mg_e$ on a pseudo-state can have negative weight. Let $P_1=IIX$, $P_2=IXZ$, $P_3=-XZZ$ and $W=(I-P_1-P_2-P_3)/8$. The three operators pairwise anticommute, and a pure stabilizer state has zero expectation on a Pauli unless it belongs to its stabilizer group up to sign, so at most one of the three expectations is nonzero and $W\in\Lam_3$. Averaging $(-1)^{p(z)+p(z+a)+b\cdot z}$ over $z$ evaluates $\bra{\cczk}X^aZ^b\ket{\cczk}$, and with the indicated signs $\Tr(\Mg P_j)=1/2$ for all three. Thus $\Tr(\Mg W)=-1/16$, while $\Tr(EW)=15/32$ and $\Tr(FW)=17/32$. In the expansion $\Mg_e$ enters only after the nonnegative table has been evaluated.
\end{remark}

\subsection{Detecting faults before sampling}\label{sec:code}

\paragraph{Injection across a link.} Apply the three CNOTs from data to a triple in $Z^e\ket{\cczk}$, measure the triple in $Z$ with outcome $y$, and Bell-measure the data to transport them; these final readouts are on disjoint wires. With ideal transport, undo the teleportation Pauli in the next block and then apply the quadratic phase $(-1)^{p(y+z)+p(z)}$ to the data basis vector $\ket z$. By \cref{lem:bell,lem:injection}, after removing the scalar from the Bell outcomes the branch operator is
\begin{equation}\label{eq:link-injection}
2^{-3/2}(-1)^{e\cdot y}Z^eU .
\end{equation}
So the eight injection outcomes are uniform, and the only fault on the data is $Z^e$, independent of $y$ up to a global phase, even with arbitrary entanglement.

\paragraph{A code for phase errors.} We use the punctured Reed--Muller code on $15$ qubits, whose transversality underlies magic-state distillation \cite{BK05,BH12}. Transversal $\CCZ$ on three blocks of a triorthogonal code such as this one acts as logical $\CCZ$, which Paetznick and Reichardt use for fault-tolerant computation \cite[Figure~4]{PR13}; we include the short proof in \cref{lem:rm} because the concatenated detection argument needs its conventions for phase errors. Index $15$ coordinates by $u\in\F_2^4\setminus\{0\}$ and put
\[
\ket{b_L}=\frac14\sum_{a\in\F_2^4}\ket{(b+a\cdot u)_{u\ne0}} .
\]
The five columns for $b,a$ are independent, since a nonzero affine function cannot vanish on all fifteen points. Extend them to an invertible binary matrix by appending the first independent standard basis vectors in order, and apply its linear permutation to the input, four plus wires and ten zero wires. To decode, invert the permutation and check the four slope wires in $X$ for plus and the ten padding wires in $Z$ for zero. Concatenation encodes each outer coordinate by the same code; decoding proceeds from the inside out, setting aside all syndrome wires for the block's final readout.

\begin{lemma}[Transversality and phase distance]\label[lemma]{lem:rm}
With $s$ levels of concatenation the length is $L=15^s$. Transversal $\CCZ$ across three code blocks acts as logical $\CCZ$. A phase error of weight less than $3^s$ on one block either fails a check with certainty or acts trivially on the decoded logical wire.
\end{lemma}

\begin{proof}
At one level, the transversal phase on three codewords is $(-1)^{\sum_{u\ne0}f(u)}$ for the product $f$ of three affine functions of $u$, a polynomial of degree at most three. Every monomial of degree at most three misses a variable and so sums to zero over $\F_2^4$; hence $\sum_{u\ne0}f(u)=f(0)=b_1b_2b_3$ for every choice of the superposed slopes, which is the logical phase. An error $Z^f$ multiplies the summand $\ket{(b+a\cdot u)_u}$ by $(-1)^{b\abs f+a\cdot\sum_{u:f_u=1}u}$. After decoding, the slope wires are in the state $\Had^{\otimes 4}\ket{\sum_{u:f_u=1}u}$, so the $X$ check fails deterministically unless this vector sum is zero, in which case the logical action is $Z^{\abs f\bmod2}$. A support of size one or two cannot have zero vector sum, so a nontrivial undetected phase needs weight at least three. At the next level, a nontrivial undetected phase needs at least three inner blocks with nontrivial undetected phases, and transversality on inner blocks gives one logical $\CCZ$ per outer coordinate. Induction proves both claims as linear identities on the code space, including inputs entangled across blocks.
\end{proof}

\subsection{The controller and its output law}\label{sec:controller}

Choose $r\ge2$, $s=\lceil\log_3r\rceil$ and $L=15^s$. Index the $tL$ groups of four triples by $(j,i)\in[t]\times[L]$; group $(j,i)$ implements an injection on coordinate $i$ of the three code blocks assigned to slot $j$. All these groups lie in the first computation block, and each link has one half in each of the two adjacent blocks it connects. On every link use \cref{lem:bell} with the following wire order: the sampler wires first, then the remaining triples in slot order, with coordinates in lexicographic order when encoded. Each receiving block applies its bilateral operation and the prescribed corrections to the incoming data before using them.
\begin{enumerate}
\item \emph{Source.} On the initial link the source reads its $w+3tL$ data halves in $Z$; the receiving block prepares clean registers by the $X$ corrections of \cref{lem:bell} and loads the prescribed computational input on the first $w$ wires with $X$ gates.
\item \emph{Physical injections.} Prepare $3t$ encoded plus states, using a Hadamard on each logical wire before encoding. For each group use the independent choices of \cref{lem:four} to reserve and twirl one triple and test the other three, and route the reserve to its slot by swaps. Perform the $tL$ injections in parallel up to and including the $Z$ readouts of the reserves, and Bell-teleport all $w+3tL$ data wires.
\item \emph{Syndromes.} After the incoming teleportation corrections, apply the quadratic correction of \eqref{eq:link-injection} at each coordinate. Decode all $3t$ code blocks and check their slope and padding wires. Teleport the $w$ sampler wires and the $3t$ decoded logical wires.
\item \emph{Sampling.} On arrival apply $C_0$ to the sampler wires. For $j=1,\dots,t$: if $U_j$ is a gate, inject triple $j$ on its three designated wires up to and including the triple's $Z$ readout; if $U_j$ is a dummy slot, read triple $j$ directly in $Z$ and ignore the result. In both cases teleport the $w+3(t-j)$ remaining wires. In the receiving block undo the teleportation Pauli, apply the injection correction for a real slot (the identity for a dummy slot) and run $C_j$. After $C_t$ read the $o$ designated bits, and read spare wires in $Z$ and ignore them.
\end{enumerate}
The controller records the conjunction of all link, triple and syndrome checks and returns the designated bits if it is true and $\bot$ otherwise. No branch stops early; all physical injections and checks are executed even for dummy slots. The only uses of routing flags and of individual test outcomes are those specified above.

To realise one block by a commuting list, implement a Bell readout by a CNOT from data to the sending half and a Hadamard on the data, followed by two $Z$ measurements with outcome bits $b,a$ in the notation of \cref{lem:bell}. A wire marked for measurement is untouched afterwards in its block, so all measurements can be deferred to the end of the block. All classically chosen gates depend only on $x$, the tape and earlier sign blocks. For the resulting Clifford $V_i$ of block $i$ the ordered list is $(V_i^\dagger Z_jV_i)_j$, a negative sign representing bit one, so for a fixed path the Born operator is exactly $\Pi_{x,\omega,v}$ of \cref{def:apcpm}. For $W\in\Lam_m$ define the accepted vector
\[
Q_W(y)=\E_\omega\sum_{v:\,g(x,\omega,v)=y}\Tr(W\Pi_{x,\omega,v}),\qquad y\in\{0,1\}^o,
\]
where the expectation is over the ideal independent choices; \cref{sec:oneuse} also uses the choices induced by a finite tape.

\begin{theorem}[Sampling on a pseudo-state]\label[theorem]{thm:pseudo-sampling}
Fix $x$ and $W\in\Lam_m$ independent of the controller coins, and let $a_W=\sum_yQ_W(y)$. With ideal uniform coins,
\begin{equation}\label{eq:delta-it}
\tfrac12\bigl\|Q_W-a_W\tilde D_x\bigr\|_1\le\delta_{\mathrm{it}}:=2^{-k}+(3/4)^r .
\end{equation}
For the honest resource state and every fixed legal tape the controller accepts with certainty and samples exactly from $\tilde D_x$.
\end{theorem}

\begin{proof}
All actual paths have nonnegative weight by \cref{lem:closure}. Use \cref{prop:tail}. Terms with a nonzero link label or with at least $r$ marked groups contribute at most $\delta_{\mathrm{it}}$ in $\ell_1$. In every other term the transport is ideal and fewer than $r$ physical injections are faulty (a marked group with the coefficient on $\Mg$ is not faulty). By \eqref{eq:link-injection} each faulty injection places at most one phase error on any particular code block, and phase errors commute with the transversal gates, which act on three encoded plus states per slot and produce the logical state $\CCZ\ket{+++}$. Since $r\le3^s$, \cref{lem:rm} gives either deterministic rejection or exactly $t$ perfect logical triples; this holds independently of the random injection and teleportation outcomes, whose corrected branch operators differ only by a scalar. Discarding the logical triple of a dummy slot acts as the identity on the surviving wires. On a surviving term all syndrome checks have passed and the remaining link checks pass with certainty, so the term yields exactly the law $\tilde D_x$ with acceptance probability one.

Consequently $Q_W=c\tilde D_x+R$ for a real scalar $c$ and $\norm R_1\le\delta_{\mathrm{it}}$. Summing coordinates gives $\abs{c-a_W}\le\norm R_1$, and the triangle inequality bounds the left side of \eqref{eq:delta-it} by $(\abs{c-a_W}+\norm R_1)/2\le\delta_{\mathrm{it}}$.

For the honest state, every bilateral operation fixes the ideal links, every triple test passes, and $K_u$ and $UL_GU$ fix $\ket{\cczk}$ since $X^u$ and $L_G$ fix $\ket{+++}$. Every injection and teleportation correction is exact on every branch, so the honest claim holds before averaging over any choices.
\end{proof}

\subsection{Resources and a finite controller tape}\label{sec:resources}

\begin{lemma}[Resource and coin counts]\label[lemma]{lem:resources}
Take $k=2\mu$, $r=6\mu$, $s=\lceil\log_3r\rceil$ and $L=15^s$. Then $\delta_{\mathrm{it}}\le2\eps_0^2$. The $t+4$ disjoint blocks use
\begin{equation}\label{eq:m-sampling}
m=12tL+2\Bigl(2(w+3tL)+\sum_{j=0}^t\bigl(w+3(t-j)\bigr)+2k(t+3)\Bigr)
\end{equation}
resource qubits. Polynomially many fair bits suffice to generate a legal tape whose law of choices is within total variation $\epsilon_{\mathrm{coin}}\le\eps_0$ of the ideal uniform choices. The controller has polynomial cost and fixed public block widths.
\end{lemma}

\begin{proof}
$(3/4)^6<1/4$ gives $(3/4)^{6\mu}<2^{-2\mu}$, and $2^{-k}=2^{-2\mu}$. Also $L\le15r^{\log_315}$. The first two links each carry $w+3tL$ data wires, the link into sampling carries $w+3t$, and after slot $j$ the next link carries $w+3(t-j)$, ending with $w$; thus $t+3$ links join $t+4$ blocks. Let $H_i$ count all pairs of link $i$, including its $2k$ check pairs. The source and final blocks have widths $H_1$ and $H_{t+3}$, and for $1\le i\le t+2$ the block between links $i$ and $i+1$ has width $H_i+H_{i+1}+12tL\,\ind_{i=1}$. This proves \eqref{eq:m-sampling} and accounts for every qubit of $W$; the extra controls and helpers of the private measurement are outside this register.

All coins except the invertible matrices can be sampled exactly with fair bits. There are $J_0=t+3+tL$ invertible matrices, one per link and one per reserve twirl. A uniform $a\times a$ binary matrix is invertible with probability $\prod_{i=1}^a(1-2^{-i})>1/4$, since the first two factors give $3/8$ and the remaining product is at least $1-\sum_{i\ge3}2^{-i}=3/4$. For each draw use the first invertible matrix among $B_{\mathrm{mat}}=8(\mu+\lceil\log(J_0+1)\rceil+1)$ independent trials, and the identity on failure. Conditional on success the draw is uniform, and coupling with unlimited trials gives $\epsilon_{\mathrm{coin}}\le J_0(3/4)^{B_{\mathrm{mat}}}\le\eps_0$, using $(3/4)^8<2^{-3}$. Every fallback is legal. A fixed tape length in fair bits is
\begin{equation}\label{eq:tape-sampling}
b_\omega=\sum_{i=1}^{t+3}\bigl(2H_i+B_{\mathrm{mat}}H_i^2\bigr)+tL\bigl(2+9+3+9B_{\mathrm{mat}}\bigr),
\end{equation}
where the four terms per group specify the reserve, three test directions, the twirl direction and the twirl matrix; the independent measurement masks are counted separately. The controller uses the tape only through the resulting choices; in particular it ignores the index of the first successful trial and all other proposed matrices, so comparing the two laws of choices suffices.

Row additions over $\F_2$ are CNOTs and exchanges are swaps, so reducing a chosen $H_i\times H_i$ matrix to the identity gives a reversed gate list of size $O(H_i^2)$ implementing it. The finite matrix selections cost $O(B_{\mathrm{mat}}(\sum_iH_i^3+tL))$ binary operations by elimination. Each concatenated code block contains $(L-1)/14$ constant-size encoders. The other operations besides the sampler layers have total gate count $O(tL+\sum_iH_i^2)$. For a block with $u_i$ wires and $g_i$ Clifford gates, propagating each final $Z$ backwards through the gates (each fixed-arity gate acts by a constant table on the local Pauli factors and the sign) produces the signed list with $O(u_i^2+u_ig_i)$ operations. Padding makes every width independent of the statement, the checks and the sample.
\end{proof}

\section{A One-Use Classical Argument for Sampling}\label{sec:oneuse}

We first instantiate \cref{def:one-release} with no decision calls and a constant serial. The reuse proof will use the computational bound, which includes the whole public transcript and a retained register; the statistical bound describes the selected statement and the accepted output without that side information. The target is the actual circuit law $D_x$. If its distance from a desired law is at most $\epsilon$ uniformly in $x$, the one-use errors increase by at most $\epsilon$: for the statistical comparison by \cref{lem:elementary} and total accepted mass at most one, and for a test with side information by conditioning on the pre-release data and coupling the two independent ideal draws on accepting branches, which disagree with probability at most $\epsilon$.

\begin{construction}[One-use argument]\label[construction]{con:oneuse}
Use the public input format $\mathbf B$, a parameter $\mu\ge6$, $\eps_0=2^{-\mu}$, and the padded layouts of \cref{lem:conversion,lem:resources}; let $N=\sum_{i=1}^3\binom{2m}i$.
\begin{enumerate}
\item \emph{Key generation.} On $(\mathbf B,\mu,\lceil\log(T_0+2)\rceil)$ compute the public layouts with the size and precision parameters chosen in the proof of \cref{thm:oneuse}. Sample the controller tape $\omega$ of \eqref{eq:tape-sampling} and, independently, the $\binom{2m}3$ free mask coordinates $\gamma$ as the first private coins of \cref{con:apcpm}; generate its $N$ programmable helpers in the prescribed order, with addresses beginning with the eventual statement $x$. The verifier publishes the public key $p_R$ consisting of the format, the padded layouts and the ordered public helper keys. It retains $p_R$, $\omega$, $\gamma$ and the local secret decoders (full master keys can be discarded after all descriptions have been generated). With key generation coins $R\in\{0,1\}^{b_G}$ of fixed length, denote this deterministic map by $(p_R,k_R)=G(R)$. Allocate the tape in the order controller, mask, helper coins in chronological row order. An unsuccessful matrix search uses the identity fallback of \cref{lem:resources}, so every tape defines a supported key pair.
\item \emph{Prove.} On $(p_R,x)$ with legal $x$, prepare the specified tensor product of Bell pairs and triples in state $\ket{\cczk}$ independently of the keys, and run $\Prove$ of \cref{con:apcpm} on these resources at $x$. Send the ordered helper replies and physical readout bits; the proof contains no caches, no output claim and no proposed logical path.
\item \emph{Read.} On $(p_R,k_R,x,\pi)$ return $(0,\bot)$ on invalid external encodings, including an illegal circuit or a wrong proof length; internal fields of arbitrary content are processed by the total algorithms of \cref{con:apcpm}. Run $\Read$ of \cref{con:apcpm}, reconstructing canonical addresses and caches chronologically, apply the output rule of \cref{sec:controller} to $(x,\omega,v)$ only, and return $(0,\bot)$ on failure and $(1,y)$ on success with the $o$ designated sample bits $y$. A decision oracle, where present, returns only the first bit.
\end{enumerate}
\end{construction}

\begin{theorem}[One-use sampling]\label[theorem]{thm:oneuse}
Under \cref{ass:lwe}, for every prescribed size bound $T_0$ the construction has honest cost polynomial in the public bounds, $\mu$ and $\log(T_0+2)$. If the public bounds are at least a threshold that depends only on $\delta$, $d_{\mathrm{LWE}}$ and the fixed polynomials of the construction, the errors of \cref{def:one-release} at $Q=0$ satisfy
\[
\epsilon_{\mathrm{honest}}\le3\eps_0,\qquad\epsilon_{\mathrm{stat}}\le5\eps_0,\qquad\epsview\le5\cdot2^o\eps_0 .
\]
The first bound holds at every supported key pair, including adaptive selection of the honest input. The second and third hold through size $T_0$, including the test for the third. A sender may decline to submit; this branch counts as rejection.
\end{theorem}

\begin{proof}
\emph{Parameters.} Let $\nrep$ be the least odd integer with $\nrep\ge16(\mu+\lceil\log(N+1)\rceil+1)$, so that $N\sqrt\eta=Ne^{-\nrep/16}\le\eps_0$. Let $B_*$ be the sum of the header length, $o$, the width and gate count of the converted circuit of \cref{lem:conversion}, and the size of the padded controller of \cref{sec:controller}; all of these are fixed before any private measurement key is sampled. For a fixed integer $c>1/\delta$ let $d$ be the least power of two with
\[
d\ge\max\Bigl\{d_0,\ \bigl(B_*+n+m+\mu+\lceil\log(T_0+2)\rceil+10\bigr)^c\Bigr\},
\]
and let $\xi$ be the largest row hiding bound of \cref{thm:posp}. We require
\[
\tau=2N\xi,\qquad\epsilon_{\mathrm{crypt}}=2^{n+m}(N\xi+2\tau)\le\eps_0,\qquad\epsilon_{\mathrm{mass}}=2^{n+m}\tau\le\eps_0 ,
\]
which hold above the threshold of the statement, as shown in the next paragraph. For the statistical argument we allow senders of the auxiliary size $\tilde T_0=T_0+c_1(1+n+o+P_G+L_G)$, where $P_G,L_G$ are the public helper and proof lengths given below and the constant $c_1$ suffices in the fixed gate model to copy the classical submission and public data, hardwire an output label, and choose between submission and abstention. This allowance is used only when a final test is converted into a sender; the advertised combined size of sender and test remains $T_0$.

\emph{Size of the reductions.} Each reduction of \cref{thm:apcpm} simulates one sender (or a sender together with its test) with its advice once, hardwires one statement, path, tape and mask as needed, generates the other keys, recomputes the canonical public data and performs the prefix or Pauli comparison. The compact earlier decoders have size polynomial in $(d,\nrep)$, independently of the sizes of the encrypted programs. Hence all row lengths, layouts, tape lengths, the overhead $\tilde T_0-T_0$ and all hiding prefactors are bounded by fixed polynomials in $B_*,n,m,\mu,d,\nrep$, and the final circuits have size at most $(T_0+1)\poly(B_*,n,m,\mu,d,\nrep)$. With the stated $d$, $d^\delta$ dominates $n+m+\mu+\log(T_0+2)$ and the logarithms of these polynomials, so the reductions fit $2^{d^\delta}$ and \cref{thm:posp} absorbs the displayed factors. The layout lengths are fixed before $\tilde T_0$ and do not depend on it, and no test enumerates statements, paths or labels.

\emph{Honest error.} Fix all key generation coins $R$ and a legal $x$. Let $G_{\mathrm{prep}}$ bound the number of bounded-arity gate locations on any branch of the honest measurement prover before synthesis, and allocate isometry error $\eps_0/(1+G_{\mathrm{prep}})$ to each nonnative rotation with fresh zero wires; by \cref{lem:synthesis,cor:precision} the implementation error is at most $\eps_0$, with $O(G_{\mathrm{prep}}(\mu+\log(G_{\mathrm{prep}}+1)))$ extra gates and wires. The resource state is independent of all fresh helper operations, so \cref{thm:apcpm} gives path error $N\sqrt\eta$ for ideal rotations, which bounds the error after the deterministic output rule. By \cref{thm:pseudo-sampling} the ideal controller accepts and samples $\tilde D_x$ even on a tape with identity fallbacks. Hence for every supported $(p_R,k_R)$,
\[
\TV\bigl((\dec,Y),(1,Z_x)\bigr)\le\eps_0+N\sqrt\eta+\epsilon_{\mathrm{circ}}\le3\eps_0,\qquad Z_x\sim D_x .
\]
The tape and $x$ were arbitrary, so averaging over key generation and any selection of $x$ from $p_R$ proves the joint honest bound.

\emph{Statistical error.} Take a sender of size at most $\tilde T_0$ with no queries, and let $P_x(y)$ be the actual joint mass of selecting $x$ and accepting with output $y$; declining contributes zero, and invalid external records always reject (on invalid statements the dummy schedule rejects). By \eqref{eq:crypt}, the accepted vectors $Q_x$ computed from $W_x$ with the finite tape law satisfy $\sum_x\norm{P_x-Q_x}_1\le\epsilon_{\mathrm{crypt}}$, and $\sum_x\Tr W_x\le1+\epsilon_{\mathrm{mass}}$. For a fixed tape the path projectors resolve the identity, so each accepted vector for fixed choices $c$ is nonnegative with mass at most $\Tr W_x$. If $\nu,\nu'$ are the finite and ideal laws of the choices and $Q_{x,c}$ the accepted vector for choices $c$, replacing $\nu$ by $\nu'$ changes $Q_x$ in $\ell_1$ by at most $\sum_c\abs{\nu(c)-\nu'(c)}\norm{Q_{x,c}}_1\le2\epsilon_{\mathrm{coin}}\Tr W_x$; this uses a single $W_x$ valid for every tape. If $\Tr W_x=0$ all its path probabilities vanish; otherwise apply \cref{thm:pseudo-sampling} to $W_x/\Tr W_x$. Using \cref{lem:elementary} (which applies to masses above one after scaling both sides by a common factor) to pass from $\tilde D_x$ to $D_x$,
\[
\sum_xf_{D_x}(P_x)\le\epsilon_{\mathrm{crypt}}+(1+\epsilon_{\mathrm{mass}})\bigl(2\epsilon_{\mathrm{coin}}+\delta_{\mathrm{it}}+\epsilon_{\mathrm{circ}}\bigr)\le\eps_0+(1+\eps_0)(3\eps_0+2\eps_0^2)<5\eps_0 ,
\]
using $\mu\ge6$. The comparison per path is essential here, because the same path may have different acceptance decisions on different tapes.

\emph{Computational error with side information.} Fix $y\in\{0,1\}^o$. A modified sender runs the given sender, saves its classical submission, and runs the final test with the actual public transcript and residual register, decision one and the hardwired label $y$; it submits the saved pair if the test accepts and declines otherwise (and always declines on a missing submission). It makes no call to the reader, uses one copy of the residual register, and has size at most $\tilde T_0$ when sender and test together have size at most $T_0$. Let $P^{[y]}_x$ be its accepted vector. Conditional on the public transcript, the submission and the keys, the reader is deterministic and never acts on the residual register, so the real and ideal joint masses of acceptance, release label $y$ and test acceptance are
\[
\sum_xP^{[y]}_x(y)\qquad\text{and}\qquad\sum_xD_x(y)\sum_zP^{[y]}_x(z),
\]
respectively. For each $x$ the two vectors compared at coordinate $y$ have equal mass, so by \cref{lem:elementary}(3) and the statistical bound at the auxiliary budget
\[
\Bigl|\sum_x\Bigl(P^{[y]}_x(y)-D_x(y)\sum_zP^{[y]}_x(z)\Bigr)\Bigr|\le\sum_xf_{D_x}\bigl(P^{[y]}_x\bigr)\le5\eps_0 .
\]
The rejection contributions coincide in the two worlds, and summing over the $2^o$ labels proves the claim; the sum is in the analysis only, with one hardwired label per reduction.

\emph{Lengths and work.} For row $j$ let $p_j,h_j,C_j$ be the private description length, the transition count and the padded layout size, and $P_j,K_j,b_j$ the public bits, additional key bits and random bits of \cref{sec:osp}; $R_{\mathrm{row}}$ is the fixed reply length. Excluding common format fields and layouts generated from the public bounds,
\[
\begin{aligned}
P_G&=\sum_{j=1}^NP_j,                & K_G&\le P_G+b_\omega+\binom{2m}3+\sum_{j=1}^NK_j,\\
L_G&=NR_{\mathrm{row}}+2m+N,        & b_G&=b_\omega+\binom{2m}3+\sum_{j=1}^Nb_j .
\end{aligned}
\]
All these bounds are fixed by the public bounds and independent of $R$; the tapes include unused coins on shorter branches, so $G$ has a fixed input width. The prover prepares $m$ qubits, uses $m$ plus controls and $N$ helper outputs and at most $3N$ CNOTs in the public network; preparing the Bell pairs and triples uses $O(m)$ gates; the controller propagates at most $m$ Pauli strings through the padded Clifford circuits, and the basis changes and mask solutions use binary systems of order $O(m^2+N)$. Adding $\sum_jO((C_j+1)(\nrep+1)u^{16})$ from \cref{sec:osp}, a constant multiple of $m+N+\sum_j(C_j+1)(\nrep+1)u^{16}$ bounds $G_{\mathrm{prep}}$. Each execution visits $N$ helper layouts irrespective of the number of logical paths. Generating the layouts, fixing the tape positions and unrolling the bounded classical key generation computations gives a uniform deterministic Boolean circuit for $G$.
\end{proof}

\begin{corollary}[Choosing the one-use error before key generation]\label[corollary]{cor:oneuse-interface}
Fix the header, an integer $T_0\ge1$ and an integer $a\ge1$. Assume that the public bounds meet the threshold in \cref{thm:oneuse}. Under \cref{ass:lwe}, \cref{con:oneuse} with $\mu=a+o+6$ satisfies \cref{def:single-use} below with $\epsilon_G\le2^{-a}$ and $\epsview(T_0)\le2^{-a}$, and its statistical error at that budget is also at most $2^{-a}$. All honest costs and the size of the uniform classical key generation circuit are polynomial in the public bounds, $a$ and $\log(T_0+2)$. The algorithms take no input specifying a future reuse count.
\end{corollary}

\begin{proof}
\Cref{thm:oneuse} gives $3\cdot2^{-\mu}\le2^{-a}$, $5\cdot2^{-\mu}\le2^{-a}$ and $5\cdot2^{o-\mu}=\frac5{64}2^{-a}$. The first holds at every key pair. The last applies to a distinguisher holding the classical proof and arbitrary retained quantum memory; this is the guarantee used when a tagged reduction forwards its unique target call (the statistical bound alone would not justify that step). Take $G$ to be the key generation circuit just constructed: since key generation uses fixed-length uniform coins, every tape in its domain is a possible honest tape, so the deterministic output $(p_R,k_R)$ satisfies the per-key requirement for every $R$. The circuit for $G_{\mathrm{pub}}$ omits the private output wires, and proving and reading are those of \cref{con:oneuse}. The field counts and synthesis overhead above give the cost bound.
\end{proof}

For a standalone application take $T_0=2^\lambda$ and $a=\lambda$. Under compilation (\cref{sec:compiler}) we instead account for every simulated call in $T_0$ and increase $\mu$ to cover the number of possible target tags; all target choices use the same one-use algorithms.

\section{One-Shot Signatures and Payload Authentication}\label{sec:auth}

The compiler of \cref{sec:compiler} must prevent a prover from using one serial for two different payloads. We obtain this from one-shot signatures, used in the weakest form that suffices: a scheme for two fixed messages. The verifier samples the public signature parameters $\sigpar$ once as part of its public key $\pk$. For each proof, the prover generates a list of one-shot verification keys under $\sigpar$. This list is the serial. The prover signs the bits of a fixed-length digest of the payload, one bit per key. Anyone can check the signature deterministically. The sampling verifier alone can read the inner proof. Running a one-bit one-time scheme in parallel and then signing a hash of the message is the route of Ben-David and Sattath for tokenized signatures \cite[Section~5, Algorithms~4--5 and Theorem~13]{BDS23}, and Champion, Kitagawa, Nishimaki and Yamakawa extend one-shot MACs to many bits in the same parallel way \cite[proof of Theorem~4.3]{CKNY25}. In the tokenized setting of \cite{BDS23} the keys are generated honestly by the issuer; here the prover supplies the verification keys, possibly maliciously, and the signed payload may depend on them, which is what \cref{lem:bitwise,lem:auth} address.

One feature of the application dictates the details. The honest payload contains a proof that is computed \emph{after} the serial and depends on it, so the signed message is a function of the verification key. A one-shot signature scheme is only required to be correct for each fixed message (as in \cite[Definition~9]{SZ25}); position-wise signing reduces correctness for messages chosen after the keys to fixed-message correctness at the cost of a factor $2L_H$, while the security reduction loses nothing, because the forger itself chooses the verification key.

\subsection{One-shot signatures on two messages}

\begin{definition}[One-shot signatures on two messages \cite{AGKZ20,SZ25}]\label[definition]{def:oss}
Fix efficiently specified distinct strings $m_0\ne m_1$ of equal length. A \emph{one-shot signature scheme} $\OSS(2)$ on $\{m_0,m_1\}$ with parameter $\kappa$ consists of
\begin{itemize}
\item a classical PPT algorithm $\alg{ParGen}_{\mathrm{sig}}(1^\kappa)$ that samples public signature parameters $\sigpar$;
\item a QPT algorithm $\alg{Gen}_{\mathrm{sig}}(\sigpar)$ that outputs a classical verification key $\svk\in\{0,1\}^{\ell_{\mathrm{svk}}}$ and a quantum signing register $K$;
\item a QPT algorithm $\alg{Sign}_{\mathrm{sig}}(\sigpar,\svk,K,m_b)$ that consumes $K$ and outputs a classical signature $\sigma\in\{0,1\}^{\ell_\sigma}$;
\item a deterministic classical polynomial-time predicate $\alg{Ver}_{\mathrm{sig}}(\sigpar,\svk,m,\sigma)\in\{0,1\}$, which rejects every input not of the prescribed lengths and every $m\notin\{m_0,m_1\}$.
\end{itemize}
The lengths $\ell_{\mathrm{svk}},\ell_\sigma$ are fixed polynomials in $\kappa$. The \emph{correctness error} is
\[
\epsilon_{\mathrm{sig}}=\max_{b\in\{0,1\}}\Pr\bigl[\alg{Ver}_{\mathrm{sig}}(\sigpar,\svk,m_b,\sigma)=0\bigr],
\]
where we sample $\sigpar\leftarrow\alg{ParGen}_{\mathrm{sig}}(1^\kappa)$ and $(\svk,K)\leftarrow\alg{Gen}_{\mathrm{sig}}(\sigpar)$, then sign the message by running $\sigma\leftarrow\alg{Sign}_{\mathrm{sig}}(\sigpar,\svk,K,m_b)$. The \emph{forgery bound} at size $T$ is
\[
\beta_{\mathrm{sig}}(T)=\sup_{\mathcal F}\Pr\bigl[\alg{Ver}_{\mathrm{sig}}(\sigpar,\svk,m_0,\sigma_0)=\alg{Ver}_{\mathrm{sig}}(\sigpar,\svk,m_1,\sigma_1)=1\bigr],
\]
where $(\svk,\sigma_0,\sigma_1)\leftarrow\mathcal F(\sigpar)$ and the supremum ranges over quantum circuits $\mathcal F$ of size at most $T$ in the sense of \cref{def:adversaries}. The forger chooses the verification key. The scheme is \emph{polynomially secure} if $\epsilon_{\mathrm{sig}}$ and $\beta_{\mathrm{sig}}(T)$ are negligible in $\kappa$ for every polynomial $T$ (a qualitative claim), \emph{uniformly secure} if $\epsilon_{\mathrm{sig}}$ is negligible and for every uniform QPT forger $\mathcal F$ there is a negligible function $\nu_{\mathcal F}$ such that $\mathcal F$ succeeds with probability at most $\nu_{\mathcal F}(\kappa)$, and \emph{subexponentially secure with exponent $\zeta>0$} if $\epsilon_{\mathrm{sig}}\le2^{-\kappa^\zeta}$ and $\beta_{\mathrm{sig}}(2^{\kappa^\zeta})\le2^{-\kappa^\zeta}$ for all large $\kappa$.
\end{definition}

Any one-shot signature scheme in the sense of \cite{AGKZ20} or \cite[Definition~9]{SZ25} whose message space contains $m_0$ and $m_1$ is an $\OSS(2)$ scheme: signing there does not take $\svk$ as input, which only means that our signing algorithm ignores it. The winning event of the security game in \cite[Definition~9]{SZ25} is displayed as the acceptance of two pairs $(m_0,\sigma_0),(m_1,\sigma_1)$ under one key, without the condition $m_0\ne m_1$; that condition is necessary (otherwise one honest signature, output twice, wins), and we read the definition with it. For two fixed distinct messages it holds automatically, so the form above is exactly the specialisation of the definition with this condition.

\subsection{Signing the bits of a string}

\begin{construction}[Position-wise signatures]\label[construction]{con:bitwise}
Let $L_H\ge1$. Sample $\sigpar\leftarrow\alg{ParGen}_{\mathrm{sig}}(1^\kappa)$ once.
\begin{enumerate}
\item $\alg{Gen}_{L_H}(\sigpar)$ runs $\alg{Gen}_{\mathrm{sig}}(\sigpar)$ independently $L_H$ times and returns $\svk=(\svk_1,\dots,\svk_{L_H})$ and $K=(K_1,\dots,K_{L_H})$;
\item for $v\in\{0,1\}^{L_H}$, the algorithm $\alg{Sign}_{L_H}(\sigpar,\svk,K,v)$ computes $\sigma_i\leftarrow\alg{Sign}_{\mathrm{sig}}(\sigpar,\svk_i,K_i,m_{v_i})$ for $i=1,\dots,L_H$ and returns $\sigma=(\sigma_1,\dots,\sigma_{L_H})$;
\item $\alg{Ver}_{L_H}(\sigpar,\svk,v,\sigma)=\bigwedge_{i=1}^{L_H}\alg{Ver}_{\mathrm{sig}}(\sigpar,\svk_i,m_{v_i},\sigma_i)$, after parsing $\svk$ and $\sigma$ into $L_H$ fields of the prescribed lengths (a parsing failure rejects).
\end{enumerate}
Verification keys have $L_H\ell_{\mathrm{svk}}$ bits and signatures $L_H\ell_\sigma$ bits.
\end{construction}

\begin{lemma}[Messages chosen after the keys]\label[lemma]{lem:bitwise}
Let $t_{\mathrm{ver}}$ bound the cost of $\alg{Ver}_{\mathrm{sig}}$.
\begin{enumerate}
\item Let $\sigpar\leftarrow\alg{ParGen}_{\mathrm{sig}}(1^\kappa)$, let $Y$ be a classical or quantum register whose state given $\sigpar$ is independent of a subsequent run $(\svk,K)\leftarrow\alg{Gen}_{L_H}(\sigpar)$, and let a procedure $S$ of unbounded size, without access to $K$, output $v\in\{0,1\}^{L_H}$ or $\bot$ by acting on $(\sigpar,\svk,Y)$ and its own workspace. Then
\[
\Pr\bigl[v\ne\bot\ \text{and}\ \alg{Ver}_{L_H}(\sigpar,\svk,v,\alg{Sign}_{L_H}(\sigpar,\svk,K,v))=0\bigr]\le2L_H\epsilon_{\mathrm{sig}} .
\]
\item Let $\mathcal F$ be a quantum circuit that on input $\sigpar$ outputs $(\svk,v,\sigma,v',\sigma')$. The probability that $v\ne v'$ and that both checks $\alg{Ver}_{L_H}(\sigpar,\svk,v,\sigma)=1$ and $\alg{Ver}_{L_H}(\sigpar,\svk,v',\sigma')=1$ hold is at most $\beta_{\mathrm{sig}}\bigl(\abs{\mathcal F}+O(L_H(\ell_{\mathrm{svk}}+\ell_\sigma+1))\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $i\in[L_H]$ and $b\in\{0,1\}$ let $f_{i,b}(\sigpar,\svk_i)$ be the probability that $\alg{Ver}_{\mathrm{sig}}(\sigpar,\svk_i,m_b,\sigma_i)=0$ when $\sigma_i\leftarrow\alg{Sign}_{\mathrm{sig}}(\sigpar,\svk_i,K_i,m_b)$ is computed from the conditional state of $K_i$ given $(\sigpar,\svk_i)$. The $L_H$ key generations are independent, so given $(\sigpar,\svk)$ the registers $K_1,\dots,K_{L_H}$ are in a product of their conditional states given $(\sigpar,\svk_i)$, and this product is independent of $Y$. Since $S$ does not act on $K$, conditioning on its outcome $v$ leaves this product unchanged: conditional on $(\sigpar,\svk,v)$, the register $K_i$ is in its conditional state given $(\sigpar,\svk_i)$, and position $i$ fails with probability $f_{i,v_i}(\sigpar,\svk_i)\le f_{i,0}(\sigpar,\svk_i)+f_{i,1}(\sigpar,\svk_i)$. Taking expectations, $\E f_{i,b}(\sigpar,\svk_i)$ is the fixed-message failure probability of $m_b$, which is at most $\epsilon_{\mathrm{sig}}$, and a union bound over the $L_H$ positions gives the claim.

(2) If $v\ne v'$ and both verify, let $i$ be the first position with $v_i\ne v'_i$. Then $\sigma_i$ and $\sigma'_i$ are accepted signatures of $m_{v_i}$ and $m_{v'_i}=m_{1-v_i}$ under the same key $\svk_i$. The forger that runs $\mathcal F(\sigpar)$, finds $i$ and outputs $\svk_i$ together with the two signatures in the order of the messages has the stated size and succeeds whenever $\mathcal F$ does. No position is guessed.
\end{proof}

\subsection{A digest of fixed length}

\begin{construction}[Iterated digest]\label[construction]{con:digest}
Use an independent dimension $d_H$ of \cref{ass:lwe} with $q_H=d_H^{32}$, $\ell_H=\log q_H$, $L_H=d_H\ell_H$ and $M_H=L_H+4d_H+1$, and publish a uniform $A\in\Z_{q_H}^{M_H\times d_H}$. The compression function maps $z\in\{0,1\}^{M_H}$ to the canonical $L_H$-bit encoding of $A^\top z\bmod q_H$ (an Ajtai-type function \cite{Ajt96,GGH96}). Write a payload $a\in\{0,1\}^p$ as $b_H=\lceil p/(M_H-L_H)\rceil$ consecutive blocks $a_1,\dots,a_{b_H}$ of $M_H-L_H=4d_H+1$ bits, padding the last block on the right with zeros. Put $z_0=0^{L_H}$, let $z_j$ be the compression of $z_{j-1}\Vert a_j$, and output $H_A(a)=z_{b_H}$ (the Merkle--Damg\aa rd iteration \cite{Mer89,Dam89}).
\end{construction}

\begin{lemma}[Fixed-length digest]\label[lemma]{lem:digest}
\Cref{con:digest} uses $M_Hd_H\ell_H$ uniform key bits and $t_H=O(b_HM_HL_H)$ evaluation gates. For every power of two $d_H\ge d_0$ (\cref{ass:lwe}) it satisfies \cref{def:crh} with
\[
\beta_H(T)\le2^{1-d_H^\delta}\qquad\text{whenever }T+O(t_H+M_H\ell_H)\le2^{d_H^\delta}.
\]
\end{lemma}

\begin{proof}
Each round uses at most $M_Hd_H$ conditional additions of $\ell_H$-bit integers modulo a power of two, which gives the time bound.

Given a collision, walk backwards from the final round through equal compression outputs; equal inputs to a round imply equal previous digests, and since zero padding at the fixed length $p$ is injective, some round has distinct inputs and equal outputs. Subtracting those inputs gives $0\ne w\in\{-1,0,1\}^{M_H}$ with $A^\top w=0\bmod q_H$; the two forward evaluations and the search cost $O(t_H)$ gates.

On an LWE challenge $(A,y)$ with $y\in\Z_{q_H}^{M_H}$, give only $A$ to the collision finder, output zero if it fails, and otherwise test whether $\abs{w^\top y}_{q_H}\le M_Hd_H^2$. For $y=As+e$ we have $w^\top y=w^\top e\bmod q_H$, so the test passes whenever every $\abs{e_i}\le d_H^2$; this event is independent of the collision, which depends on $A$ alone, and by \eqref{eq:tail} and a union bound it fails with probability at most $2M_He^{-\pi d_H^2}/(1-e^{-2\pi})$. For uniform $y$, the value $w^\top y$ is uniform even given $A$ and the collision, since a nonzero coordinate of $w$ is a unit, so the test passes with probability at most $(2M_Hd_H^2+1)/q_H$. By \cref{lem:digest-margin} the two quantities sum to at most $1/4$, so the distinguishing gap is at least half the collision probability, and \cref{ass:lwe} gives the claim.
\end{proof}

\subsection{Authentication with public checking}

\begin{definition}[Payload authentication]\label[definition]{def:auth}
For a payload length $p$, with serial and response lengths $h$ and $\ell_a$ that are fixed polynomials in the security parameters and do not depend on $p$, a \emph{payload authentication scheme} consists of a classical PPT algorithm $\AuthGen\to P_A$, whose output is public; a QPT algorithm $\Issue(P_A)\to(s,K_s)$ with a classical serial $s\in\{0,1\}^h$ and a token register $K_s$; a QPT algorithm $\Respond(P_A,s,K_s,a)$ that consumes the token and authenticates a payload $a\in\{0,1\}^p$ by a classical response $\sigma\in\{0,1\}^{\ell_a}$; and a deterministic classical polynomial-time predicate $\Chk(P_A,s,a,\sigma)\in\{0,1\}$ that rejects malformed encodings. There is no secret checking key.
\begin{itemize}
\item \emph{Correctness after issuance.} Sample $P_A$ and allow an arbitrary preceding interaction that uses $P_A$. At one opportunity, fixed by a rule before its fresh token is seen, perform a fresh honest issuance with independent workspace and give the serial $s$ to a selector, keeping $K_s$ untouched. The selector may use $P_A$, the earlier history, $s$ and its own workspace to choose a payload $a$, or skip; it has no other access to the issuance. On use, run $\Respond$ and $\Chk$. We require
\[
\Pr[\text{issuance used and }\Chk(P_A,s,a,\sigma)=0]\le\epsauth .
\]
\item \emph{Binding.} The \emph{binding bound} at size $T$ is
\[
\betaauth(T)=\sup_{\mathcal F}\Pr\bigl[a\ne a'\ \text{and}\ \Chk(P_A,s,a,\sigma)=\Chk(P_A,s,a',\sigma')=1\bigr],
\]
where $(s,a,\sigma,a',\sigma')\leftarrow\mathcal F(P_A)$ and the supremum is over quantum circuits $\mathcal F$ of size at most $T$ in the sense of \cref{def:adversaries}. Serials may be chosen maliciously, and several accepted responses for one payload are allowed.
\end{itemize}
\end{definition}

Because the predicate is public, a player that submits records for checking can evaluate the checks itself; binding against any number of classical check calls is therefore covered by including their cost in $T$.

\begin{construction}[Hash-then-sign authentication]\label[construction]{con:auth}
Let $L_H$ and $H_A$ be as in \cref{con:digest}, and use $\OSS(2)$ with parameter $\kappa$ in \cref{con:bitwise} with $L_H$ positions.
\begin{enumerate}
\item $\AuthGen$: sample $\sigpar\leftarrow\alg{ParGen}_{\mathrm{sig}}(1^\kappa)$ and the digest key $A$, and output $P_A=(\sigpar,A)$.
\item $\Issue$: run $(\svk,K)\leftarrow\alg{Gen}_{L_H}(\sigpar)$ and output $s=\svk$ and $K_s=K$; thus $h=L_H\ell_{\mathrm{svk}}$.
\item $\Respond(P_A,s,K_s,a)$. Compute $v=H_A(a)$ and return the signature $\sigma\leftarrow\alg{Sign}_{L_H}(\sigpar,s,K_s,v)$ of length $\ell_a=L_H\ell_\sigma$.
\item $\Chk(P_A,s,a,\sigma)$. Reject if any field has the wrong length. Otherwise, return $\alg{Ver}_{L_H}(\sigpar,s,H_A(a),\sigma)$.
\end{enumerate}
The lengths $h$ and $\ell_a$ depend only on $\kappa$ and $d_H$, so they are fixed before the payload length $p$.
\end{construction}

\begin{lemma}[Authentication from one-shot signatures]\label[lemma]{lem:auth}
Let $t_H$ be the cost of $H_A$ on $p$-bit inputs and $t_{\mathrm{ver}}$ that of $\alg{Ver}_{\mathrm{sig}}$. \Cref{con:auth} satisfies \cref{def:auth} with
\[
\begin{gathered}
\epsauth\le2L_H\epsilon_{\mathrm{sig}},\qquad\betaauth(T)\le\beta_H(T')+\beta_{\mathrm{sig}}(T'),\\
T'=T+O\bigl(t_H+t_{\mathrm{set}}+L_H(t_{\mathrm{ver}}+\ell_{\mathrm{svk}}+\ell_\sigma+1)\bigr),
\end{gathered}
\]
where $t_{\mathrm{set}}$ bounds the costs of $\alg{ParGen}_{\mathrm{sig}}$ and of sampling $A$.
\end{lemma}

\begin{proof}
\emph{Correctness.} In the experiment of \cref{def:auth}, the history and $A$ are independent of the coins of the fresh issuance given $\sigpar$, and the selector does not touch the token. Apply \cref{lem:bitwise}(1) with $Y$ consisting of $A$, the history and the selector's workspace, and with $S$ the selector followed by $H_A$.

\emph{Binding.} Consider an output $(s,a,\sigma,a',\sigma')$ with $a\ne a'$ that passes both checks, and put $v=H_A(a)$ and $v'=H_A(a')$. If $v=v'$, the pair $(a,a')$ is a collision of $H_A$: a collision finder that receives $A$, samples $\sigpar$ itself, runs $\mathcal F(P_A)$ and outputs $(a,a')$ succeeds in this case. If $v\ne v'$, then $(s,v,\sigma,v',\sigma')$ satisfies the event of \cref{lem:bitwise}(2): a forger that receives $\sigpar$, samples $A$ itself, runs $\mathcal F(P_A)$, computes $v,v'$ and continues as in that proof succeeds in this case. Both reductions have size at most $T'$, which gives the bound.
\end{proof}

\paragraph{Lengths and costs.} Excluding common format fields, $P_A$ has $\abs{\sigpar}+M_Hd_H\ell_H$ bits, there is no secret authentication key, $h=L_H\ell_{\mathrm{svk}}$, $\ell_a=L_H\ell_\sigma$, and a token consists of $L_H$ signing registers. With $t_{\mathrm{gen}},t_{\mathrm{sign}}$ the costs of $\alg{Gen}_{\mathrm{sig}}$ and $\alg{Sign}_{\mathrm{sig}}$, sufficient gate budgets for parameter generation, issuance, response and checking are $t_{A,0}=O(t_{\mathrm{set}})$, $t_{A,I}=O(L_Ht_{\mathrm{gen}})$, $t_{A,R}=O(t_H+L_Ht_{\mathrm{sign}})$ and $t_{A,C}=O(t_H+L_H(t_{\mathrm{ver}}+\ell_{\mathrm{svk}}+\ell_\sigma))$.

\paragraph{What is used of the signature scheme.} The compiler uses the signature scheme only through \cref{lem:auth}: fixed-message correctness and the forgery game, with public verification. A no-cloning primitive with private verification, such as a one-of-two puzzle \cite{RS19,BK24} or a two-tier one-shot signature scheme, in which signatures of one message are verified privately \cite{MPY23}, would require the checks in the proof of \cref{thm:compiler} to be answered by the challenger of that primitive, so its security would have to hold under adaptive classical verification queries. Whether such a weaker primitive suffices is left open (\cref{sec:open}); two-tier schemes are known from LWE \cite{MPY23}.

\section{From One Use to Reusable Verification}\label{sec:compiler}

The compiler applies to any efficiently samplable family $D_x$ with a deterministic private reader. We isolate two transformations: the first supplies a family of inner key pairs indexed by tags, and the second prevents the prover from using one tag for two different payloads, by the authentication scheme of \cref{sec:auth}. The obfuscated circuit of the first stage contains no signature or authentication code. Both stages use established techniques---punctured programming with indistinguishability obfuscation \cite{SW14} and the use of a fresh verification key as a tag in the style of Canetti, Halevi and Katz \cite{CHK04}---and the new ingredients are the tagged single-release game, the one-payload log with its replay rule, and the accounting of conflicts at the endpoints.

\subsection{Input and intermediate interfaces}

Fix laws $D_x$ with an efficient public quantum sampler, input width $n$ and output width $o$; we count its gate cost $t_x$ whenever a reduction draws an independent ideal sample.

\begin{definition}[Single-use input]\label[definition]{def:single-use}
A single-use argument has the following algorithms, with fixed public bounds and fixed padded widths.
\begin{enumerate}
\item A deterministic polynomial-size classical circuit $G$, which can be generated in polynomial time, implements key generation on a uniform tape $R\in\{0,1\}^{b_G}$: $(p_R,k_R)=G(R)$; write $G_{\mathrm{pub}}(R)=p_R$.
\item A public QPT prover on $(p_R,x)$ returns a classical proof $\pi\in\{0,1\}^{L_G}$.
\item A deterministic stateless classical polynomial-time reader on $(p_R,k_R,x,\pi)$ returns $(\dec,Y)$ as in \cref{def:one-release}.
\end{enumerate}
The honest error is at most $\epsilon_G$ at every supported key pair and valid input. Write $\epsview(T)$ for the computational error of \cref{def:one-release} at $Q=0$, including a final test of the residual quantum register, with combined size budget $T$; the prover in this game chooses its input after seeing the public data.
\end{definition}

\begin{definition}[Tagged use: selective and fresh games]\label[definition]{def:tagged}
A tagged scheme has a classical PPT key generator returning $(P,K)$, a deterministic classical polynomial-time public map $\Derive(P,s)$ on tags $s\in\{0,1\}^h$, a public QPT prover on the derived data and $x$, and a deterministic stateless classical polynomial-time reader $\Read(K,s,x,\pi)$ with access to $P$. The honest error is at most $\epsilon_G$ for every supported key pair, tag and legal input. In either game a size-$T$ quantum player receives $P$, retains quantum memory across calls and returns a bit; local use of public data, including derivation at any tag, is unrestricted within the size budget. It may make up to $q$ adaptive classical \emph{ordinary calls} $(s,x,\pi)$, each returning the full read $(\dec,Y)$, and one \emph{special call} $(s^*,x,\pi)$ outside that count, under the following rules.
\begin{enumerate}
\item In the \emph{selective game} $s^*$ is fixed before key generation, and ordinary calls at $s^*$ are forbidden throughout.
\item In the \emph{fresh game} the player chooses $s^*$ when making the special call; it must be a tag at which no ordinary call has been made, and ordinary calls there are forbidden afterwards.
\end{enumerate}
The real answer to the special call is the full read; the ideal answer preserves $\dec$ and supplies $\bot$ if $\dec=0$ and an independent sample of $D_x$ otherwise. Ordinary calls follow the same rule in both worlds, and the player may finish without a special call. The suprema of the gaps in its probability of returning one are $\epssel(T,q)$ and $\epsfresh(T,q)$; the selective supremum includes all fixed targets.
\end{definition}

For one designated release with decision access one may restrict ordinary calls in these games to decision bits; only the target release then needs a sample from the challenger. We prove the version that allows full reads at other tags.

\begin{construction}[Deriving an inner public key]\label[construction]{con:derive}
Given \cref{def:single-use}, choose a tag length $h$ and use the puncturable function of \cref{lem:tree} with input length $h$, output length $b_G$ and key length $u_0$.
\begin{enumerate}
\item Generate a uniform $\tk\in\{0,1\}^{u_0}$ and publish $P=\iO(1^k,C_{\tk})$ with fresh coins, where $C_{\tk}(s)=G_{\mathrm{pub}}(F_{\tk}(s))$ is padded to the common size specified below; keep $\tk$.
\item $\Derive(P,s)=P(s)$; run the original public prover on this value and $x$.
\item To read, compute $(p_R,k_R)=G(F_{\tk}(s))$ and return the original reader's output on $(p_R,k_R,x,\pi)$.
\end{enumerate}
\end{construction}

\begin{theorem}[Selective tagged security]\label[theorem]{thm:selective}
\Cref{con:derive} preserves the per-key honest error. Under \cref{ass:io} and \cref{lem:tree},
\begin{equation}\label{eq:selective}
\epssel(T,q)\le\epsview(T_1)+2\epsio+2\epstree ,
\end{equation}
when the obfuscation and puncturing guarantees cover the size $T_1$ specified below, including the reduction overhead of \cref{lem:tree}.
\end{theorem}

\begin{proof}
Exact functionality gives the honest claim, also for a tag chosen after publication. Fix a target $s^*$ and a player, and for each choice of real or ideal special answer compare the following games.

\emph{An equivalent exceptional circuit.} Put $\tk'=\tk\{s^*\}$ and $p^*=G_{\mathrm{pub}}(F_{\tk}(s^*))$, and switch $P$ to a fresh obfuscation of
\[
C'_{\tk',s^*,p^*}(s)=\begin{cases}p^*&s=s^*,\\G_{\mathrm{pub}}(F_{\tk'}(s))&s\ne s^*.\end{cases}
\]
The sibling seeds compute every other leaf exactly, so the two padded circuits agree everywhere. A distinguisher that knows $\tk$ can answer all reads, including the special answer with the chosen rule. Fixing the key and the other common data and averaging bounds the change by $\epsio$ in each world.

\emph{An independent tape.} The reader now uses $\tk'$ away from $s^*$ and the tape $F_{\tk}(s^*)$ at $s^*$. Replace this tape by a fresh uniform $R$, both in the exceptional public value and in the private reader. Given the sibling seeds and the challenged tape, a puncturing distinguisher computes $G$ on that tape, builds and obfuscates the exceptional circuit, runs the player and answers the whole interaction; no unpunctured key is needed. This changes each probability by at most $\epstree$.

\emph{One use.} In these two worlds the challenged pair is independent of the siblings. A single-use player receives $p_R$, samples its own tree key and punctures it at $s^*$, inserts $p_R$ at the exception and obfuscates the resulting circuit. It answers other reads locally; at the special call it forwards exactly $(x,\pi)$ to its challenger, and its final test resumes the simulation with the saved memory and the challenger's answer, continuing to answer off-target calls. If the player stops before making the special call, the single-use player saves its output, submits the pair $(0^n,0^{L_G})$ and ignores the answer. Thus the gap here is at most $\epsview(T_1)$, and the triangle inequality gives \eqref{eq:selective}.

\emph{Circuit budgets.} Let $t_F$ bound full and punctured tree evaluation and puncturing, $t_G,t_V$ the original key generation and reader costs, and $P_G$ the public output length. A common circuit size $C=O(t_G+t_F+P_G+h(u_0+1)+b_G)$ suffices, including hardwired fields, the tag comparison and the output selection. With $t_{\mathrm{io}}(C),\ell_{\mathrm{io}}(C)$ the obfuscation cost and output length, a common budget for the three simulations is
\[
T_1=T+O\bigl(C+t_{\mathrm{io}}(C)+\ell_{\mathrm{io}}(C)+t_x+(q+1)(t_F+t_G+t_V+h+n+L_G+o+1)\bigr);
\]
only one ideal draw is needed, all simulations use the player's advice once, the additional tree hybrids have the costs of \cref{lem:tree}, and no tags are enumerated.
\end{proof}

\subsection{The reusable scheme}

\begin{construction}[Serial as a tag]\label[construction]{con:serial-tag}
Take a tagged scheme (\cref{def:tagged}) and a payload authentication scheme (\cref{def:auth}) with matching tag and serial length $h$, payload width $p=n+L_G$ and response width $\ell_a$.
\begin{enumerate}
\item The verifier generates $(P,K)$ for the tagged scheme and independently samples $P_A\leftarrow\AuthGen$. It publishes $\pk=(P,P_A)$ and retains $\vk=(\pk,K)$. Authentication requires no additional secret.
\item On $x$, issue a fresh serial $s$ and keep its token untouched; run the tagged prover with $\Derive(P,s)$ to obtain $\pi$; respond with the token on $w=x\Vert\pi$; send $(s,\pi,\sigma)$.
\item On $(x,s,\pi,\sigma)$ reject invalid exterior encodings, compute $\Chk(P_A,s,x\Vert\pi,\sigma)$ and reject on failure, and otherwise return $\Read(K,s,x,\pi)$; for a decision call disclose only the decision bit.
\end{enumerate}
The label of \cref{def:syntax} is $(s,x,\pi)$, i.e.\ the authentication response is excluded. The proof has $h+L_G+\ell_a$ bits, each algorithm makes a constant number of calls to the interfaces with linear encoding cost, and the verifier has no log or counter.
\end{construction}

\begin{theorem}[Reuse from one authorised payload per serial]\label[theorem]{thm:compiler}
For a size-$T$ player making $q_c$ calls as in \cref{def:multi-release}, the computational error of \cref{con:serial-tag} is at most
\begin{equation}\label{eq:compiler-sel}
\betaauth(T_A)+2^h\epssel(T_S,q_c),
\end{equation}
and, if a fresh-tag guarantee is available, also at most
\begin{equation}\label{eq:compiler-fresh}
\betaauth(T_A)+q_c\,\epsfresh(T_S,q_c),
\end{equation}
with the simulation sizes $T_A,T_S$ of \eqref{eq:compiler-budget}. The honest error of \cref{def:one-release} is at most $\epsilon_G+\epsauth$, averaged over key generation.
\end{theorem}

\begin{proof}
\emph{Completeness.} Couple with the same execution in which the authentication check is omitted. The two outputs differ only if the check fails, which has probability at most $\epsauth$ by \cref{def:auth}, since the inner prover uses separate workspace. Conditional on the keys, the serial and the legal input chosen before the fresh proof, the unfiltered read has error at most $\epsilon_G$. The same reasoning bounds by $j(\epsilon_G+\epsauth)$ the statistical error of the joint stream of at most $j$ fresh honest inputs, decisions and outputs, with inputs chosen adaptively from public data and earlier such observations (but without observing or reusing the generated proofs or private prover registers): first couple to a stream with checks omitted, charging each reached failure by its unconditional bound; then replace the unfiltered outputs one at a time by independent ideal samples, which costs $\epsilon_G$ per step because, conditional on a shared prefix and the keys, the next fresh issuance and proving workspace are independent of the earlier uses.

\emph{Eliminating conflicts.} Call a query \emph{authorised} when its exterior syntax and authentication check pass, even if the inner reader rejects. Let $Z$ be the final test bit and $\mathsf E$ the event of two authorised distinct payloads for one serial, and write $u=0,1$ for the real and ideal endpoints. In each endpoint $\Pr_u[\mathsf E]\le\betaauth(T_A)$: a binding adversary receives $P_A$, generates the tagged keys itself, evaluates the public check on every query and simulates the rest of the interaction, using the real reader at every authorised contact and, in the ideal endpoint, maintaining the replacement table of \cref{def:multi-release} with its own draws from $D_x$; it logs the authorised records and, at the first conflict, outputs the two conflicting records and stops, without running the final test. For $Z'=Z\ind_{\overline{\mathsf E}}$ we have $\E_uZ=\E_uZ'+\E_u[Z\ind_{\mathsf E}]$ with $0\le\E_u[Z\ind_{\mathsf E}]\le\betaauth(T_A)$, hence
\[
\abs{\E_0Z-\E_1Z}\le\abs{\E_0Z'-\E_1Z'}+\betaauth(T_A).
\]
We keep the zero score on conflicts in every hybrid below; no intermediate conflict probability enters the bound.

\emph{Switching a fixed tag.} Order the $2^h$ tags lexicographically and replace real releases by ideal ones tag by tag, preserving all decisions. For adjacent hybrids, which differ only at a tag $s^*$, a selective player receives the tagged public data and runs $\AuthGen$ itself. It rejects failed checks, logs authorised payloads, and stops with score zero on a conflict. At tags other than $s^*$ it uses ordinary reads for real releases and decisions; at previously switched tags it uses the correct decision and draws a fresh ideal sample on the first accepted release of a label, saving it for repeats. At the first authorised contact with $s^*$, even a decision-only query, it makes the special call on the submitted $(x,\pi)$, saves the whole answer privately and reveals only the requested part. Every further authorised contact at $s^*$ before an abort has the same payload, and the saved answer is reused irrespective of the response used for authentication. Unsuccessful authentications consume no challenge; if the tag is never contacted, no special call is made.

For the real special call, the saved answer is exactly the deterministic read. For the ideal call with $\dec=1$, the independent sample is drawn at the first contact but stays hidden until the first release. This does not change the joint law: until the first release no operation uses the hidden sample, so on every transcript prefix the joint state of the sample register and the (subnormalised) player state is $\sum_yD_x(y)\proj y\otimes\rho_{\mathrm{prefix}}$, each further instrument branch acting by the same completely positive map for every $y$; revealing the sample at the first release therefore has the same law as drawing it then. After the release both experiments use the same stored value, and rejection fixes the answer to $\bot$ in both worlds. By induction from the empty prefix, the player's subnormalised state coincides with that of the corresponding hybrid on every nonaborted transcript, and on a conflict both modified scores are zero. Hence each adjacent pair differs by at most $\epssel(T_S,q_c)$, and summing gives \eqref{eq:compiler-sel}.

\emph{Fresh tags.} Order distinct tags by first authorised contact (decision-only calls included); hybrid $j$ idealises the first $j$ distinct tags in this order. The switch between $j-1$ and $j$ chooses its fresh target at the first authorised contact with the $j$-th distinct tag; there has been no read at this tag, since authorisation is checked locally and unauthorised calls cause no reads. Before that contact every encountered tag is simulated as in hybrid $j-1$; after it, the saved challenge is used for that tag, the earlier replacements continue, and new tags use real reads. The same transcript induction applies because the order is computed from the observed history, and if the $j$-th distinct tag never arrives the scores coincide. There are at most $q_c$ switches, which proves \eqref{eq:compiler-fresh}.

\emph{Simulation costs.} Let $t_{S,0},t_{S,C}$ be the costs of tagged key generation and a full read and $t_{A,0},t_{A,C}$ the authentication parameter generation and checking costs; put $P_\Sigma=1+p+h+\ell_a+\abs{\pk}+\abs{\vk}+o$ and let $T_{\mathrm{pre}}\le T$ bound the player up to its last query, including advice. A sufficient pair of budgets is
\begin{equation}\label{eq:compiler-budget}
\begin{aligned}
T_A&=T_{\mathrm{pre}}+O\bigl(t_{S,0}+q_c(t_{S,C}+t_{A,C}+t_x)+(q_c+1)^2P_\Sigma\bigr),\\
T_S&=T+O\bigl(t_{A,0}+q_c(t_{A,C}+t_x)+(q_c+1)^2P_\Sigma\bigr).
\end{aligned}
\end{equation}
Each simulated read is computed at most once per outer call; an ordinary read returns a decision by withholding the sample; logs store at most $q_c$ records, and pairwise comparisons implement conflict detection and the lookup of earlier samples, with a counter for the distinct tags seen. $T_S$ includes a hardwired target or index and $T_A$ tagged key generation, also when the target is chosen adaptively. Neither simulation copies a residual state. The binding adversary is converted into a digest collision finder or a signature forger by \cref{lem:auth}, and the tagged game is bounded by \cref{thm:selective}.
\end{proof}

\begin{corollary}[Decision access around one release]\label[corollary]{cor:decision-access}
For one designated release and $Q$ decision queries, the same computational bounds hold with $q_c=Q+1$ and with the ordinary tagged calls of \cref{def:tagged} restricted to decision bits.
\end{corollary}

\begin{proof}
In an adjacent comparison the only changed draw is at the target. On branches where the designation is for another tag, the target reveals only decisions, and those branches and their scores have identical laws in the two hybrids: couple the histories until the designation using the same decisions, after which the target has no release left. The same holds if the fresh target has not yet been selected when a different tag is designated. Set the score on these branches to zero and stop there without answering the designation; an unauthorised designation likewise contributes no difference. The remaining simulation makes its special call at the first authorised target contact and uses only decision bits elsewhere, and the endpoint conflict bounds are unchanged.
\end{proof}

\begin{corollary}[Statistical marginal for one release]\label[corollary]{cor:stat-marginal}
With $Q$ decision queries and one designation, the statistical error of \cref{def:one-release} is bounded by \eqref{eq:compiler-sel} and, when available, by \eqref{eq:compiler-fresh}, with $q_c=Q+1$ and $T_S$ in \eqref{eq:compiler-budget} increased by $O((h+n+o+1)2^{h+n+o})$; the authentication term needs only the original query-producing computation.
\end{corollary}

\begin{proof}
Stop at the designation; later trace-preserving operations cannot change its marginal. Let $\Delta$ be the signed difference of the real and ideal masses at each $(s,x,\dec,y)$; these sum to zero and vanish on rejection, and the event containing exactly the positive coordinates has gap $\sum_{\Delta>0}\Delta$, the total variation distance. For these fixed laws, hardwire that event on accepting labels as a truth table: compare the record with each included string and take the OR, which costs at most the stated additional budget. In the proof of \cref{thm:compiler} the endpoint conflict reductions stop before running this test, and only the tagged reductions run it. Hence one-shot signatures with only polynomial security suffice alongside a much larger statistical test.
\end{proof}

\paragraph{Where the compiler is black-box.} The second transformation calls the authentication and tagged algorithms through their interfaces, including key generation, and its analysis uses only their stated games; in particular it uses the four algorithms of $\OSS(2)$ as black boxes and never obfuscates their code. The first transformation needs circuits for the public part of $G$ and for tree evaluation to form the obfuscation, and so requires access to those circuit descriptions. The fresh-tag bound is conditional on the stronger tagged game; \cref{con:derive} supplies the selective guarantee used in the instantiation.

\section{Reusable Verification of Quantum Sampling}\label{sec:instantiation}

\subsection{The main sampling theorem}

\begin{construction}[Composite sampler]\label[construction]{con:composite}
Set the lengths in the three steps of the proof of \cref{thm:sampling}. Use the one-use sampler of \cref{con:oneuse} inside \cref{con:derive}. Independently use \cref{con:auth}, that is, the digest of \cref{con:digest} and position-wise $\OSS(2)$ signatures (\cref{con:bitwise}), with payload $x\Vert\pi$, where $\pi$ is the one-use proof. Run \cref{con:serial-tag} on these two interfaces; its serial is the tag, and the decision procedure is the first output bit of the same deterministic reader. The header specifies all widths before any key is generated.
\end{construction}

\begin{theorem}[Adaptive reusable sampling]\label[theorem]{thm:sampling}
Assume quantitative decision LWE (\cref{ass:lwe}), post-quantum subexponential iO for classical circuits (\cref{ass:io}) and a one-shot signature scheme on two messages (\cref{def:oss}). For every SampBQP header family there are a classical key generation algorithm run by the verifier, a polynomial-time quantum prover that sends one classical proof per input, and a deterministic stateless classical private verifier such that, with the resource accounting below,
\begin{align}
e_{\mathrm{honest}}&\le3\cdot2^{-\mu}+2L_H\epsilon_{\mathrm{sig}},\label{eq:main-honest}\\
e_{\mathrm{sound}}&\le\beta_H(T')+\beta_{\mathrm{sig}}(T')+2^h\bigl(5\cdot2^{o-\mu}+2\epsio+2\epstree\bigr).\label{eq:main-sound}
\end{align}
Here $T_A,T_S$ are given by \eqref{eq:compiler-budget}, with $T_S$ increased as in \cref{cor:stat-marginal} for the statistical test; $T'$ is the budget of \cref{lem:auth} with $T_A$ in place of $T$; and the inner game, iO and the tree are used at the circuit budget of \cref{thm:selective} for $(T_S,q_c)$. The LWE bounds apply after including the reduction sizes of \cref{lem:digest,lem:tree,thm:oneuse}. The bound $e_{\mathrm{sound}}$ covers both errors of \cref{def:one-release} with $Q$ decision queries (with $q_c=Q+1$) and the computational gap of \cref{def:multi-release} with $q_c$ calls; the statistical guarantee is for the marginal of a designated release.
\begin{enumerate}
\item If the signature scheme is polynomially secure, one parameter schedule gives negligible $e_{\mathrm{honest}}$ and $e_{\mathrm{sound}}$ against every polynomial-size adversary making any polynomial number of classical calls; key generation is independent of the degrees of these polynomials.
\item If the signature scheme is subexponentially secure with exponent $\zeta$, then costs polynomial in $\lambda$ and the public bounds suffice for $e_{\mathrm{honest}},e_{\mathrm{sound}}\le2^{-\lambda}$ against $T\le2^\lambda$ and $q_c\le2^\lambda+1$, for every $\lambda$ at least a threshold that depends only on the constants of the three assumptions and on the fixed polynomials of the construction.
\end{enumerate}
\end{theorem}

\begin{proof}
Use \cref{thm:oneuse} (via \cref{cor:oneuse-interface}) as the input to \cref{thm:selective}, and apply \cref{thm:compiler} with \cref{lem:auth} and \cref{cor:stat-marginal}; these substitutions give \eqref{eq:main-honest} and \eqref{eq:main-sound}. We take the sampling circuits over the native gate set, so that reductions produce exact independent ideal samples; for efficiently synthesisable gates one may instead give each simulated sample error at most $2^{-4\mathsf B}/(q_c+1)$ by synthesis (with $\mathsf B$ below), which changes any simulation by at most $2^{-4\mathsf B}$.

Replace $\delta$, $\alpha$ and $\zeta$ by reciprocals of positive integers that are not larger, so that dimensions and parameters require only integer powers. The following order avoids any dependence of a serial length on the resulting proof length.
\begin{enumerate}
\item Let $d_H$ be the least power of two with $d_H\ge\max\{d_0,(\lambda+10)^{2/\delta}\}$ and set $L_H=d_H\ell_H$ as in \cref{con:digest}. Choose the signature parameter $\kappa=\lambda$ in the first case and $\kappa=\bigl\lceil(4\lambda+2\lceil\log L_H\rceil+20)^{1/\zeta}\bigr\rceil$ in the second. This fixes $h=L_H\ell_{\mathrm{svk}}$ and $\ell_a=L_H\ell_\sigma$.
\item Set
\[
\mathsf B=h+n+o+3\lambda+20,\qquad\mu=2\mathsf B+6,\qquad T_0=2^{\mathsf B^2},
\]
and instantiate the one-use sampler with these $\mu,T_0$ (\cref{cor:oneuse-interface} with $a=\mu-o-6$). This fixes $b_G,L_G,P_G$ and the payload width $p=n+L_G$; the inner LWE dimension is chosen in \cref{thm:oneuse}, separately from the digest dimension.
\item Choose the outer puncturable function for $h$ input and $b_G$ output bits with $\epstree\le2^{-2\mathsf B}$ at budget at least $T_0$ including the reduction overhead, by \cref{sec:tree} with size parameter $\mathsf B^2+2\mathsf B+h+b_G+\lambda+10$ in \cref{rem:scaling}. Construct and pad both circuits of \cref{thm:selective}, and take the obfuscation parameter $k=\max\{k_0,C,\lceil(2\mathsf B^2+2\mathsf B)^{1/\alpha}\rceil\}$ for their padded gate count $C$ and the constant $k_0$ of \cref{ass:io}, which gives $\epsio\le2^{-2\mathsf B^2-2\mathsf B}\le2^{-2\mathsf B}$ against size $2^{2\mathsf B^2}$ (\cref{ass:io}). All these lengths are polynomial.
\end{enumerate}

\emph{The tagged term.} For $T,q_c\le2^\lambda+1$, every simulation cost that enters $T_S$ and $T_1$, including the truth table of \cref{cor:stat-marginal}, is at most $2^{\lambda+h+n+o+O(\log\mathsf B)}$ and so fits $T_0$ for all large $\lambda$. The last term of \eqref{eq:main-sound} is then at most $2^h(5\cdot2^{o-2\mathsf B-6}+4\cdot2^{-2\mathsf B})\le2^{h+o+3-2\mathsf B}\le2^{-6\lambda-37}$.

\emph{The digest.} The collision finder of \cref{lem:auth} runs the binding adversary, whose size $T'$ has logarithm at most $2\lambda+O(\log\mathsf B)$ because of the pairwise log comparisons, and never uses the truth table; since $d_H^\delta\ge(\lambda+10)^2$, \cref{lem:digest} gives $\beta_H(T')\le2^{1-(\lambda+10)^2}$ for all large $\lambda$.

\emph{The signatures.} In the first case $T'$ is polynomial whenever $T$ and $q_c$ are, so $\beta_{\mathrm{sig}}(T')$ and $2L_H\epsilon_{\mathrm{sig}}$ are negligible while all other terms are at most $2^{-\lambda}$; the parameters above do not depend on the adversary's polynomials. In the second case $\log T'\le4\lambda+20\le\kappa^\zeta$ for all large $\lambda$, so $\beta_{\mathrm{sig}}(T')\le2^{-\kappa^\zeta}\le2^{-4\lambda-20}$ and $2L_H\epsilon_{\mathrm{sig}}\le2^{1+\log L_H-\kappa^\zeta}\le2^{-4\lambda-19}$. Summing, both \eqref{eq:main-honest} and \eqref{eq:main-sound} are at most $2^{-\lambda}$.

In the second case, for a requested error $\epsilon$ and budgets $T,Q$, use the internal parameter
\[
\max\{\lambda,\lceil\log(1/\epsilon)\rceil,\lceil\log(T+Q+2)\rceil\}.
\]
The cost is polynomial in these logarithms. Polynomial security of the signatures alone gives no chosen exponential soundness rate for the compiled scheme. The honest cost is polynomial in both cases, and no security argument relies on honest generation taking longer than the adversary.
\end{proof}

\subsection{Field counts and simulation costs}

Every public key includes a header with the bounds and canonical field widths; layouts may be regenerated from it (if transmitted, add their description lengths). Below $\vk$ retains the public data; the detailed row counts are in \cref{sec:osp,sec:oneuse}.

\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Scheme & Random public fields & Extra secret fields & Proof fields\\
\midrule
One-use sampler & $N$ helper keys & tape, mask coins, & $N$ replies, $2m+N$ bits\\
 & & local keys & \\
Reusable sampler & digest matrix, & outer tree seed & $L_H$ verification keys,\\
 & signature $\sigpar$, & & inner proof,\\
 & obfuscated circuit & & $L_H$ signatures\\
\bottomrule
\end{tabular}
\end{center}

Let $t_F$ bound tree evaluation or puncturing, and $t_G,t_P,t_V$ the costs of inner key generation, proving and reading. In circuit gates a common padded size $C=O(t_G+t_F+P_G+h(u_0+1)+b_G)$ suffices for the ordinary and the exceptional circuits, including hardwired bits and output multiplexing (time bounds are first converted to circuits). With $t_{\mathrm{io}}(C),\ell_{\mathrm{io}}(C),t_{\mathrm{eval}}(C)$ the obfuscation cost, output length and public evaluation cost, and the notation of \cref{sec:auth},
\begin{gather*}
\abs{\pk}=\abs{\sigpar}+M_Hd_H\ell_H+\ell_{\mathrm{io}}(C),\qquad\abs{\vk}=\abs{\pk}+u_0,\\
\abs\Pi=h+L_G+\ell_a,\qquad h=L_H\ell_{\mathrm{svk}},\qquad\ell_a=L_H\ell_\sigma .
\end{gather*}
Randomness consists of the coins for generating the public signature parameters, the digest key, a uniform $u_0$-bit tree seed and fresh obfuscation coins; the inner key generation tape is derived. Add $n$ communication bits if the statement is sent with the proof. Apart from linear encoding and common layout costs,
\begin{gather*}
t_{\mathrm{key}}=O(t_{A,0}+u_0+C+t_{\mathrm{io}}(C)),\qquad t_{\mathrm{prove}}=O(t_{A,I}+t_{\mathrm{eval}}(C)+t_P+t_{A,R}),\\
t_{\mathrm{verify}}=O(t_{A,C}+t_F+t_G+t_V).
\end{gather*}
The obfuscator processes classical circuits only, and the honest prover holds the $L_H$ signing registers during the inner proof and uses each once. With $P_\Sigma$ as in \eqref{eq:compiler-budget} and $t_x$ bounding the sampling circuit, a straight-line simulation with pairwise log comparisons takes, up to fixed implementation overhead,
\[
O\bigl(T+t_{\mathrm{key}}+t_F+t_G+(q_c+1)(t_{\mathrm{verify}}+t_x+P_\Sigma)+(q_c+1)^2P_\Sigma\bigr);
\]
add the truth table of \cref{cor:stat-marginal} only for its tagged test, and for the binding reductions add the costs of \cref{lem:auth}. None of these simulation records appears in the real verifier.

\subsection{Which reductions use the large test?}

The following table evaluates \eqref{eq:main-sound} at a given budget. Start with $q_c=Q+1$ for a designated release and $q_c$ equal to the total number of calls for a stream; put $D_{\mathrm{tab}}=O((h+n+o+1)2^{h+n+o})$ for the statistical comparison and $D_{\mathrm{tab}}=0$ for a computational test, and let $T_1(t,q)$ denote the budget in the proof of \cref{thm:selective}.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Game & Size to cover & Calls in that game\\
\midrule
Binding (\cref{def:auth}) & $T_A$ of \eqref{eq:compiler-budget} & none (public check)\\
Digest & $T'$ of \cref{lem:auth} at $T_A$ & none\\
One-shot signatures & the same $T'$ & none\\
Tagged game & $T_S+D_{\mathrm{tab}}$ & at most $q_c$\\
One-use argument & $T_1(T_S+D_{\mathrm{tab}},q_c)$ & one submission\\
\bottomrule
\end{tabular}
\end{center}
The single-use size must fit $T_0$, and each primitive must also cover its own internal reduction overhead. The table follows by composing the size inequalities in the order listed. In particular $2^h$ multiplies an advantage in \eqref{eq:compiler-sel}, but each adjacent hybrid fixes just one tag and no reduction executes $2^h$ separate games. The large statistical test is confined to the tagged branch, because the binding reductions stop when the log of authorised records is complete.

\section{Instantiating the One-Shot Signatures}\label{sec:oss}

\Cref{thm:sampling} uses the signature scheme only through \cref{def:oss}. We record an existence theorem from the literature that provides it against uniform adversaries, check that our assumptions supply its hypotheses, and derive a uniform version of the main theorem. All earlier results are independent of this section; in particular the search distribution below is used only here. We write $u$ for the lattice dimension of the external result, to distinguish it from our dimension $d$ and the signature parameter $\kappa$.

\subsection{An existence theorem and its parameters}

\begin{assumption}[Search family for the external result]\label[assumption]{ass:search-lwe}
Use the search-LWE hypothesis of \cite[Section~6.3, Eq.~(1) and Theorem~56]{SZ25} for the parameter family used there. Write $A'$ for a uniform matrix in $\Z_{q'}^{v\times u}$, $s'$ for an independent uniform vector in $\Z_{q'}^u$ and $e'$ for $v$ independent integer errors with mass proportional to $\exp(-\pi j^2/\sigma^2)$. For each QPT algorithm $\mathcal B$, $\Pr[\mathcal B(1^u,A',A's'+e'\bmod q')=s']$ is negligible in $u$. The parameters are public; in our notation $\bar B$ bounds typical errors and $B'$ is the larger box radius, with
\begin{gather*}
\sigma=u^{\Omega(1)},\qquad\bar B/\sigma=u^{\Omega(1)},\qquad B'/\bar B\ge u^{\omega(1)},\qquad q'/B'\ge u^{\Omega(1)},\\
v\ge\Omega(u\log q'),\qquad q'/\sigma\le2^{u^\rho}\ \text{ for a constant }0<\rho<1,
\end{gather*}
where $q'$ is a power of two and $v$ and $\log q'$ are polynomially bounded in $u$. The search assumption is required along the family used in the imported construction, including its internal choices of dimension.
\end{assumption}

\begin{example}[Checking scales]\label[example]{ex:scales}
Take $u=16^j$, $\sigma=u^2$, $\bar B=u^5$, $B'=u^52^{u^{1/4}}$, $q'=u^{16}B'2^{u^{1/4}}$ and $v=Cu\log q'$ for a sufficiently large integer $C$. All of $u^2,u^5,u^{16},2^{u^{1/4}}$ are powers of two. Then $q'/\sigma=u^{19}2^{2u^{1/4}}$ and $19\log u+2u^{1/4}\le u^{1/3}$ eventually, so $\rho=1/3$ works; the two radii differ by the superpolynomial factor $2^{u^{1/4}}$. For $t\ge\bar B$ the ratio of successive Gaussian masses is at most $e^{-2\pi\bar B/\sigma^2}$, so summing a geometric tail on both sides bounds the chance of any error beyond $\bar B$ by $2ve^{-\pi\bar B^2/\sigma^2}/(1-e^{-2\pi\bar B/\sigma^2})$. The domain of size $2(q')^u(2B')^v$ uses exactly $1+u\log q'+v\log(2B')=\Theta(u^{3/2})$ bits, since both moduli are powers of two. This checks the parameter inequalities only. Our own decision distribution has width-to-modulus ratio $d^{-31}$, and no implication between the two assumptions is used.
\end{example}

\begin{exttheorem}[Shmueli--Zhandry {\cite[Definition~9 and Theorem~3]{SZ25}}]\label[exttheorem]{ext:sz}
Assume post-quantum subexponentially secure iO for classical circuits, post-quantum subexponentially secure one-way functions and the polynomial-security search-LWE hypothesis of \cref{ass:search-lwe}. (Subexponential security means a size bound $2^{k^a}$ and an advantage or inversion bound $2^{-k^a}$ for a constant $a>0$ at the respective parameter $k$, possibly with different exponents; for iO the equal-functionality game with a common size bound and exact correctness is used, as in \cite[Definition~15]{SZ25}.) Then there are a classical PPT algorithm sampling public signature parameters $\sigpar$, QPT key generation on $\sigpar$ returning a classical verification key and a quantum signing key, QPT signing and deterministic polynomial-time classical verification, with keys, signatures and running times polynomial in $\kappa$ for the message lengths used here. The correctness error is negligible for each fixed legal message, and for every QPT forger given $\sigpar$, the probability that it outputs a verification key, two distinct messages and two signatures accepted under that key is negligible in $\kappa$. All probabilities include the choice of $\sigpar$. This is an asymptotic assertion for each uniform algorithm, and we use only the case of two efficiently specified distinct messages.
\end{exttheorem}

The distinctness of the two messages is part of the security notion we use (see the remark after \cref{def:oss}); for two fixed distinct messages it is automatic.

\begin{lemma}[Matching the interfaces]\label[lemma]{lem:sz-interface}
\Cref{ass:lwe,ass:io,ass:search-lwe} supply the hypotheses of \cref{ext:sz} and yield a uniformly secure $\OSS(2)$ scheme (\cref{def:oss}) for any two efficiently specified distinct messages $m_0,m_1$.
\end{lemma}

\begin{proof}
\Cref{cor:owf} supplies the one-way function with exponent $\delta/8$. For the common size bound of the external iO interface, pad circuits canonically to the same size before applying \cref{ass:io}; the new size is polynomial in the original bound and the functions are unchanged, and shrinking the exponent absorbs polynomial reductions. The search hypothesis is assumed separately. Now apply \cref{ext:sz}, restrict to the messages $m_0,m_1$ and ignore the extra input $\svk$ to signing. Use length fields and unique zero padding to the polynomial bounds, checking the canonical encoding before verification; fixed-message correctness follows. A uniform forger for the game of \cref{def:oss} is run on $\sigpar$, its outputs are decoded, and the two fixed messages are inserted into an answer of the external game; whenever both checks succeed this is a valid distinct-message forgery. The transformation takes polynomial time and uses no advice.
\end{proof}

\subsection{A uniform instantiation}

\begin{corollary}[Uniform reusable sampling]\label[corollary]{cor:uniform-sampling}
Under \cref{ass:lwe,ass:io,ass:search-lwe}, use \cref{con:composite} with the $\OSS(2)$ scheme of \cref{lem:sz-interface} and $\kappa=\lambda$. For uniformly generated public headers and every uniform QPT adversary making any polynomial number of classical calls, the errors of \cref{def:one-release,def:multi-release} are negligible; this includes the statistical designated marginal, arbitrary adaptive choice of inputs and the replay rule. The honest error is negligible as well, and key generation is independent of the degree of the query polynomial.
\end{corollary}

\begin{proof}
Fixed-message correctness gives negligible $\epsilon_{\mathrm{sig}}$, so \eqref{eq:main-honest} is negligible because $L_H$ is polynomial. For soundness fix the uniform adversary, including its final test when that test is efficient. In the proof of \cref{thm:compiler}, the signature scheme enters only through the probabilities of a conflict in the real and in the ideal endpoint. For each endpoint the binding adversary of that proof samples all tagged keys locally, answers decision and release queries as in that endpoint, evaluates the public checks and logs the authorised records; in the ideal endpoint it runs the specified sampling circuit on fresh registers. For the statistical marginal it stops after the designation and its check, before the generally inefficient terminal predicate of \cref{cor:stat-marginal}. In either case it is a uniform QPT algorithm, and so are the collision finder and the forger that \cref{lem:auth} derives from it. Hence the conflict probability is at most a negligible digest term (\cref{lem:digest}, which holds against all circuits within its size bound) plus a negligible forgery probability (\cref{lem:sz-interface}). The remaining term of \eqref{eq:compiler-sel} is bounded, unchanged, by \cref{thm:selective} and the parameter choices of \cref{thm:sampling}, including the statistical test, since those bounds hold against all circuits within their budgets.
\end{proof}

\paragraph{Scope of the quantitative claim.} \Cref{cor:uniform-sampling} uses no security rate for the external forgery game and makes no assertion for arbitrary quantum advice; the second case of \cref{thm:sampling} specifies the stronger input that suffices for the quantitative result, namely subexponential security in the sense of \cref{def:oss}, in the adversary model of \cref{def:adversaries}. No such rate is attributed to \cref{ext:sz}.

\section*{Disclosure of AI assistance}
\addcontentsline{toc}{section}{Disclosure of AI assistance}

This work was developed through extensive interaction between the human authors and two AI systems, ChatGPT (OpenAI) and Claude (Anthropic). Building on the results of \cite{DSS26}, the human authors initiated the investigation of whether these results could be extended to the verification of quantum sampling ($\SampBQP$).

The human authors proposed the oracle-access paradigm, in which a malicious prover may query the private verifier for verification decisions and released samples. They also suggested several approaches to achieving security in this setting, drawing on primitives from quantum cryptography.

Two central abstractions were proposed by the human authors. The first is the isolation of a common $\LWE$-based cryptographic primitive underlying both the $\QMA$ construction of \cite{DSS26} and the $\SampBQP$ construction of this paper. The second is the formulation of the transformation from single-use to reusable verification as a generic compiler based on one-shot signatures.

Under the direction of the human authors, the AI systems contributed substantially to the formalization and development of these abstractions, the design of the constructions, the security analyses, and the mathematical proofs. In particular, building on the authors' suggestions and with their further guidance, the AI systems developed the one-shot signature compiler. The preliminary version of this manuscript was generated by the AI systems under the high-level guidance of the human authors.

\ifllncs
    \bibliographystyle{plain}
    \pdfbookmark[1]{References}{references}
\else
    \bibliographystyle{alpha}
    \phantomsection
    \addcontentsline{toc}{section}{References}
\fi
\bibliography{abbrev0,bibliography}

\end{document}